\documentclass[12pt,a4paper]{article}
\usepackage[hmargin=27mm,top=23mm,bottom=25mm]{geometry}
\usepackage{amsmath,amsthm,microtype,needspace,etoolbox}
\usepackage[hidelinks,unicode]{hyperref}
\usepackage[T1]{fontenc}
\usepackage{newtxtext,newtxmath}

\hypersetup{pdftitle={Morita equivalence and noncyclotomic Turaev--Viro invariants},pdfauthor={Zirun Nie},pdflang={en}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\AtBeginDocument{\fontsize{12bp}{19bp}\selectfont}
\pretocmd{\section}{\Needspace{9\baselineskip}}{}{}
\pretocmd{\subsection}{\Needspace{6\baselineskip}}{}{}
\newcommand{\C}{\mathcal C}
\newcommand{\A}{\mathcal A}
\newcommand{\B}{\mathcal B}
\newcommand{\E}{\mathcal E}

\newcommand{\Pp}{\mathcal P}
\newcommand{\K}{\mathcal K}
\newcommand{\CC}{\mathbb C}
\newcommand{\Z}{\mathcal Z}
\newcommand{\Vect}{\mathrm{Vec}}
\newcommand{\Irr}{\operatorname{Irr}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Hom}{\operatorname{Hom}}

\newcommand{\Dim}{\operatorname{Dim}}
\newcommand{\FP}{\operatorname{FPdim}}
\newcommand{\sgn}{\operatorname{sign}}
\newcommand{\TV}{\operatorname{TV}}

\newcommand{\id}{\mathrm{id}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\one}{\mathbf 1}
\newcommand{\ax}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\eps}{\varepsilon}
\begin{document}
\begin{center}
{\fontsize{18bp}{22bp}\selectfont\bfseries
Morita equivalence and noncyclotomic\\Turaev--Viro invariants\par}
\vspace{6pt}{\large Zirun Nie\par}
{\small Qiuzhen College, Tsinghua University\par}
\vspace{3pt}Version 2.0, 31 December 2026
\end{center}

\noindent\textbf{Abstract.}
Two complex spherical fusion categories are Morita equivalent
if and only if their Turaev--Viro invariants agree on closed
oriented three-manifolds, or equivalently their unmarked
oriented topological quantum field theories are isomorphic.
Hyperbolic boundaries of smooth rational homology four-balls
suffice, as do hyperbolic bundles with first Betti number
one in every sufficiently large genus. For arbitrary complex
modular categories, uncolored surgery and projective actions on
unmarked surfaces in unbounded genera each recover the ribbon
category up to a sign in the braiding between odd objects.

On integral homology spheres we classify normalized invariants
when the largest weakly integral subcategories of the centers
are solvable. One hyperbolic manifold cutting the standard
four-sphere into contractible pieces separates any finite list
of odd-order Haagerup--Izumi categories in distinct Morita
classes. For all finite groups, homomorphism counts on integral
homology spheres classify the perfect cores modulo their centers
up to categorical Morita equivalence. For nonabelian simple
targets we extend Kuperberg and Samperton's parsimonious
\(\#\mathrm P\)-completeness theorem for quotient kernels to
hyperbolic integral homology spheres. Under polynomial-time
Turing reductions we prove completeness for all nontrivial
finite perfect targets, and for homomorphism counts for all
finite nonsolvable targets, even with the contractible pieces
condition.

We answer the numerical cyclotomicity questions of Ng and of
Fuchs, Galindo, Jaklitsch and Schweigert negatively for unitary
input. For three order-fifteen Haagerup--Izumi categories the
value on \(-2/3435\) surgery on the figure-eight knot generates
the splitting field of \(X^3-4X-1\), with Galois group \(S_3\).

\section{Morita equivalence and partition functions}

For a spherical fusion category \(\A\) over \(\CC\), write
\(\TV_{\A}(M)\) for the Turaev--Viro--Barrett--Westbury invariant
of a connected closed oriented three-manifold, normalized by
\(\TV_{\A}(S^3)=1/\Dim(\A)\).
Morita equivalence below is ordinary categorical Morita equivalence.
It asks for an invertible bimodule category between the underlying
fusion categories. By the unmarked theory we mean the symmetric
monoidal functor on closed oriented surfaces and oriented
three-cobordisms, with no labeled points or embedded graphs.
Its mapping class character on a connected genus-\(g\) surface
is the trace of the action of each orientation-preserving mapping
class. The normalized character is this trace divided by the
dimension of the state space, which is positive by the vacuum
summand in the center construction.

\begin{theorem}\label{thm:TV}
Let \(\A,\B\) be spherical fusion categories over \(\CC\), with no
assumption of unitarity or positivity of simple dimensions.
Fix \(V_0>0\), and let \(e\) be any positive common multiple of the twist
orders of their Drinfeld centers. The following are equivalent.
\begin{enumerate}
\item The underlying fusion categories of \(\A\) and \(\B\) are
Morita equivalent.
\item \(\TV_{\A}(M)=\TV_{\B}(M)\) on all connected closed oriented
three-manifolds.
\item The same equality holds on all closed oriented hyperbolic rational
homology three-spheres of volume greater than \(V_0\).
\item The equality holds on just the manifolds in (3) that bound
smooth rational homology four-balls \(X\) with
\(H_1(X;\mathbb Z)\cong(\mathbb Z/e)^m\) for some \(m\ge0\)
and \(H_i(X;\mathbb Z)=0\) for \(i\ge2\).
\item The unmarked oriented Turaev--Viro theories are isomorphic.
\item For an unbounded set of genera the normalized mapping class
characters agree on the closed unmarked surface of that genus.
It suffices in each genus to test just the mapping classes whose
mapping tori are hyperbolic of volume greater than \(V_0\), with
first Betti number one and torsion in integral first homology
killed by \(e^2\).
\end{enumerate}
\end{theorem}

In particular, for any pair in distinct Morita classes there is a
distinguishing mapping class in \emph{every} sufficiently large
genus. There is no uniform genus threshold for all pairs.
The examples of \cite[corollary on marked surfaces]{Finite} are
inequivalent centers of unitary pointed categories with isomorphic
representations whenever \(2g+1<n\) on closed unmarked surfaces,
for arbitrarily large \(n\).
The construction here starts with an open book, adds a planar
summand, changes the fibration of the binding exterior, and caps
its new fibers. The added planar boundary circles allow us to
choose the genus in every residue class modulo \(e\).

The family in (4) lies in the zero class of the smooth rational
homology cobordism group. The first homology of each boundary has
order \(e^{2m}\) and exponent dividing \(e^2\), by the exact sequence
of the pair and Poincar\'e--Lefschetz duality. To impose the filling
condition, we place one zero-framed unknot next to each surgery
component. Its linking number with that component is \(e\), yet
its insertion has the same effect on ribbon evaluation as adjoining
a split unknot. The extra unknots then serve as the one-handles
of \(X\). To pass to hyperbolic boundaries, we use a concordance
of links and perform surgery along its entire length.

In particular the invariant is independent of the choice of spherical
structure. Fuchs, Galindo, Jaklitsch and Schweigert
\cite[Proposition 2.18 and Theorem 4.8]{FGJS} established invariance under
\emph{pivotal} Morita equivalence by a bicategorical state sum.
For ordinary Morita equivalence, the characterization by braided
centers \cite[Theorem 3.1]{ENO2} and the identity of Turaev and
Virelizier \cite[Theorem 11.1]{TV}
\begin{equation}\label{eq:tvrt}
 \TV_{\A}(M)=Z_{\Z(\A)}(M)
\end{equation}
leave an issue in each direction. A braided equivalence of centers
may change the twist used to compute the right-hand side. Conversely,
there are inequivalent ribbon categories with identical closed-manifold
invariants. We resolve the first issue by comparing twists of the same
anomaly and the second by determining the precise information lost
in uncolored surgery.

For example, take the center of \(\Vect_{\mathbb Z/2}\), whose simples
are pairs \((a,\chi)\) of a group element and a character.
Multiply the braiding of two such objects by \((-1)^{ab}\), where
\(a,b\) are their group elements, keeping the twists fixed. The two
odd simple dimensions change from \(1\) to \(-1\), so there can be
no ribbon equivalence. In an uncolored surgery calculation, the change
of signs in the evaluation cancels the change of signs in the Kirby
color. Our reconstruction theorem states that all ambiguity is of
this form.

\subsection{A noncyclotomic field of numerical invariants}

Palcoux \cite[opening paragraph]{Pal} records a question of R.~Ng
from 2021 on whether three-manifold invariants from modular fusion
categories are always cyclotomic integers. The question concerns
the numbers themselves. Fuchs, Galindo, Jaklitsch and Schweigert
\cite[Remark 4.10]{FGJS} subsequently asked about the fields in which the numerical invariants take
values, including cyclotomic fields. A failure to define the input
category over a cyclotomic field leaves open the possibility that
summing over all labels removes this obstruction. In fact we will
see precisely this phenomenon in the order-five example of
Gannon, Schopieray and Yadav \cite[Theorem 7.2]{GSY}. In order
fifteen the obstruction survives the summation.

\begin{theorem}\label{thm:S3}
Let \(\A\) be any of the three unitary untwisted Haagerup--Izumi
categories of \(Q\)-system type on \(\mathbb Z/15\) in
\cite[Corollary 5.9]{GSY}. Let \(K\) be the splitting field of
\(X^3-4X-1\) over \(\mathbb Q\). Then
\[
 \mathbb Q\bigl(\TV_{\A}(M):M\text{ connected, closed and oriented}\bigr)
  =K,\qquad \operatorname{Gal}(K/\mathbb Q)\simeq S_3 .
\]
For each of the three categories a single value on the hyperbolic
manifold \(S^3_{-2/3435}(4_1)\), surgery on the figure-eight knot,
generates \(K\). For every \(V_0>0\) there is also a single
hyperbolic \emph{integral} homology sphere of volume greater than
\(V_0\) with this property that bounds a smooth contractible
four-manifold. Each of these manifolds distinguishes
the three inputs despite their identical center modular data, and
each works for both our normalization and the normalization giving
value one on \(S^3\). For every sufficiently large genus a single
closed surface bundle can also be used, hyperbolic of volume greater
than \(V_0\) with first Betti number one. When the genus is a
multiple of \(3435\) we can take integral first homology
\(\mathbb Z\).
\end{theorem}

For example, writing \(d=(15+\sqrt{229})/2\), the three values
on the specified surgery in the latter normalization are
\[
 1+15\left(453+12x-88x^2-\frac{13+156x+80x^2}{d}\right),
 \qquad x^3-4x-1=0 .
\]
We certify this formula in Proposition~\ref{prop:figureclosed}.

The three categories and their Morita inequivalence are due to
Gannon, Schopieray and Yadav. We give a common exact presentation
over a tower of quadratic algebras over \(K\). It identifies the
field of the Morita class. Theorem~\ref{thm:TV} converts this field
into the field detected by ordinary closed three-manifolds.
We then give an independent lower bound using the figure-eight knot.
In the specified surgery a Galois symmetry selects just one color.
For the contractible fillings we use a knot summed with its reverse
mirror. We can detect the same color from two moments even though
the surgery no longer isolates it directly.
For a different connection between real quadratic fields and
Turaev--Viro type invariants, through proposed trace identities for
quantum modular cocycles, see \cite[Conjecture 1.6]{GRW}.

\subsection{Reconstruction without positivity}

A modular category here is a nondegenerate ribbon fusion category
over \(\CC\). We use the positive square root of its global dimension
in the oriented Reshetikhin--Turaev invariant \(Z_{\C}\).
A parity on \(\C\) assigns \(a(X)\in\mathbb Z/2\) to each simple
object so that \(a(Z)=a(X)+a(Y)\) whenever \(Z\) occurs in
\(X\otimes Y\). Write \(\C^{a}\) for the category with unchanged
tensor product, associativity constraints, duality and twist, and
braiding
\begin{equation}\label{eq:sign}
 c^{a}_{X,Y}=(-1)^{a(X)a(Y)}c_{X,Y}
\end{equation}
on homogeneous objects. The zero parity is allowed.

\begin{theorem}\label{thm:RT}
For modular categories \(\C,\E\), fix \(V_0>0\) and a common
positive twist period \(e\). The following are equivalent.
\begin{enumerate}
\item \(Z_{\C}=Z_{\E}\) on all closed oriented hyperbolic rational
homology three-spheres of volume greater than \(V_0\).
\item \(Z_{\C}=Z_{\E}\) on all connected closed oriented
three-manifolds.
\item For some parity \(a\) on \(\C\), the category \(\C^a\) is
ribbon equivalent to \(\E\).
\item \(Z_{\C}=Z_{\E}\) on the hyperbolic boundaries described in
Theorem~\ref{thm:TV}(4) for this \(e,V_0\).
\item For an unbounded set of genera the values of \(Z_{\C}\)
and \(Z_{\E}\) on the restricted mapping tori in
Theorem~\ref{thm:TV}(6) are proportional, with one nonzero
constant per genus.
\item In an unbounded set of genera the projective mapping class
group representations on the closed unmarked surface are
isomorphic. In each genus this means conjugacy in the projective
linear group, with no specified lifts or gluing maps.
\end{enumerate}
If both multiplicative central charges are one, these conditions
are also equivalent to isomorphism of the unmarked oriented
Reshetikhin--Turaev theories.
If the underlying braided categories of \(\C\) and \(\E\) have the same
Witt class, these conditions are also equivalent to braided equivalence
together with equality of the multiplicative central charges.
\end{theorem}

For positive simple dimensions on both sides, the parity in the theorem
is necessarily zero. Thus any two inequivalent unitary modular
categories have inequivalent projective representations in every
sufficiently large genus. Wen and Wen \cite[Section V, pp.~31--32]{WW}
studied the smallest Mignard--Schauenburg examples in genus two
and discussed distinguishing the full family by higher genus
representations. Their discussion of genus three concerns the
building blocks in a chosen fusion basis. The abstract projective
actions here come without any such basis. Together with the examples
of \cite{Finite}, the theorem separates these two issues. No bounded
genus range suffices for all pairs, yet every sufficiently large
genus works for each fixed pair.

The main difficulty in using projective representations is to
recover phases. A planar relation fixes the scalar on each
nonseparating Dehn twist. We recover the square of the central
charge by evaluating a single word first on a handle in large genus
and then on the torus. Finally, on bundles with first Betti number
one the missing sign disappears from the surgery formula.

McNamara and Wang \cite{MW} study reconstruction
of unitary quantum field theories from closed-manifold partition
functions. Del Zotto, Gadde and Putrov \cite[Sec.~3.1]{DGP} outline
the recovery of the modular category of line operators given the
unextended three-dimensional theory. Lai and Feng \cite{LF} have announced and given
a Lean formalization of reconstruction for unitary modular tensor
categories from all closed oriented three-manifolds, with the surgery
formula and topological inputs as hypotheses. We use their strategy
of matching joint moments and realizing contractions by link tests. Our proof handles arbitrary
complex modular categories, including cases where the partition functions
agree but the ribbon structures differ. It uses algebraic duals in place
of adjoints, proves closedness of the relevant general linear orbits and
identifies the sign in \eqref{eq:sign}. Both the restriction on
the filling and the hyperbolic replacement work simultaneously for
the two categories.

The proof proceeds by three kinds of calculations. First, a band
and a Kirby meridian let us repeat a color at any prescribed positions
in products of normalized link values. This recovers the entire array
up to a common relabeling. Second, a Kirby meridian on three strands
removes a contracted pair of trivalent vertices. The resulting links
recover a closed gauge orbit. Third, a four-dimensional pointed
category measures the effect of the remaining sign on the Witt group.

\subsection{Integral homology spheres and contractible fillings}\label{sub:integral}

We now impose integral homology conditions. We use the normalization
\[
 z_{\C}(M)=Z_{\C}(M)/Z_{\C}(S^3).
\]
For example, \(z_{\Z(\Vect_G)}(M)\) counts homomorphisms
\(\pi_1(M)\to G\). It is identically one on integral homology
spheres for every finite solvable group. In contrast, for every
finite nonsolvable group it exceeds one on some boundary of a
smooth contractible four-manifold
(Theorem~\ref{thm:groups}).

For a pseudo-unitary modular category \(\C\) use the ribbon
structure with positive dimensions \(d_i\). Let \(\mathcal I\)
and \(\mathcal W\) be the full fusion subcategories on the simples
with \(d_i\in\mathbb Z\) and \(d_i^2\in\mathbb Z\), respectively.
They are the largest integral and weakly integral fusion
subcategories. For \(\mathcal H=\mathcal I,\mathcal W\), take
\(\B=\mathcal H'\), the centralizer for double braiding.
Inside the symmetric center \(\B\cap\mathcal H\) of \(\B\),
let \(\mathcal T\) consist of the objects with trivial twist.
It is Tannakian. Put
\[
 \mathcal R_{\mathcal H}(\C)=\B_{\mathcal T},
\]
where the subscript means de-equivariantization by \(\mathcal T\),
or equivalently passage to modules over its regular function algebra.
The resulting category has symmetric center \(\Vect\) or
\(\mathrm{sVec}\), the category of super vector spaces.
Its ribbon structure has positive dimensions.
Write \(\xi_{\C}\) for the multiplicative central charge.

\begin{theorem}\label{thm:integral}
Let \(\C,\E\) be pseudo-unitary modular categories. Fix \(V_0>0\).
In each of the following tests one can restrict to hyperbolic
three-manifolds of volume greater than \(V_0\).
\begin{enumerate}
\item Equality of \(z_{\C},z_{\E}\) on integral homology
three-spheres implies ribbon equivalence of the two
\(\mathcal R_{\mathcal I}\).
\item Equality on boundaries of smooth compact contractible
four-manifolds implies ribbon equivalence of the two
\(\mathcal R_{\mathcal W}\).
\item Suppose the two subcategories \(\mathcal W\) are solvable
in the sense of \cite{ENO2}. Then equivalence of the two
\(\mathcal R_{\mathcal W}\) is also sufficient in (2).
Equality on integral homology spheres is equivalent to this
same equivalence together with
\(\xi_{\C}^{8}=\xi_{\E}^{8}\).
\end{enumerate}
For any finite list with pairwise inequivalent
\(\mathcal R_{\mathcal W}\), one hyperbolic boundary in (2)
separates the entire list. In all the contractible-boundary
tests, one may also require that the manifold embed smoothly
in the standard \(S^4\) with both complementary closures
contractible.
\end{theorem}

For positive Drinfeld centers the charge is one. Thus under
the solvability hypothesis the two classes of test manifolds
give exactly the same equivalence relation on normalized
Turaev--Viro invariants. Corollary~\ref{cor:moves} gives an
equivalent description by reversible changes of category. For
integral homology spheres it uses only products with pointed
modular categories and passage to local modules for Tannakian
subcategories of prime dimension. For contractible boundaries
one also allows products with Ising categories.

If the tensor unit is the only
integral-dimensional simple in each center, then
\(\mathcal W=\Vect\) and the tests recover the whole Morita
class. Corollary~\ref{cor:signed} also gives recovery
without positivity, using the prescribed categorical dimensions.
To see the assertion about \(\mathcal W\), note that
\(X\otimes X^*\) has only integral-dimensional
constituents for simple \(X\in\mathcal W\), as seen in the proof
of Proposition~\ref{prop:recover}. Thus it reduces to the unit,
making \(X\) itself invertible and hence integral.

For centers we obtain both separation of categories and a
single generator for the field of all closed-manifold values.

\begin{theorem}\label{thm:single}
Let \(\A\) be a complex spherical fusion category. Suppose every
nonunit simple of its center has categorical dimension whose
square is not an integer. Then the number field of all closed
oriented Turaev--Viro values of \(\A\) is generated by one
value on a hyperbolic boundary of a smooth compact contractible
four-manifold, with arbitrarily large boundary volume. One
may also require the embedding in \(S^4\) just described.
For any finite list
of such categories in pairwise distinct Morita classes, a single
such manifold separates the classes, even with normalization at
\(S^3\). These conclusions apply to all spherical odd-order
Haagerup--Izumi categories.
\end{theorem}

For comparison, for every \(r\ge1\) there is a unitary pointed
fusion category for which the least number of manifold values
generating the field is \(r\), even allowing arbitrary connected
closed oriented three-manifolds
(Proposition~\ref{prop:manyfields}).

The construction starts with a framed link \(L\). Adding a
zero-framed meridian to every component makes the linking
matrix unimodular, but an ordinary Kirby meridian selects just
the unit on the corresponding component of \(L\). To change
the selected colors we tie torus knots into the meridians.
The torus knot records a Galois conjugate of the dimension. Connecting each knot to its reverse mirror
makes the meridians slice and replaces the dimension ratio by
its square. A polynomial in these ratios produces the entire
Kirby color of the desired centralizer on \(L\). The remaining
transparent fermion requires a second operation, a twist of a
whole bundle of ribbons, to distinguish its channel from the unit.
Sections~\ref{sec:knots}--\ref{sec:primitive} give the proofs.

\subsection{Homomorphisms to finite groups}\label{sub:finintro}

For untwisted finite gauge theories we can classify the
restrictions for \emph{all} finite groups, even though
\(\mathcal R_{\mathcal W}\) and \(\xi\) are trivial for every
such theory.

For a finite group \(G\) write \(P_G\) for the last term of its
derived series, so \(P_G\) is perfect. Put
\[
 G_0=P_G/Z(P_G),\qquad
 h_G(Y)=|\Hom(\pi_1(Y),G)|.
\]
Thus \(G_0\) is perfect and centerless. We use \(\Vect_G\) for the
category of \(G\)-graded vector spaces with trivial associator.

\begin{theorem}\label{thm:groups}
For finite groups \(G,H\) and any \(V_0>0\), the following
conditions are equivalent.
\begin{enumerate}
\item \(h_G=h_H\) on oriented integral homology three-spheres.
\item \(h_G=h_H\) on closed oriented hyperbolic three-manifolds
of volume greater than \(V_0\) cutting the standard \(S^4\) smoothly
into two compact contractible four-manifolds.
\item \(\Vect_{G_0}\) and \(\Vect_{H_0}\) are categorically
Morita equivalent.
\end{enumerate}
For any finite list of groups, one manifold as in (2) separates
all pairs for which (3) fails.
\end{theorem}

In particular the counts on either family are identically one
precisely for solvable groups. Passing to \(G_0\) is essential.
For example the perfect groups \(\mathrm{SL}_2(\mathbb F_5)\)
and \(A_5\) give the same counts on every integral homology
sphere although their orders differ. Comparing any nonsolvable
group with the trivial group shows why the solvability
hypothesis in Theorem~\ref{thm:integral}(3) matters. Both
centers have \(\mathcal R_{\mathcal W}=\Vect\) and charge
one, yet the counts differ on a contractible boundary.

Kuperberg and Samperton \cite{KZ,KS} study the complexity of
counting homomorphisms to a fixed nonabelian simple group,
both for integral homology spheres and for knots with meridian
constraints. Sawin and Wood \cite{SW} characterize the finite
quotients that can occur together, with prescribed exclusions,
for closed oriented three-manifold groups. Here we compare two
targets by the full counts on a restricted class of sources.
The difficulty is already visible in a perfect group with an
abelian normal subgroup. If a meridian maps into this subgroup,
every representation of a knot group in \(S^3\) with that meridian
image is cyclic. In Section~\ref{sec:finite} we allow a knot
in a homology sphere, keeping a slice disk in a contractible
filling. A cabling operation then removes one prime at a time
from the order of the meridian image.

\subsection{The complexity of the homology sphere counts}

For a finite group \(G\), let \(Q_G(Y)\) count normal subgroups
of \(\pi_1(Y)\) with quotient isomorphic to \(G\). Kuperberg
and Samperton \cite[Theorem 1.1, p.~3624]{KZ} proved that for
each fixed nonabelian finite simple group this count is
\(\#\mathrm P\)-complete by parsimonious reductions on
triangulated integral homology spheres. Their reduction
also excludes all nontrivial proper subgroup quotients.
In \cite[\S\S5.2--5.3, pp.~3666--3667]{KZ} they discuss
hyperbolic inputs and conjecture an extension of their theorem
to perfect targets.

\begin{theorem}\label{thm:complexity}
Fix \(V_0>0\). The input is promised to be a triangulated
hyperbolic integral homology three-sphere of volume greater
than \(V_0\).
\begin{enumerate}
\item For each fixed finite nonabelian simple \(G\), the count
\(Q_G\) is \(\#\mathrm P\)-complete by parsimonious reductions
with the same exclusion of nontrivial proper subgroup quotients.
\item For each fixed finite nonsolvable \(G\), the count \(h_G\)
is \(\#\mathrm P\)-complete under polynomial-time Turing
reductions. For solvable \(G\) it is constant one.
\item The quotient count \(Q_G\) is \(\#\mathrm P\)-complete
under polynomial-time Turing reductions for each fixed
nontrivial finite perfect group \(G\). It vanishes for
nonperfect groups.
\end{enumerate}
Parts (2) and (3) hold even under the additional promise that
the input cuts the standard \(S^4\) smoothly into two compact
contractible four-manifolds.
\end{theorem}

The change of reduction for perfect groups is necessary in
general. For \(G=S\times S\) with \(S\) nonabelian simple,
\(Q_G=\binom{Q_S}{2}\) and the count never takes the value
two. This rules out the literal parsimonious extension.
Galindo's evaluation theorem \cite{Gal} supplies hard
unrestricted surgery diagrams. Ennes and Maria
\cite[Theorem 1.1]{EM} give a polynomial hyperbolic
replacement preserving a fixed quantum invariant. Samperton
and Wei{\ss} \cite[Theorem 3.3.1]{SWH} explain the preservation of finite
group counts and cohomology with certain finite coefficients
in this construction. Here we need to keep integral homology
and the smooth fillings as well. To obtain
polynomial complexity we apply the separation argument to
all direct powers of one group and interpolate on color
multiplicities. The hyperbolic restriction uses a polynomial
construction with ribbon arcs and a fixed filling slope.

\section{The surgery sums determined by hyperbolic fillings}

Let \(I\) be the simple labels of \(\C\), with unit \(0\).
Write \(d_i\) for the categorical dimension and \(\theta_i\)
for the twist, and put
\[
 D^2=\sum_i d_i^2,\quad D>0,\qquad
 \xi=D^{-1}\sum_i d_i^2\theta_i,\qquad
 \Omega=\sum_i d_i\,i .
\]
Here \(D\) is the positive total dimension and \(\xi\) the multiplicative
central charge. The Kirby color \(\Omega\) is formal, with the evaluation
extended linearly. Each \(d_i\) is nonzero since the evaluation and
coevaluation pairing on the unique unit summand is nonzero. It is real:
the fusion matrices for \(i,i^*\) are transposes, and the real symmetric
matrix \(N_i+N_{i^*}\) has eigenvalue \(d_i+d_{i^*}=2d_i\) on the
dimension vector. In particular all \(d_i^2\) are positive even in the
absence of a positive dimension character.

Let \(F_{\C}(L;i_1,\ldots,i_m)\) be ordinary ribbon evaluation in
\(S^3\) with empty value \(1\). Denote by \(K_{\C}(L)\) the evaluation
with every component colored by \(\Omega\). In our conventions surgery
on an integral framed link with linking matrix \(B\) gives
\begin{equation}\label{eq:surgery}
 Z_{\C}(S^3_L)=D^{-m-1}\xi^{-\sgn B}K_{\C}(L).
\end{equation}
We use the standard surgery formula and the modular identities
\cite{Tur,BK}. In particular a zero-framed Kirby meridian about
parallel strands carrying a tensor product \(Y\) acts by
\begin{equation}\label{eq:kirby}
 D^2 P_{\one}(Y),
\end{equation}
where \(P_{\one}\) projects onto the unit isotypic summand.
For a simple \(i\), its scalar is
\(\sum_j d_j\widetilde S_{ji}/d_i=D^2\delta_{i0}\)
by the Hopf-link matrix identity
\(\widetilde S^2=D^2 C\), with \(C\) charge conjugation.
Naturality gives \eqref{eq:kirby} for any \(Y\), including dual strands.

\subsection{Concordance and hyperbolic replacement}

A smooth integral homology cobordism from \(M\) to \(M'\) is a
smooth compact oriented four-manifold \(W\) with boundary
\(-M\sqcup M'\) such that both inclusions induce integral homology
isomorphisms. We need control of the incoming fundamental group
as well.

\begin{lemma}\label{lem:cob}
Suppose a link \(J\subset M\) is smoothly concordant in
\(M\times[0,1]\) to a split unlink in a ball in \(M\), where \(M\)
is a connected closed oriented three-manifold. The components of
\(J\) have preferred zero framings and pairwise linking numbers zero.
Surgery with slopes \(1/N_i\), for nonzero integers \(N_i\) in
these framings, gives a manifold \(M'\) equipped with an integral
homology cobordism from \(M\) for which
\(\pi_1(M)\to\pi_1(W)\) is an isomorphism.
\end{lemma}
\begin{proof}
Put the unlink at the bottom. The concordance consists of disjoint
annuli. Each top component is null-homotopic in \(M\) by projection.
Remove the interiors of normal disk bundles of the annuli, calling
the resulting exterior \(R\). Each end exterior includes in \(R\)
by an integral homology isomorphism. Indeed apply the relative
Mayer--Vietoris sequence to \(M\times[0,1]\) relative to that end,
using the decomposition into \(R\) and the disk bundles. Both the
disk bundles and their vertical boundaries are products relative
to their end faces, so the other relative homology groups vanish.

Trivialize the oriented normal bundles using the zero framings at
the bottom. Such trivializations extend since each annulus retracts
onto its bottom circle. Bottom longitudes bound disks in the unlink
exterior. Their transported top longitudes are therefore zero in
\(H_1(R;\mathbb Z)\), and hence in first homology of the top link
exterior. This gives the preferred longitudes and zero pairwise
linking. In detail, intersection with a Seifert surface for each
null-homologous component computes its linking number with a
push-off. All these numbers vanish on a null-homologous curve in
the exterior.

Attach solid tori times the interval to \(R\), killing the slopes
\(\mu_i+N_i\lambda_i\) in the transported meridian--longitude
coordinates. The same relative argument now gives a homology
cobordism \(W\). At the bottom, surgery on the split unlink with
these coefficients gives \(M\), since numerator-one surgery on an
unknot gives \(S^3\).

By van Kampen, \(\pi_1(W)\) is the quotient of \(\pi_1(R)\)
by the normal closure of the filling slopes. The \(\lambda_i\)
bound the bottom disks even in \(R\), so this is the quotient by
the meridians. Restoring the annular disk bundles gives exactly
the latter quotient, namely \(\pi_1(M\times[0,1])\).
The same argument at the bottom, with the same slopes, identifies
the inclusion on fundamental groups with the product inclusion.
\end{proof}

Consequently, if \(M=\partial X\) we may fill \(M'\) by
\(X'=X\cup_M W\). The map \(X\to X'\) preserves integral homology
by excision and the fundamental group by van Kampen. In particular
a smooth contractible filling remains contractible, since a simply
connected acyclic CW complex is contractible.

\begin{lemma}\label{lem:hyper}
For a connected closed oriented \(M\) and a finite list of modular
categories, there is a closed oriented hyperbolic \(M'\) of volume
greater than \(V_0\) with the same invariants as \(M\) for every
category on the list and with a cobordism as in Lemma~\ref{lem:cob}.
\end{lemma}
\begin{proof}
Choose \(q\) so large that \(qv_3>V_0\), where \(v_3\) is the
volume of a regular ideal tetrahedron. Apply Myers' theorem
\cite[Theorem 1.1, pp.~116--117]{Myers} to the \(q\)-component unlink
in a ball in \(M\). It gives a link \(J\) with excellent exterior
and a smooth ribbon concordance with the unlink at the bottom
and \(J\) at the top. The theorem allows disconnected links and
its boundary conditions are vacuous since \(M\) is closed. The interior of the exterior is
hyperbolic of finite volume by hyperbolization, with \(q\) cusps.
Its volume is at least \(qv_3\) by Adams \cite{Adams}.

Present \(M\) by integral surgery on a link with linking matrix
\(B\) of size \(m\), and move \(J\) off the surgery cores. Give
its components the integral diagram framings \(b_i\) inducing
their preferred framings in \(M\). Add
a small meridian with framing \(-N\) to each \(J_i\), with
\(N>0\) a multiple of all twist orders, which are finite by
Vafa's theorem \cite{Vafa}. The enlarged linking matrix has form
\[
 \begin{pmatrix}
 B & U & 0\\
 U^{\mathsf t} & P & I_q\\
 0 & I_q & -NI_q
 \end{pmatrix}.
\]
There is an integral \(m\)-by-\(q\) matrix \(Z\) with
\(BZ=U\) and \(U^{\mathsf t}Z=P\). Indeed the meridians of
the original link and of \(J\) present first homology of the
exterior of \(J\) in \(M\), with relation columns
\(\binom{B}{U^{\mathsf t}}\). The framed push-offs have columns
\(\binom{U}{P}\) and vanish there by Lemma~\ref{lem:cob}.
Subtracting the combinations specified by \(Z\) from the middle
basis vectors splits off \(B\) and leaves
\(\left(\begin{smallmatrix}0&I_q\\I_q&-NI_q\end{smallmatrix}\right)\).
The latter has signature zero, so the signature is unchanged, even
when \(B\) is singular.

Each new meridian has the effect of a zero-framed Kirby meridian.
Equation \eqref{eq:kirby} forces the enclosed component to have
color \(\one\) and contributes \(D^2\). The factor \(D^{2q}\)
cancels the normalization for the \(2q\) new components in
\eqref{eq:surgery}. This works for every category on the list.
Eliminating the meridians by the continued fraction rule \cite{GS}
changes the assigned diagram framing \(b_i\) to \(b_i+1/N\).
These are precisely the \(1/N\) fillings of Lemma~\ref{lem:cob}
in \(M\). The slopes have primitive coordinates \((1,N)\) in the
preferred bases and lengths tending to infinity. Hyperbolic Dehn
filling and volume convergence \cite{Thurston} give the desired
\(M'\) for all sufficiently large such multiples \(N\).
\end{proof}

For a computational reduction to hyperbolic manifolds with additional
restrictions on the Heegaard diagram see Ennes and Maria \cite{EM}.

\subsection{Surgery diagrams bounding rational homology balls}

\begin{lemma}\label{lem:K}
For an integrally framed oriented link \(L\subset S^3\) with \(m\) components,
there is a hyperbolic boundary \(M_L\) as in
Theorem~\ref{thm:TV}(4), with this same \(m\), such that
\begin{equation}\label{eq:ball}
 Z_{\C}(M_L)=D^{-1}K_{\C}(L).
\end{equation}
One \(M_L\) works simultaneously for any given finite list of
modular categories with common positive twist period \(e\).
\end{lemma}
\begin{proof}
Choose a short arc on each component in a separate small ball.
Place a split zero-framed unknot next to the arc and replace the
two parallel strands there by \(e\) positive full twists of the pair.
Orient the strands coherently and keep their individual framings
unchanged. In a two-strand braid these twists introduce only
crossings between the two strands. Deleting the original link
leaves a zero-framed unlink, and deleting the new components
leaves \(L\). The linking matrix of the resulting link is
\[
 B_e=\begin{pmatrix}B&e I_m\\ e I_m&0\end{pmatrix}
\]
for the original linking matrix \(B\). It is nonsingular and
has signature zero since the last \(m\) basis vectors span a
half-dimensional isotropic subspace.

For colors \(i,j\) the braid inserted on the two strands acts by
\[
 (c_{j,i}c_{i,j})^e
   =\theta_{i\otimes j}^{\,e}
     (\theta_i^{-e}\otimes\theta_j^{-e})=\id_{i\otimes j}
\]
by balancing and semisimplicity. The augmented Kirby sum therefore
equals \(D^{2m}K_{\C}(L)\), as each split Kirby-colored unknot has
value \(D^2\). By \eqref{eq:surgery} the surgery manifold already
has the value \eqref{eq:ball}.

Replace the new zero-framed unlink by dotted circles in the
four-dimensional handle description \cite{GS}. This preserves
the boundary. The resulting smooth four-manifold has one
zero-handle, \(m\) one-handles and \(m\) two-handles. Its cellular
differential from degree two to degree one is \(eI_m\),
given by the linking numbers with
the dotted circles. Thus its reduced integral homology is exactly
\((\mathbb Z/e)^m\) in degree one. Finally apply
Lemma~\ref{lem:hyper} and glue the resulting cobordism to this
filling. The homology remains the same.
\end{proof}

Taking \(L\) empty gives \(1/D\). Thus equality on the indicated
hyperbolic boundaries gives \(D\) and all \(K(L)\). The unknot
with framing \(+1\) then gives \(D\xi\). In particular these tests
recover the anomaly as well.

\subsection{Closed surface bundles in prescribed genera}\label{sub:bundles}

Let \(T_f\) be the mapping torus of an orientation-preserving
mapping class \(f\) of the closed connected oriented surface
\(S_g\). We give an exact conversion from a closed-manifold value
to a bundle value. Capping the pages of an open book along their
longitudes gives a surface bundle, but the surgery does not in
general preserve the invariant. A planar summand supplies a second
circle coordinate. Using it we obtain a new fibration for which
capping the pages requires only slopes of numerator one.

\begin{lemma}\label{lem:bundle}
Fix a connected closed oriented three-manifold \(M\) and a finite
list of modular categories with common positive twist period \(e\).
For every even \(b\ge2\) and all sufficiently large integers \(h\)
there is a bundle with closed fiber of genus
\begin{equation}\label{eq:genus}
 g=eh+(e-1)(b/2-1)
\end{equation}
such that, for each category on the list,
\begin{align}
 Z_{\C}(T_f)&=D^{b-1}Z_{\C}(M),\label{eq:bundle}\\
 H_1(T_f;\mathbb Z)&\cong H_1(M;\mathbb Z)\oplus\mathbb Z
                 \oplus(\mathbb Z/e)^{b-2}.\label{eq:bundlehom}
\end{align}
\end{lemma}
\begin{proof}
Choose an open book for \(M\) with connected binding and page
of genus \(h\). Such a book exists for every sufficiently large
\(h\). Start with Alexander's theorem and stabilize along arcs
between different boundary circles until the boundary is connected.
Two further stabilizations, first splitting a boundary component
and then joining the two, increase the genus by one. Stabilization
preserves the underlying manifold
\cite[Theorem 2.11 and Corollary 2.21]{Etnyre}.

Form the boundary connected sum of this page with a planar page
having \(b\) boundary circles and identity monodromy. Extend the
old monodromy by the identity. This gives an open book with page
\(F\) of genus \(h\) and \(b\) boundary circles on
\[
 Y=M\mathbin{\#}\,\mathop{\#}^{b-1}(S^1\times S^2).
\]
Indeed the planar book bounds the product of the planar page with
a disk, a four-dimensional one-handlebody. The co-core arc of the
joining band sweeps out a separating sphere after we cap its ends
in the binding solid tori. Cutting along this sphere recovers the
two summands with balls removed. The \(b-1\) inner binding circles
of the planar piece give a basis for the new free summand of
\(H_1(Y;\mathbb Z)\). The last binding circle is the connected sum
of the remaining planar binding and the old null-homologous binding.
The sum of all \(b\) oriented circles bounds the page.

Write the exterior as the mapping torus of the page monodromy
with time \(t\in\mathbb R/\mathbb Z\). Give the boundary circles
signs \(\epsilon_i\) with \(b/2\) of each sign. There is a smooth
map \(u:F\to\mathbb R/\mathbb Z\) of degree \(\epsilon_i\)
on each oriented boundary, constant on the old page and the joining
band. Prescribe its degrees on the inner circles, which generate
first homology of the planar piece. The last degree is forced by
their sum, and a homotopy makes the map constant near the attaching
arc. Thus \(u\) is invariant under the page monodromy.

Use the new circle map \([x,t]\mapsto et+u(x)\).
It is a submersion also on the boundary, hence a fibration.
On the planar side the monodromy is the identity, and the solutions
for \(t\bmod1\) over a fixed value give a pullback of the
degree-\(e\) circle covering. This cover is connected because
an inner boundary degree is one up to sign. On the old side \(u\)
is constant, giving \(e\) disjoint copies of the old page attached
along the \(e\) lifts of the joining band. Thus the new fiber
is connected with Euler characteristic \(e\chi(F)\). On each
boundary torus the map has degrees \(e,\epsilon_i\) on the
old meridian \(\mu_i\) and page longitude \(\lambda_i\).
Its fibers there are connected by coprimality. Fill along the
primitive kernel slopes
\[
                 \mu_i-\epsilon_i e\lambda_i .
\]
The fibration extends by disks since on each boundary torus it
is a circle fibration with connected fibers, hence a product in
suitable coordinates. The equation \(2-2g-b=e(2-2h-b)\) gives
\eqref{eq:genus}.

It remains to track the signature and homology. Start with a
surgery diagram of matrix \(B\) for \(M\) and \(b-1\) split
zero-framed unknots presenting the extra summands of \(Y\).
Draw the \(b\) binding circles with page framings and add a small
meridian of framing \(\epsilon_i e\) to each. This realizes the
desired slopes by the continued fraction rule. Let \(U,V\)
record linking numbers of the binding circles with the original
diagram and the split unknots, respectively, one column per
binding component. Write \(P\) for the page-framed block and
\(D_b=\operatorname{diag}(\epsilon_i e)\). The matrix is
\begin{equation}\label{eq:bundleB}
 \begin{pmatrix}
 B&0&U&0\\
 0&0&V&0\\
 U^{\mathsf t}&V^{\mathsf t}&P&I_b\\
 0&0&I_b&D_b
 \end{pmatrix}.
\end{equation}
After a change of basis in the split block,
\(V=(I_{b-1}\mid-\mathbf e)\), with \(\mathbf e\) denoting
a column of ones of the indicated size. Each column of \(U\) is
in the integral image of \(B\) since the binding classes project
to zero in \(H_1(M;\mathbb Z)\). The page push-offs together bound
a page in the binding exterior. The meridian presentation as in
Lemma~\ref{lem:hyper} therefore gives integral \(z,w\) with
\[
 \begin{pmatrix}U\\V\\P\end{pmatrix}\mathbf e
 =
 \begin{pmatrix} B&0\\0&0\\U^{\mathsf t}&V^{\mathsf t}\end{pmatrix}
 \binom{z}{w}.
\]

Replace the last binding basis vector by the sum of all \(b\)
binding vectors minus the first two blocks' combination specified
by \(z,w\). It has square zero and pairs only with the meridian
block, by a row of ones. Clear the pairings of the first \(b-1\)
binding vectors with \(B\) by subtracting old vectors using the
column condition on \(U\). Together with the split unknots those
binding vectors form a unimodular signature-zero block
\(\left(\begin{smallmatrix}0&I\\ I&*\end{smallmatrix}\right)\).
It splits off integrally without changing the residual block,
since the lower right corner of its inverse vanishes and only
the second set of vectors couples to the remainder. Besides \(B\)
there remains
\[
 R_b=\begin{pmatrix}0&\mathbf e^{\mathsf t}\\
                     \mathbf e&D_b\end{pmatrix}.
\]
It has signature zero since \(D_b\) does and
\(\mathbf e^{\mathsf t}D_b^{-1}\mathbf e=0\). For its cokernel
write \(x\) for the first generator and \(y_i\) for the others.
The relations are \(x+e\epsilon_i y_i=0\) and \(\sum_i y_i=0\).
Eliminate \(x\), keep \(\epsilon_b y_b\) free and use the differences
\(\epsilon_i y_i-\epsilon_b y_b\) for \(i<b\). These are killed
by \(e\) and subject to one relation with coefficients \(\pm1\).
This proves \eqref{eq:bundlehom}.

Each added Kirby meridian acts as a zero-framed meridian. The
unchanged signature and the factor \(D^{2b}\) cancel the change
of normalization relative to \(Y\). The \(b-1\) split zero-framed
unknots in the presentation of \(Y\) contribute the factor
\(D^{b-1}\) relative to \(M\), giving \eqref{eq:bundle}.
\end{proof}

\begin{lemma}\label{lem:volume}
For any bundle \(T_f\) with closed fiber of genus at least two,
any finite list of modular categories and any \(V>0\), there is a
hyperbolic bundle with the same fiber, the same action on integral
first homology of the fiber and the same invariants for all
categories on the list, of volume greater than \(V\).
\end{lemma}
\begin{proof}
Let \(e\) be a common twist period. In the mapping class group
let \(N\) be the subgroup generated by \(e\)-th powers of twists
about essential separating curves. It is infinite and normal.
Right multiplication of \(f\) by one of these generators or its
inverse is surgery of coefficient \(1/e\) or \(-1/e\) on the
curve in a fiber, measured from the surface framing. This is
the usual twist surgery rule: cutting the bundle at the fiber
and twisting the gluing in an annulus changes the meridian of
a tubular neighborhood of the core by one surface longitude per
twist, with sign fixed by direction
\cite[topological argument in the proof of Theorem 5.7]{Etnyre}.
The curve bounds a subsurface of the fiber, so the surface
longitude is the preferred zero longitude. The linking-matrix
and Kirby-meridian calculation in Lemma~\ref{lem:hyper} uses only
this vanishing in the exterior and the twist period. It applies
to either sign and preserves every value on the list. Separating
twists also act trivially on first homology. Iteration gives these
two properties throughout \(fN\).

We give details that the coset contains pseudo-Anosov elements
of unbounded volume. Use the curve graph with its path metric.
The full action is acylindrical and nonelementary on this
Gromov hyperbolic graph by Masur--Minsky and Bowditch
\cite{MM,Bow}. By \cite[Lemma 7.1 and Theorem 1.1]{Osin},
\(N\) contains two loxodromic elements with disjoint fixed-point
pairs on the boundary. Indeed every infinite normal subgroup is
\(s\)-normal, meaning that its intersection with every conjugate
is infinite.

There exists a loxodromic \(a\in N\) with \(f a^+\ne a^-\),
where \(a^+,a^-\) are the attracting and repelling endpoints.
Otherwise \(f\) exchanges the two endpoints of every such element,
by applying the assertion also to its inverse. For independent
loxodromics \(a,c\) the endpoints of \(c^j a c^{-j}\) both tend
to \(c^+\) as \(j\to\infty\) by north--south dynamics. This
would give \(f c^+=c^+\), a contradiction.

Put \(u_k=f a^k\) and fix a vertex \(o\). Then \(u_k o\) tends
to \(f a^+\), and \(u_k^{-1}o\) tends to \(a^-\). In particular
\((u_k^{-1}o,u_k o)_o\le C\) for some \(C\), where
\((x,y)_z=(d(x,z)+d(y,z)-d(x,y))/2\).
Write \(\delta\) for a hyperbolicity constant in the Gromov
product inequality. If \(L=d(o,u_k o)>2(C+\delta)\), then
\[
 d(o,u_k^j o)\ge j\bigl(L-2(C+\delta)\bigr)\qquad(j\ge1).
\]
Indeed write \(x_j=u_k^jo\). Inductively
\((x_0,x_{j+1})_{x_j}\le C+\delta\): this holds at \(j=1\),
and the preceding bound on the product gives
\((x_0,x_{j-1})_{x_j}\ge L-C-\delta>C+\delta\).
Now \((x_{j-1},x_{j+1})_{x_j}\le C\) gives the induction step
by the product inequality. Summing the resulting distance increments
gives the display.

Thus the stable curve-graph lengths
\(\lim_{j\to\infty}d(o,u_k^jo)/j\) tend to infinity as \(k\)
increases. A mapping class with positive such length is
pseudo-Anosov, since a periodic or reducible class has a power
fixing a curve. To compare with volume, the stable length in the
pants graph bounds the stable curve-graph length from above up
to a constant. Indeed consecutive pants decompositions share a
curve, and the curves of a decomposition have diameter at most
one. The pants graph is quasi-isometric to Teichm\"uller space
with its Weil--Petersson metric by \cite[Theorem 2.1]{Brock}.
The comparison is coarsely equivariant: a decomposition is sent to
a surface on which all its curves are short, and the sets of such
choices have uniformly bounded diameter by
\cite[Proposition 2.2(2)]{BrockCore}. Equivalently, choose a
short decomposition at one point and transport it along its orbit.
Dividing the distance comparisons by the iterate gives a lower
bound on stable Weil--Petersson length by a positive multiple of
stable curve-graph length. The infimum of single-step displacements
is at least the stable length. Brock's volume comparison
\cite[Theorem 1.1]{Brock} now gives unbounded hyperbolic volume.
All constants here may depend on the fixed genus.
\end{proof}

\begin{proposition}\label{prop:bundle}
Fix a positive common twist period \(e\) for a finite list of
modular categories.
For any integrally framed link \(L\), for every sufficiently large
genus \(g\), and with volume greater than any prescribed bound,
there is a hyperbolic bundle \(T_f\) with closed fiber of genus \(g\)
such that
\begin{equation}\label{eq:traceK}
 b_1(T_f)=1,\qquad e^2\operatorname{Tor} H_1(T_f;\mathbb Z)=0,
 \qquad Z_{\C}(T_f)=D^{b-2}K_{\C}(L)
\end{equation}
for every category on the list. Here \(b=2s\) is determined by
\(g,e\) alone, with \(1\le s\le e\) and \(s-1\equiv-g\bmod e\).
\end{proposition}
\begin{proof}
Apply Lemma~\ref{lem:bundle} to the surgery manifold of matrix
\(B_e\) in the proof of Lemma~\ref{lem:K}, before the concordance
construction. Its invariant is already \(D^{-1}K_{\C}(L)\). Its
first homology is killed by \(e^2\), since
\[
 B_e\begin{pmatrix}0&eI_m\\ eI_m&-B\end{pmatrix}=e^2I_{2m}.
\]
If \(h_0\) is a starting page genus for a connected binding, all
\(g\ge eh_0+(e-1)^2\) admit the required \(h\ge h_0\) in
\eqref{eq:genus} with the indicated choice of \(s\).
Apply \eqref{eq:bundle} and \eqref{eq:bundlehom}, then use
Lemma~\ref{lem:volume} for \(g\ge2\). The first homology
of a mapping torus is the direct sum of \(\mathbb Z\) and the
cokernel of \(f_*-\id\) on first homology of the fiber, so the
group is preserved.
\end{proof}

The factor in \eqref{eq:traceK} is independent of \(L\) at a
fixed genus. For each \(L\) use the proposition at the same
sufficiently large genus for \(L\) and for the empty link.
The ratio of their values is exactly \(K_{\C}(L)\).
Consequently proportionality of the bundle values at each genus
in any unbounded set recovers all \(K(L)\). The zero-framed unknot
then gives \(D^2\), and the positive square root gives \(D\).

In general the torsion in the test manifolds is essential.
Take untwisted pointed categories for \(G=\mathbb Z/p^2\) and
\(G=(\mathbb Z/p)^2\), for a prime \(p\). For abelian \(G\),
the state sum is \(|\Hom(H_1(M;\mathbb Z),G)|/|G|\), since the
flat edge labelings are the one-cocycles and the normalization
divides by the number of vertex labelings. These values agree on
every \(M\) without \(p\)-torsion in its first homology. Yet the
groups of invertible objects in the two centers, \(G\times\widehat G\),
have different exponents. In particular neither integral homology
spheres nor bundles with first homology \(\mathbb Z\) alone suffice
for the general theorem.

\subsection{The projective action on closed surfaces}\label{sub:projective}

We now remove the choice of lifts of the mapping classes. In this
subsection the central charges may be arbitrary. Write \(V_g\) for
the unmarked state space of \(S_g\). For a simple closed curve
\(c\) let \(R_c\) act by \(\theta_i\) on the summand with label
\(i\) in factorization along \(c\). Reversing the orientation of
\(c\) exchanges dual labels and gives the same operator. We use
the twist direction for which this operator represents a Dehn
twist in \(\operatorname{PGL}(V_g)\).

We use the modular functor factorization and twist rules, the
Verlinde dimension formula and the graph cobordism construction
\cite{BK,Tur}. In particular curve operators are natural under
transport by mapping classes. For any lift of \(f\), conjugation
carries \(R_c\) to \(R_{f(c)}\) exactly, since it carries each
label projection to the corresponding projection. The same fact
follows by drawing the loop operator in \eqref{eq:curve} below.

\begin{lemma}\label{lem:lantern}
In genus \(g\ge3\) any linear map implementing an isomorphism
of projective representations intertwines the \(R_c\) for all
nonseparating \(c\), with no scalar ambiguity.
\end{lemma}
\begin{proof}
For each nonseparating \(c\), the intertwining initially holds up
to a scalar. By the transport rule and transitivity on these curves,
the scalar \(\lambda\) is the same for every such \(c\).
Embed a sphere with four holes so its complement is connected,
of genus \(g-3\) with four holes. All seven curves in the lantern
relation are nonseparating in the closed surface.

The lantern relation holds exactly for the indicated lifts.
Indeed, after cutting at the four boundaries use three incoming
labels \(i,j,k\) and one outgoing label \(l\). In the planar
block, a twist about two holes is the pure braid encircling
the pair, multiplied by the two individual twists, by balancing.
Choose the three pair curves in the order of the pure braid
generators \(A_{12},A_{13},A_{23}\), whose product is the full
twist on three strands. The latter acts by
\(\theta_l/(\theta_i\theta_j\theta_k)\).
Thus the product of the three pair operators acts by
\(\theta_i\theta_j\theta_k\theta_l\), the product of the four
boundary operators. This holds on every summand after gluing.
Intertwining gives \(\lambda^3=\lambda^4\), as required.
\end{proof}

\begin{lemma}\label{lem:charge}
If the projective representations are isomorphic in an unbounded
set of genera, the multiplicative central charges have equal
squares.
\end{lemma}
\begin{proof}
Take curves \(a,b\) meeting once on a one-holed torus. Put
\(W=(R_a R_b R_a)^2\), and attach a complementary surface of
genus \(h\) with one boundary. By Lemma~\ref{lem:lantern} the
two traces of \(W\) on the resulting closed surface agree for
unbounded \(h\). For each category this trace is
\[
 \sum_i \tr(W\mid V_{1,i})\dim V_{h,i^*},\qquad
 \dim V_{h,i^*}=\sum_j S_{i^*j}S_{0j}^{\,1-2h},
 \qquad S=\widetilde S/D,
\]
where \(V_{h,i^*}\) denotes the one-boundary space with the
indicated label. The operator on the first factor is independent
of \(h\) since it is defined by the local label projections.
The difference of the traces is therefore a finite linear
combination of powers of positive numbers \(S_{0j}^{-2}\).
Combine terms with the same base and successively divide by
the largest remaining power along the unbounded sequence.
All coefficients vanish.

In particular the traces agree for \(h=0\), when the complementary
disk leaves just the unit summand. On the closed torus the two
twist operators have matrices \(T=\operatorname{diag}(\theta_i)\)
and \(STS^{-1}\). The modular identities give
\[
 \bigl(TSTS^{-1}T\bigr)^2=\xi^2 C ,
\]
where \(C=S^2\) is charge conjugation. Indeed the positive
Gauss sum identity gives \(STS=\xi T^{-1}S^{-1}T^{-1}\)
for the positive Hopf matrix, and replacing \(S\) by its inverse
leaves the conjugate of \(T\) unchanged. The trace is thus
\(\xi^2\) times the number of self-dual simples. This integer is
positive, and \(|\xi|=1\) by the product formula for the two Gauss
sums. Equality of traces proves the assertion.
\end{proof}

\begin{lemma}\label{lem:chargecancel}
Suppose the two charges have equal squares and the projective
representations in a genus \(g\ge3\) are isomorphic. The oriented
invariants agree on every genus-\(g\) mapping torus with odd
first Betti number.
\end{lemma}
\begin{proof}
Use a word of Dehn twists about nonseparating curves and their
inverses for the monodromy \cite[Theorem 4.1]{FM}. We recall how
to compare its operator trace to surgery, keeping track of
the parity of every anomaly exponent.

On the product cylinder let \(L_c(q)\) be insertion of a
Kirby-colored copy of \(c\) at a fixed level with framing \(q\)
relative to the surface. For \(s=\pm1\),
\begin{equation}\label{eq:curve}
 R_c^s=D^{-1}\xi^s L_c(-s).
\end{equation}
In the channel \(i\) the loop has eigenvalue
\[
 d_i^{-1}\sum_j d_j\theta_j^{-s}\widetilde S_{ij}
     =D\xi^{-s}\theta_i^s
\]
by the modular identities. This proves \eqref{eq:curve}.
Place the \(k\) curves at successive levels, with framings
\(-s_1,\ldots,-s_k\), and close the product cylinder by the
identity to obtain a framed link \(J\) in \(Y=S_g\times S^1\).
Choose the order and signs so that surgery gives the desired
bundle, by the twist surgery rule. The product of the corresponding
\(R_c^s\) in the order of composition has trace
\[
 D^{-k}\xi^{\sum s_i} Z_{\C}(Y,J_\Omega).
\]
Here we close the identity cylinder with interior ribbons, not a
cylinder with the monodromy as gluing map. The trace gluing has
zero Maslov correction since the action on homology is the
identity. The calculation in \cite[Chapter IV, Theorems 7.1 and 7.2.1 and their proofs]{Tur}
is unchanged by interior ribbons, as the corrections depend only
on the boundary homology maps.

Write \(B\) for an integral surgery matrix presenting \(Y\) and
\(B'\) for the enlarged diagram including \(J\) with its prescribed
framings. Formula \eqref{eq:surgery} identifies the invariant of
the bundle with this product trace times
\[
             \xi^{\sgn B-\sgn B'-\sum s_i}.
\]
Over the rationals signature has the parity of rank, and the
nullities are the first Betti numbers. The exponent is therefore
congruent modulo two to \(b_1(T_f)-b_1(Y)\), which is even since
\(b_1(Y)=2g+1\). By Lemma~\ref{lem:lantern} the product traces
agree, and the even power is common to the two categories.
\end{proof}

It follows from Lemmas~\ref{lem:charge} and \ref{lem:chargecancel}
that condition (6) in Theorem~\ref{thm:RT} gives (5). The restriction
to first Betti number one is useful here for a second reason.
It removes the possible sign of the charge before any value
has been reconstructed.

\section{Recovery of normalized colored link values}

In the unitary case, Lai and Feng \cite{LF} already use band surgery
to recover joint moments and match colors. See in particular
\href{https://github.com/bryango/umtc-anyon-reconstruction/blob/5fc623d41bc3f2257c50a06a999eb1d9a3de3239/UMTC/Surgery/Moments.lean#L33-L78}{their band-sum identities}
and
\href{https://github.com/bryango/umtc-anyon-reconstruction/blob/5fc623d41bc3f2257c50a06a999eb1d9a3de3239/UMTC/Detection/LinkMatching.lean#L59-L102}{their matching criterion}.
Here the positive weights \(d_i^2\) still recover the normalized
arrays when some \(d_i\) are negative. We must then determine the
missing signs and reconstruct the category without an inner product.

For an ordered link let
\[
 f_L(i_1,\ldots,i_m)
   =\frac{F_{\C}(L;i_1,\ldots,i_m)}{d_{i_1}\cdots d_{i_m}}.
\]
The point of this normalization is that one can tie many prescribed
occurrences of a color together using only the uncolored surgery sums.
A direct band sum would generally change the value if the colors are
linked elsewhere. A meridian around the two sides of the band removes
that interaction.

\begin{lemma}\label{lem:moments}
For any positive integer \(r\), any finite list of ordered framed
links \(L_\nu\) and any map \(a_\nu\) from the components of \(L_\nu\)
to \(\{1,\ldots,r\}\), the data \(D,K\) determine
\begin{equation}\label{eq:moments}
 \sum_{i_1,\ldots,i_r\in I}
   \left(\prod_{j=1}^r d_{i_j}^2\right)
   \prod_\nu f_{L_\nu}\bigl((i_{a_\nu(k)})_k\bigr).
\end{equation}
\end{lemma}
\begin{proof}
Take the split union of all the \(L_\nu\).
For each unused name insert a zero-framed unknot with that name.
Its normalized value is one. Let \(m_j\ge1\) count the occurrences
of name \(j\) in this enlarged split union.
Join the \(m_j\) components bearing name \(j\)
to one component by \(m_j-1\) oriented bands along a tree.
Use distinct short subarcs for all attachments. The bands may be
chosen disjoint from one another and from the rest of the link by
taking narrow ribbons along disjoint paths in three-space. Their
two sides run with opposite orientations. Choose the framing on each
side by transport along the band, with the original framing on the
attaching arcs. Add a small zero-framed meridian around both sides
of each band, away from its ends.

In the Kirby sum for the new link, fix the simple colors \(i_j\)
on the joined components and sum the meridian colors first.
A meridian sees \(i_j\otimes i_j^*\), up to order.
Projection onto its unit summand is a cap followed by a cup divided
by \(d_{i_j}\), since a closed pair evaluates to \(d_{i_j}\).
It restores the two original arcs with factor \(D^2/d_{i_j}\).
One can see this inside a thickening of the band, a ball in which
the two parallel sides are vertical and the old arcs lie at the two
ends. After the projection the two bent ends retract independently
along the band, with their transported framings. This also works for
bands joining components of the same link.

It follows that the resulting Kirby evaluation is
\[
 \sum_{\mathbf i}
 \prod_j\left[d_{i_j}
     \left(\frac{D^2}{d_{i_j}}\right)^{m_j-1}\right]
 \prod_\nu F_{\C}\bigl(L_\nu;(i_{a_\nu(k)})_k\bigr).
\]
Substitution of \(F\) in terms of \(f\) gives
\(D^{2\sum_j(m_j-1)}\) times \eqref{eq:moments}.
\end{proof}

\begin{proposition}\label{prop:matching}
If \(D,K\) coincide for two modular categories, there is a bijection
of their simple labels identifying all \(f_L\) simultaneously.
It matches the units, the twists and the squared dimensions.
\end{proposition}
\begin{proof}
For each \(r\) and each finite list of coordinates
\(f_L((i_{a(k)})_k)\), place mass \(\prod_j d_{i_j}^2\) at the array
arising from each tuple \((i_1,\ldots,i_r)\).
By Lemma~\ref{lem:moments}, all polynomial moments of these finite
measures agree. For any point of the union of the two supports, a
polynomial taking value one there and zero at the other points is a
product of normalized affine coordinate differences. Thus the supports
agree, using positivity of the masses to retain every tuple.

Include all entries on the \(r\) names of the normalized Hopf array
\(H_{ij}=\widetilde S_{ij}/(d_i d_j)\).
The largest \(r\) for which an invertible array occurs equals the
number of simples: the full matrix is invertible and a repeated
label gives repeated rows. Take this common \(r\) and a tuple listing
all labels on one side. A matching tuple on the other side must
list all labels as well. Each finite list of further coordinates
therefore has a matching permutation. Since the permutation set is
finite, one permutation works for every link and every assignment.

The unit is the unique all-ones row of \(H\).
A once-positively-framed unknot gives the twist. Finally the vector
\(w_i=d_i^2\) is the unique solution of
\(Hw=D^2 e_0\) by the Hopf identity.
\end{proof}

\section{The sign left by uncolored surgery}\label{sec:parity}

\begin{lemma}\label{lem:signs}
Under the hypotheses of Proposition~\ref{prop:matching}, after using
its bijection write \(d'_i=\eps_i d_i\), where primes refer to \(\E\).
The signs \(\eps_i\) define a parity by \(\eps_i=(-1)^{a(i)}\).
The bijection preserves duality and all fusion multiplicities.
\end{lemma}
\begin{proof}
Set \(\Delta=\operatorname{diag}(\eps_i)\).
The identity \(H'=H\) gives
\(\widetilde S'=\Delta\widetilde S\Delta\).
Squaring gives \(C'=\Delta C\Delta\). Since both charge conjugation
matrices are permutation matrices, they coincide and
\(\eps_{i^*}=\eps_i\).
The Verlinde formula in our normalization is
\[
 N_{ij}^k=\frac1{D^2}\sum_{t\in I}
 \frac{\widetilde S_{it}\widetilde S_{jt}\widetilde S_{k^*t}}{d_t}.
\]
Hence \((N')_{ij}^k=\eps_i\eps_j\eps_k N_{ij}^k\).
Both sides are nonnegative integers, so the sign is positive on
every nonzero fusion channel. This proves both assertions.
\end{proof}

\begin{lemma}\label{lem:linksign}
For any parity \(a\), the category \(\C^a\) of \eqref{eq:sign}
is modular. Its simple dimensions are \(\eps_i d_i\), and
\[
 F_{\C^a}(L;i_1,\ldots,i_m)
   =\left(\prod_{j=1}^m\eps_{i_j}\right) F_{\C}(L;i_1,\ldots,i_m).
\]
Consequently \(Z_{\C^a}=Z_{\C}\) on all connected closed oriented
three-manifolds.
\end{lemma}
\begin{proof}
The sign is a bicharacter, so the new braiding satisfies both
hexagons. Double braidings are unchanged, hence so are nondegeneracy
and the balancing equation. Compatibility of the twist with duality
also persists. On a homogeneous object \(X\), the Drinfeld isomorphism
to the double dual uses one crossing with \(X^*\) and acquires the
factor \((-1)^{a(X)}\). The pivotal isomorphism obtained from this
map and the unchanged twist acquires the same factor. This gives
the dimension formula.

Present the oriented link as a braid closure with framing corrections.
Suppose the braid has \(h\) odd strands, closing to \(t\) odd components.
Each crossing of two odd strands, positive or negative, contributes
one minus sign. Their product is the sign of the permutation of the
odd strands, namely \((-1)^{h-t}\). Indeed, deleting all even strands
turns precisely these crossings into the generators of a braid on the
remaining strands. Closing the braid by the pivotal trace gives the
additional factor \((-1)^h\). Framing corrections are unchanged, so
the total factor is \((-1)^t\).

In the Kirby sum each component receives this sign twice, once from
the evaluation and once from the dimension in \(\Omega\). Both
\(D\) and \(\xi\) are unchanged, so \eqref{eq:surgery} gives the
asserted equality.
\end{proof}

\subsection{Unmarked cobordisms}

\begin{proposition}\label{prop:unmarked}
The projective representations of \(\C\) and \(\C^a\) on closed
unmarked surfaces are isomorphic in each genus. If \(\xi=1\),
their oriented Reshetikhin--Turaev theories on unmarked surfaces
and undecorated cobordisms are isomorphic as symmetric monoidal
functors.
\end{proposition}
\begin{proof}
The proof for links extends to closed ribbon graphs with coupons
provided we remember the order of the ports on each coupon.
Use the symmetric ribbon category of finite-dimensional
\(\mathbb Z/2\)-graded vector spaces, with the Koszul braiding,
ordinary left duality and identity twist. Write \(l_0,l_1\)
for its coordinate lines in the two degrees, with their standard
basis vectors. They have ribbon dimensions \(1,-1\).

Give a closed graph \(\Gamma\) simple edge colors and nonzero
coupons. Replace the edge of color \(i\) by \(l_{a(i)}\), and
each coupon by the map taking the ordered tensor of basis vectors
to the corresponding tensor at the output, using dual bases at
dual ports. The two degrees agree at each coupon by the grading.
The evaluation of this auxiliary graph in \(S^3\) is a sign
\(\eta(\Gamma)\). It depends only on the abstract graph with its
port data and orientations. Crossing changes do not affect it
because the braiding is symmetric, and changes of framing do not
affect it because the twist is the identity. Indeed one may fix
disjoint balls about the coupons in standard positions and pass
between any two systems of connecting arcs in their complement by
isotopies, crossing changes and ribbon twists. This follows by
generic homotopy of the cores in the simply connected complement
of the open balls. In particular \(\eta\) is multiplicative on
disjoint unions, regardless of linking.

On evaluating \(\Gamma\) in \(S^3\), the change from \(\C\)
to \(\C^a\) multiplies the scalar by \(\eta(\Gamma)\). To see
this, send a homogeneous \(X\) to \(X\boxtimes l_{a(X)}\) in
the product of \(\C\) with the auxiliary category, extending by
sums. With the basis identifications of the lines this is a ribbon
functor from \(\C^a\). In a surgery presentation of any closed
three-manifold with a graph in it, each extra surgery component
of color \(i\) contributes \(\eps_i\) to the sign. This cancels
the change of its Kirby coefficient as in Lemma~\ref{lem:linksign}.
Thus the closed decorated invariant too changes by
\(\eta(\Gamma)\), independently of the presentation.

Use the same auxiliary Lagrangians on the surfaces on both sides
in the presence of an anomaly. The gluing corrections in the graph
theory \cite[Chapter IV, Sections 6--7]{Tur} are identical since
they depend on the topological gluing data and on \(\xi\), which
has not changed. For a closed unmarked surface \(\Sigma\), states from cobordisms
\(W:\varnothing\to\Sigma\) with closed interior graphs span the
state space by the graph construction of the modular functor
\cite[Chapter IV]{Tur}, as used for centers in
\cite[Section 13.6]{TV}. We may resolve all edges into simples
by inserting inclusions and projections. Send each spanning state
to
\[
 [W,\Gamma]_{\C}\ \longmapsto\
          \eta(\Gamma)[W,\Gamma]_{\C^a}.
\]
Doing the same on \(-\Sigma\) preserves all pairings of these
generators. Indeed the two graphs remain disjoint after gluing,
and the two factors cancel the sign of the closed evaluation.
The pairings are perfect and the indicated vectors span on each
side, so the prescription descends to an isomorphism. Composition
with an undecorated cobordism keeps the same abstract graph, and
disjoint union multiplies the signs. In particular mapping cylinders
are intertwined projectively. When \(\xi=1\) the same construction
on ordinary oriented cobordisms gives the asserted natural monoidal
isomorphism.
\end{proof}

In particular, under Proposition~\ref{prop:matching} every ordinary
colored link evaluation for \(\C^a\) agrees with its counterpart for
\(\E\). The next section shows that this information is complete.

\section{Reconstruction from all colored links}\label{sec:orbit}

Delaney and Tran \cite[Question 5.1]{DT} ask whether a set of
framed links can give a complete invariant of modular tensor
categories. For simple-color tensors compared under one common
permutation, as in the relabeling test of \cite[Definition 2.2]{DT},
the full set works. The complementary result in \cite{Finite} rules out
a single finite list across all ranks, even for unitary categories.
Here the quantifier is over all links and the conclusion realizes
the prescribed labeling.

\begin{theorem}\label{thm:colored}
Let two complex modular categories admit a bijection of their simple
objects preserving the evaluations of every framed oriented link
in \(S^3\) with every assignment of simple colors.
There is a ribbon equivalence inducing this bijection.
\end{theorem}

The main issue is to detect relative positions of multiplicity spaces.
When \(k\) occurs several times in \(i\otimes j\), an individual
trivalent vertex \(k\to i\otimes j\) involves an arbitrary choice
of vector. A pair of vertices, summed over a basis and its algebraic
dual, can instead be implemented by a small link. We first explain
which pairs are needed and why they suffice without an inner product.

\subsection{Closed orbits of the fusion and braiding matrices}

Unknots and Hopf links give \(d_i,\theta_i,\widetilde S\).
The unit is distinguished by the normalized Hopf matrix, duals by
\(\widetilde S^2\), and fusion by the Verlinde formula. Use the same
simple labels and the same vector spaces
\[
 V_{ij}^k=\Hom(k,i\otimes j)
\]
of the resulting dimensions in both categories. More precisely,
identify each category with a semisimple linear category of tuples
of vector spaces, one for each simple label. The tensor product is
specified by the spaces \(V_{ij}^k\): its \(k\)-th multiplicity space
on objects \(X,Y\) is
\(\bigoplus_{i,j}X_i\otimes Y_j\otimes V_{ij}^k\).
Use the unit constraints to identify \(V_{0i}^i,V_{i0}^i\) with
\(\CC\) and use normalized unit constraints throughout.

The associator and braiding are represented by isomorphisms
\begin{align*}
 F_l^{ijk}&:\bigoplus_u V_{ij}^u\otimes V_{uk}^l
             \longrightarrow \bigoplus_v V_{jk}^v\otimes V_{iv}^l,\\
 R_{ij}^k&:V_{ij}^k\longrightarrow V_{ji}^k .
\end{align*}
For example, the input of the first map represents \(l\to(i\otimes
j)\otimes k\) by composition of two splitting maps. Include both
maps and their inverses as coordinates in the direct sum \(W\) of
all corresponding spaces of linear maps. We use only nonzero
multiplicity spaces. The group
\[
 H_0=\prod_{i,j\ne0,\,k}\GL(V_{ij}^k)
\]
acts by the tensor changes of coordinates. Unit-input spaces carry
no change of basis. This is the usual gauge action. Points of one
orbit describe braided equivalent categories with the indicated
labeling. Conversely, a gauge transformation provides precisely the
tensor constraints of such an equivalence on the underlying identity
linear functor. Since twists are prescribed on simples, a braided
equivalence with this labeling also preserves the twists.

\begin{lemma}\label{lem:closed}
The orbit in \(W\) of the data of a braided fusion category with
normalized unit constraints is Zariski closed.
\end{lemma}
\begin{proof}
We give the closedness argument to spell out the role of rigidity
in the ambient vector space. Compare \cite[Lemma 3.3]{HT} for fusion
data. At a point of the orbit closure, inverse identities, pentagons,
hexagons and unit identities still hold because all these relations are
polynomial in the listed coordinates. We verify that the resulting
semisimple monoidal category is rigid.

For each \(i\) fix a nonzero vector \(b_i\in V_{i,i^*}^0\) and its
dual projection \(p_i:i\otimes i^*\to\one\), with \(p_i b_i=1\).
Using \(b_i\) and \(p_{i^*}\) as prospective coevaluation and
evaluation gives the two snake maps
\begin{align*}
 i&\xrightarrow{b_i\otimes 1}(i\otimes i^*)\otimes i
 \xrightarrow{F} i\otimes(i^*\otimes i)
 \xrightarrow{1\otimes p_{i^*}} i,\\
 i^*&\xrightarrow{1\otimes b_i}i^*\otimes(i\otimes i^*)
 \xrightarrow{F^{-1}}(i^*\otimes i)\otimes i^*
 \xrightarrow{p_{i^*}\otimes 1}i^* .
\end{align*}
Their scalars \(s_i,t_i\) are polynomial. At every point of the orbit
they are equal and nonzero since each of the two chosen maps is a
nonzero multiple of an actual duality map. The equality persists on
the closure. Moreover \(s_i s_{i^*}\) is invariant. Indeed, the two
one-dimensional changes of basis on the channels of \(b_i,b_{i^*}\)
enter \(s_i\) as a ratio and \(s_{i^*}\) as the reciprocal ratio.
For \(i=i^*\) the factors cancel already in \(s_i\).
Thus every \(s_i\) stays nonzero. Replacing \(p_{i^*}\) by
\(s_i^{-1}p_{i^*}\) gives both snake identities. These duals on simples
give rigidity on direct sums.

Every point of the closure therefore describes a braided fusion
category. Its stabilizer in \(H_0\) consists of braided tensor structures
on the identity linear functor with specified unit map. There are only
finitely many isomorphism classes of such structures by rigidity of
tensor functors \cite[Theorem 2.31]{ENO}. A monoidal natural
isomorphism between braided tensor functors requires no additional
braiding data. Within one isomorphism class the structures are related
by scalars \(\lambda_i\in\CC^\times\) with \(\lambda_0=1\), acting
by the ratios \(\lambda_i\lambda_j/\lambda_k\) on the channels.
The kernel is finite. If \(\lambda_i\lambda_j=\lambda_k\) whenever
\(N_{ij}^k>0\), then every positive power of \(\lambda_i\) occurs
among the \(|I|\) scalars, by considering tensor powers of \(i\).
Its order is therefore at most \(|I|\).

It follows that every stabilizer has dimension \(|I|-1\).
All orbits in the closure have the same dimension as the original
one. Since a boundary orbit of an algebraic group orbit has strictly
smaller dimension, the boundary is empty.
\end{proof}

\subsection{Realization of gauge invariants by links}

Two distinct closed \(H_0\)-orbits in \(W\) can be separated by
an invariant polynomial. For completeness, the Nullstellensatz gives
a polynomial with values zero and one on the two disjoint closed
sets. Average it over a product of unitary groups in \(H_0\).
The average is a polynomial of no greater degree with the same two
values. It is \(H_0\)-invariant by Zariski density of the compact
subgroup. This auxiliary averaging uses arbitrary bases and places
no metric hypothesis on the categories.

Polarize each homogeneous part. The first fundamental theorem for
the general linear group \cite{Weyl} applied separately to each
factor of \(H_0\) states that the resulting invariants are spanned
by complete contractions. Concretely, take a product of entries of
blocks of \(F,R,F^{-1},R^{-1}\). Pair every output index of each
\(V_{ij}^k\) with an input index of that very space and sum each
pair over a common basis index. The one-dimensional spaces fixed
by the unit constraints require no pairing. This description follows
by expanding each space of matrices as a sum of tensor products of
multiplicity spaces and their duals.

\begin{lemma}\label{lem:contractions}
Each such contraction is a linear combination of colored link values
with coefficients determined by the dimensions and \(D\).
\end{lemma}
\begin{proof}
Use a basis \(b_\alpha:k\to i\otimes j\) of a multiplicity space and
the algebraic dual basis \(p_\alpha:i\otimes j\to k\), defined by
\(p_\alpha b_\beta=\delta_{\alpha\beta}\id_k\). The pairing is perfect
by semisimplicity. Temporarily use trivalent coupons labeled by these
maps.

An entry of \(F_l^{ijk}\) is a closed ribbon graph divided by \(d_l\).
Split \(l\) twice, apply the associator, merge twice along the output
tree with the dual projections, and close the resulting endomorphism
of \(l\) by its trace. Explicitly, if \(\alpha,\beta\) index
\(V_{ij}^u,V_{uk}^l\) and \(\gamma,\delta\) index
\(V_{jk}^v,V_{iv}^l\), the endomorphism is
\[
 p_\delta(1_i\otimes p_\gamma)\,
 \alpha_{i,j,k}\,(b_\alpha\otimes 1_k)b_\beta ,
\]
where \(\alpha_{i,j,k}\) denotes reassociation. Reassociation is
implemented by changing parentheses in the ribbon diagram.
An entry of \(R_{ij}^k\) uses one split, one crossing and one merge,
with trace divided by \(d_k\). The inverse matrices use the reverse
trees or the inverse crossing. Vertices coming from a normalized
unit constraint are straight strands after erasing the unit.
The product of the resulting scalars is represented by a split
union with the indicated dimension denominators.

Each paired index now occurs on one split and one merge of the
same type. Put \(Y=(i\otimes j)\otimes k^*\) and bend the \(k\)-leg
of each coupon to form
\[
 u_\alpha=(b_\alpha\otimes 1_{k^*})\operatorname{coev}_k:
      \one\to Y,\qquad
 v_\alpha=\widetilde{\operatorname{ev}}_k(p_\alpha\otimes 1_{k^*}):
      Y\to\one .
\]
Here the tilde denotes the right evaluation and
\(\widetilde{\operatorname{ev}}_k\operatorname{coev}_k=d_k\).
The two families are bases by rigidity, and
\(v_\alpha u_\beta=d_k\delta_{\alpha\beta}\id_{\one}\).
It follows that
\begin{equation}\label{eq:pair}
 \sum_\alpha u_\alpha v_\alpha
   =d_k P_{\one}(Y)
   =\frac{d_k}{D^2}\,
       \bigl(\text{Kirby meridian about the three strands of }Y\bigr).
\end{equation}
Indeed the first sum is \(d_k\) times the identity on the unit
summand, including every copy, and vanishes on its complement.
The second identity is \eqref{eq:kirby}.

To apply this identity to separated coupons, use the two snake
identities in the form
\[
 \begin{aligned}
 b_\alpha&=(1_{i\otimes j}\otimes\operatorname{ev}_k)
                   (u_\alpha\otimes 1_k),\\
 p_\alpha&=(v_\alpha\otimes1_k)
                (1_{i\otimes j}\otimes\widetilde{\operatorname{coev}}_k).
 \end{aligned}
\]
This presents the split and merge inside small balls as
\(u_\alpha,v_\alpha\), with compensating bends outside.
The three strands occur in the same order at both ends, also for
self-dual \(k\). Join the output unit of
\(v_\alpha\) to the input unit of \(u_\alpha\) by a narrow tube.
Inserting this unit strand leaves the value unchanged, since the
unit has trivial crossings and twist. The two balls joined by the
tube form a ball with two groups of three boundary ribbons. Use the
product framing along the tube, so the morphism inside this ball is
\(u_\alpha v_\alpha\). The paths joining the balls for all paired
indices may be taken disjoint from one another and from the other
ribbons by general position of their cores and then shrinking the
ribbons. The construction allows two coupons of the same entry to
be paired.

Sum each index and perform \eqref{eq:pair} in its ball. All coupons
are removed. Expanding the Kirby colors leaves only colored oriented
framed links, with the claimed coefficients. All choices of paths and
of exterior bends can be made the same in the two categories.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:colored}]
The two points of \(W\) have the same value on each contraction by
Lemma~\ref{lem:contractions}. They therefore agree on all invariant
polynomials. Their orbits are closed by Lemma~\ref{lem:closed}, so
separation puts them in the same orbit. The resulting equivalence
preserves the simple labels and hence the given twists.
\end{proof}

Combining Lemma~\ref{lem:K}, Proposition~\ref{prop:matching},
Lemmas~\ref{lem:signs} and \ref{lem:linksign} and
Theorem~\ref{thm:colored} proves that (4) implies (3) in
Theorem~\ref{thm:RT}. Lemma~\ref{lem:linksign} proves (3) implies
(2), and restriction gives (2) implies (1) implies (4) as well as
(2) implies (5). By Proposition~\ref{prop:bundle} and the ratio
argument following it, (5) supplies all the same \(K(L)\) and
\(D\) on both sides, hence gives (2) by \eqref{eq:surgery} and
the \(+1\)-framed unknot. Proposition~\ref{prop:unmarked} gives
(6) from (3), and Section~\ref{sub:projective} gives (5) from (6).
For central charges one,
Proposition~\ref{prop:unmarked} gives isomorphic unmarked theories
from (3), and such an isomorphism gives (2). We next examine the
remaining sign in a fixed Witt class.

\section{The Witt class and the ribbon structure}\label{sec:witt}

A sign in the braiding may change the underlying braided category.
We show that it does so exactly when it changes the Witt class.
We use Witt classes of nondegenerate braided fusion categories,
forgetting the twists. The group law is Deligne product and every
Drinfeld center represents zero \cite{DMNO}.

\subsection{The pointed centralizer of a sign change}

\begin{lemma}\label{lem:invertible}
For any parity \(a\) there is a unique invertible simple \(g\)
with
\[
 g\otimes g\simeq\one,\qquad
 c_{X,g}c_{g,X}=\eps_X\id_{g\otimes X}
\]
for every simple \(X\), where \(\eps_X=(-1)^{a(X)}\).
\end{lemma}
\begin{proof}
The assignment \(i\mapsto\eps_i d_i\) is a character of the fusion
ring. By Verlinde diagonalization it equals
\(i\mapsto\widetilde S_{ig}/d_g\) for a unique label \(g\).
By symmetry of \(\widetilde S\), the eigenvalues of multiplication
by \(g\) are \(d_g\eps_i\). Its square is therefore \(d_g^2\) times
the identity. Applying this to the unit in the fusion ring shows
\(g^2=d_g^2\,\one\). The coefficient of \(\one\) is nonzero, hence
is one by rigidity of a simple object. Thus \(g\) is self-dual
and invertible. The double braiding acts by a scalar on the simple
object \(g\otimes X\), and its trace determines the stated scalar.
\end{proof}

Write \(q\) for the scalar of \(c_{g,g}\), so \(q^2=\eps_g\).
Consider the toric code \(\Pp=\Z(\Vect_{\mathbb Z/2})\).
Its four simples have trivial associator in the model
\((a,\chi)\) from the introduction. Write them as \(\one,e,m,f\),
where \(e\) is the nontrivial character in degree zero, \(m\)
is the trivial character in degree one, and \(f=em\).
Their self-braidings are \(1,1,1,-1\), respectively. The double
braiding with \(f\) is \(-1\) on \(e,m\) and \(1\) on \(\one,f\),
as follows by evaluating each character on the other degree.

\begin{proposition}\label{prop:witt}
There is a nondegenerate pointed category \(\K\) of Frobenius--Perron
dimension four such that
\[
 [\C]-[\C^a]=[\K].
\]
Its group of simples is \((\mathbb Z/2)^2\) and its three nonidentity
self-braidings are \(-1,q,q\). In particular, if
\([\C]=[\C^a]\), then \(q=1\).
\end{proposition}
\begin{proof}
Embed \(\C^a\) in \(\C\boxtimes\Pp\) by
\(X\mapsto X\boxtimes f^{a(X)}\) on homogeneous objects.
The assignment is fully faithful since morphisms preserve parity.
It is monoidal by the trivial associator on \(\langle f\rangle\),
and the self-braiding of \(f\) implements the sign in
\eqref{eq:sign}. The image is nondegenerate. By the centralizer
decomposition \cite[Theorem 3.13]{DGNO},
\[
 \C\boxtimes\Pp\simeq\C^a\boxtimes\K
\]
as braided fusion categories, with \(\K\) the centralizer.
It has Frobenius--Perron dimension four, since \(\C,\C^a\)
have the same fusion rules. By Lemma~\ref{lem:invertible} the
four distinct invertibles
\[
 \one\boxtimes\one,\qquad \one\boxtimes f,\qquad
 g\boxtimes e,\qquad g\boxtimes m
\]
centralize the image. Thus they exhaust the simples of \(\K\)
and give the claimed self-braidings. Since \(\Pp\) is a center,
this also gives the Witt identity.

If \([\K]=0\), then \(\K\) is braided equivalent to the center of
a fusion category \(\B\) by \cite[Corollary 5.9]{DMNO}.
The dimension formula for the center gives \(\FP(\B)=2\).
Besides the unit, \(\B\) has exactly one other simple and it is
invertible, since every simple has Frobenius--Perron dimension at
least one. In \(\Z(\B)\) give the unit the half-braiding which is the
identity on the unit and minus the canonical identification on that
other simple. Its compatibility follows from the order-two fusion
rule. This gives a nonidentity invertible with self-braiding \(1\).
Of the three possibilities above, only \(q\) can equal \(1\).
\end{proof}

\subsection{A tensor equivalence from an order-two object}

We record the needed simple-current construction, keeping the braiding
and the twist separate. For related tensor autoequivalences see
Edie-Michell \cite{SC}.

\begin{lemma}\label{lem:simple}
Suppose \(q^2=1\). There is a tensor autoequivalence \(P\) of the
underlying fusion category with
\[
 P(X)=g^{a(X)}\otimes X
\]
on homogeneous objects. With tensorator \(J_{X,Y}:P(X)\otimes
P(Y)\to P(X\otimes Y)\) it satisfies, for \(a=a(X), b=a(Y)\),
\begin{align}
 J_{Y,X}c_{P(X),P(Y)}&=(-q)^{ab}P(c_{X,Y})J_{X,Y},
       \label{eq:braid}\\
 \theta_{P(X)}&=(-\theta_g)^a P(\theta_X).
       \label{eq:theta}
\end{align}
\end{lemma}
\begin{proof}
For \(g=\one\) the parity is zero and we can take the identity.
Otherwise identify \(g^0=\one,\ g^1=g\), with exponents modulo two.
There are associative multiplications \(m_{a,b}:g^a\otimes
g^b\to g^{a+b}\). In fact use unit constraints and choose any
isomorphism \(g\otimes g\to\one\). In the resulting normalized
two-label skeleton the only possibly nontrivial associator scalar
is \(\omega(1,1,1)\). The braiding hexagon on three copies of \(g\)
reads \(\omega(1,1,1)^2=q^2\omega(1,1,1)\), hence this scalar is one.

Use \(P\) as stated, with the identity on the added factor on
morphisms, extended by direct sums. Because \(a(g)=0\), it permutes
the simples by an involution. On each homogeneous summand tensoring
by an invertible gives an equivalence, so \(P\) is an equivalence.
Suppressing canonical reassociations, define
\[
 J_{X,Y}=(m_{a,b}\otimes 1_{X\otimes Y})
           (1_{g^a}\otimes c_{X,g^b}\otimes 1_Y).
\]
On three objects the two composites of tensorators move all three
\(g\)-powers to the left in their original order and multiply them.
Indeed, moving \(X\otimes Y\) past \(g^c\) moves \(Y\) and then
\(X\) past it by the hexagon. Moving \(X\) past the product of
\(g^b,g^c\) first moves it past both factors and then multiplies,
by naturality and the other hexagon. The moves of \(X\) past \(g^b\)
and \(Y\) past \(g^c\) commute since they act on disjoint pairs.
Associativity of the \(m_{a,b}\) now gives the tensorator identity.

For \eqref{eq:braid}, expand the crossing of \(g^a\otimes X\) with
\(g^b\otimes Y\). Move \(X\) past \(g^b\), cross \(X\) with \(Y\)
and \(g^a\) with \(g^b\), then cross \(g^a\) with \(Y\).
The final tensorator moves \(Y\) back past \(g^a\). The pair of
crossings involving \(g^a,Y\) contributes \((-1)^{ab}\).
The crossing of the two powers contributes \(q^{ab}\) after
multiplication. The remaining maps are precisely
\(P(c_{X,Y})J_{X,Y}\). The balancing equation gives
\eqref{eq:theta} since \(\eps_X^a=(-1)^a\).
\end{proof}

If \([\C]=[\C^a]\), Proposition~\ref{prop:witt} gives \(q=1\).
Equation \eqref{eq:braid} then makes \(P\) a braided equivalence
\(\C^a\to\C\). Conversely a braided equivalence preserves the Witt
class. In particular, within a fixed Witt class equality of the
partition functions forces braided equivalence. It also forces
equality of \(\xi\) by Lemma~\ref{lem:K}.

\subsection{Twists on the same braided category}

\begin{proposition}\label{prop:twists}
Two ribbon structures on the same nondegenerate braided fusion
category over \(\CC\) give identical closed-manifold invariants
if and only if they have the same multiplicative central charge.
\end{proposition}
\begin{proof}
Necessity follows from Lemma~\ref{lem:K}.
Let the two twists be \(\theta,\theta'\). Their ratio is a monoidal
natural automorphism of the identity by the balancing equation.
Its value on a simple dual is the reciprocal by tensor compatibility
and is the same scalar by ribbon compatibility. Thus
\(\theta'_i=\eps_i\theta_i\) for a parity \(a\), with corresponding
simple dimensions \(d'_i=\eps_i d_i\).
Take \(g\) from Lemma~\ref{lem:invertible}. Since tensoring with
\(g\) permutes the simples and \(d_g^2=1\), balancing gives
\[
 D\xi=\sum_i d_{g\otimes i}^2\theta_{g\otimes i}
      =\theta_g\sum_i d_i^2\eps_i\theta_i
      =\theta_g D\xi'.
\]
If \(\xi=\xi'\), then \(\theta_g=1\), since the Gauss sum is nonzero.
Balancing on \(g\otimes g\) gives \(q^2=1\). In
Lemma~\ref{lem:simple} we now have \(\theta_{P(X)}=P(\theta'_X)\).
If \(q=-1\), \(P\) is a ribbon equivalence from the structure
\((c,\theta')\) to \((c,\theta)\). If \(q=1\), it is a ribbon
equivalence from \((c^a,\theta')\) to \((c,\theta)\).
Lemma~\ref{lem:linksign} identifies the partition functions of
\((c^a,\theta')\) and \((c,\theta')\), which proves sufficiency
also in this case.
\end{proof}

Transporting a twist along a braided equivalence and applying
Proposition~\ref{prop:twists} completes the proof of
Theorem~\ref{thm:RT}.

\begin{proof}[Proof of Theorem~\ref{thm:TV}]
The Drinfeld centers with their induced ribbon structures have
trivial Witt class and multiplicative central charge one. Their
positive total dimensions are \(\Dim(\A)\) and \(\Dim(\B)\),
respectively \cite[Theorem 10.3]{TV}. Thus Theorem~\ref{thm:RT} and
\eqref{eq:tvrt} identify equality on any of the stated families of
manifolds with braided equivalence of the centers. This is equivalent
to ordinary Morita equivalence by \cite[Theorem 3.1]{ENO2}.
By \cite[Theorem 11.2]{TV} the unmarked Turaev--Viro theory is
isomorphic to the unmarked Reshetikhin--Turaev theory of the
center. This gives (5) from (2), and (5) implies (6). The trace
axiom identifies each character with the invariant of the
mapping torus. Thus even the restricted condition in (6) gives
Theorem~\ref{thm:RT}(5) for the centers, proving (2).
\end{proof}

\section{Fields of values}\label{sec:fields}

Let \(\overline{\mathbb Q}\subset\CC\) be the algebraic numbers and
let \(\Gamma=\operatorname{Gal}(\overline{\mathbb Q}/\mathbb Q)\).
Use split algebraic models, so applying \(\sigma\in\Gamma\) to the
coefficients also specifies a labeling of the conjugate simples.
For a spherical fusion category define its field of closed-manifold
values by
\[
 k_{\rm TV}(\A)=\mathbb Q\bigl(\TV_{\A}(M):M\text{ connected, closed
 and oriented}\bigr).
\]
For a modular category let \(k_{\rm link}(\C)\) be the field generated
over \(\mathbb Q\) by all individual framed simple-colored link values
in \(S^3\), with labels retained.

\begin{proposition}\label{prop:fields}
These are number fields. Their fixing subgroups in \(\Gamma\) are
given by
\begin{align*}
 \operatorname{Gal}(\overline{\mathbb Q}/k_{\rm TV}(\A))
   &=\{\sigma:\A^\sigma\text{ is Morita equivalent to }\A\},\\
 \operatorname{Gal}(\overline{\mathbb Q}/k_{\rm link}(\C))
   &=\{\sigma:\text{there is a ribbon equivalence }
          \C^\sigma\to\C\text{ fixing the labels}\}.
\end{align*}
The first field is unchanged by restricting to the hyperbolic
boundaries of Theorem~\ref{thm:TV}(4) for any fixed positive multiple
\(e\) of the twist order of the center. For every sufficiently
large \(g\), it is also generated by the values on just the
restricted mapping tori of Theorem~\ref{thm:TV}(6) of genus \(g\),
or by the normalized character on that same set.
\end{proposition}
\begin{proof}
A fusion category has a split model with algebraic structure
constants by \cite[discussion after Theorem 2.30]{ENO}.
Choose algebraic duality maps by normalizing the nonzero snake
scalars. A given pivotal structure can be included over the algebraic
numbers. Indeed its equations on simples are algebraic, and the
solutions, when nonempty, form a torsor under the finite group of
monoidal automorphisms of the identity, as in the proof of
Lemma~\ref{lem:closed}. For braided categories we may also choose
algebraic braiding data. One way to see this is to identify braidings
with tensor sections of the forgetful functor from the center,
up to isomorphisms respecting the section identification. The center
can be formed over \(\overline{\mathbb Q}\) by the same semisimple
construction. There are finitely many isomorphism classes of tensor
functors to it by \cite[Theorem 2.31]{ENO}. For a fixed functor the
monoidal identifications of its composite with the identity form
a finite set by the same automorphism argument. Thus the braiding
equations have finitely many solutions on the fixed tensor category.
Twists are then determined by the pivotal structures and braidings.

Only finitely many algebraic constants are needed. State sums and
ribbon evaluations use field operations in these constants, giving
\[
 \sigma(\TV_{\A}(M))=\TV_{\A^\sigma}(M),\qquad
 \sigma(F_{\C}(L;\mathbf i))=F_{\C^\sigma}(L;\mathbf i).
\]
The descriptions of the fixing subgroups now follow from
Theorems~\ref{thm:TV} and \ref{thm:colored}. Galois conjugation
preserves the order of every root of unity and transports the
induced ribbon structure of the center. The same \(e\) therefore
applies to all conjugates, so the restriction leaves the first
subgroup unchanged. Only finitely many conjugate models occur.
For each conjugate outside the Morita class the normalized
characters differ in every sufficiently large genus, by
Theorem~\ref{thm:TV}. The same holds for the raw traces by
Theorem~\ref{thm:RT}(5). The character denominators are positive
integers, fixed by Galois conjugation, since they are values on
the product of the surface with a circle. Taking the maximum of
the finitely many thresholds proves the last assertions.
\end{proof}

In particular all Turaev--Viro values are real precisely when
\(\A\) is Morita equivalent to its complex conjugate. This gives
both directions with ordinary Morita equivalence in the setting
of \cite[Remark 4.10]{FGJS}. Rationality of all values is
equivalent to invariance of the Morita class under all of \(\Gamma\).
Containment in a cyclotomic field is equivalent to invariance under
the commutator subgroup, by the Kronecker--Weber theorem.
The examples below illustrate the difference between the two
subgroups in Proposition~\ref{prop:fields}.

\subsection{The two fields for the order-five example}

Let \(\A_5\) be Izumi's unitary Haagerup--Izumi category of
\(Q\)-system type on \(\mathbb Z/5\). Use the notation
\[
 d=\frac{5+\sqrt{29}}2,\qquad t=\sqrt{d+9},\qquad
 \eta=\frac{d+t}2,\quad \eta'=\frac{d-t}2,\qquad
 \zeta_s=\exp(2\pi i/s).
\]
Gannon, Schopieray and Yadav \cite[Theorem 7.2]{GSY} show that
the center has no split ribbon form over a cyclotomic field.
We compute the fields of its numerical tests.

\begin{proposition}\label{prop:five}
For the positive ribbon structure of the center,
\[
 k_{\rm TV}(\A_5)=\mathbb Q(\sqrt{29}),\qquad
 k_{\rm link}(\Z(\A_5))=\mathbb Q(\zeta_5,\zeta_{29},t).
\]
In particular some simple-colored link has a noncyclotomic value.
\end{proposition}
\begin{proof}
We detail the Galois permutations in the proof of
\cite[Theorem 7.2]{GSY}. In the matrix of \cite[(7.1)]{GSY},
the entries after multiplication by \(d-1\) are \(d-2,-1\) and
\(x,y,\bar x,\bar y\), with
\[
 x=\frac{\eta+i\sqrt{4d-\eta^2}}2,\qquad
 y=\frac{\eta'+i\sqrt{4d-(\eta')^2}}2 .
\]
The identities \(\eta+\eta'=d,\ \eta\eta'=d-2\) give
\[
 x\bar x=y\bar y=d,\qquad (2x-\eta)(2y-\eta')=-t .
\]
If \(\sigma\) fixes \(d\) and \(t\), then it fixes both \(x,y\)
or conjugates both. If it fixes \(d\) and negates \(t\), it sends
\((x,y)\) to \((y,\bar x)\) or \((\bar y,x)\). Indeed the two
quadratic polynomials with roots \(x,\bar x\) and \(y,\bar y\)
are exchanged in the latter case and the product identity fixes
the relative signs. In the four cases the matrix is relabeled by
the respective units \(1,-1,2,-2\) modulo five, by inspection of
\cite[(7.1)]{GSY}. These relabelings give tensor equivalences by
\cite[Theorem 2]{EG}. Hence \(k_{\rm TV}(\A_5)\subset\mathbb Q(d)\).
The value \(1/(5(1+d^2))\) on \(S^3\) gives the opposite inclusion.

The ratio of the two unknot values with framings one and zero
recovers every simple twist. The center has primitive fifth and
twenty-ninth roots among these twists by \cite[Sec.~5.1 and
Corollary 5.6]{GSY}. Thus the link field contains
\(J=\mathbb Q(\zeta_5,\zeta_{29})\), which contains \(d\).
For \(\sigma\) fixing \(J\) the relabeling above induces a braided
equivalence of the centers, preserving their positive ribbon
structures since the simple dimensions are fixed and positive.
Its permutation on simples is determined as follows.

The center labels are \(0_+,0_-\), the classes \(a_{[g,\chi]}\)
of nontrivial pairs in
\((\mathbb Z/5)\times\widehat{\mathbb Z/5}\) modulo simultaneous
inversion, and fourteen further labels of pairwise distinct primitive
twenty-ninth root twists. The last labels are fixed by the twists,
and \(0_\pm\) are fixed by their dimensions. Under the forgetful
functor the invertible constituents of \(a_{[g,\chi]}\) have labels
\(g,-g\), and the twist is \(\chi(g)\). For \(g\ne0\) these data
determine the label. Thus the relabelings by \(\pm1\) fix all such
labels and the relabelings by \(\pm2\) move \(a_{[1,1]}\) to
\(a_{[2,1]}\). In the first case the two remaining \(g=0\) labels
are distinguished by their normalized \(S\)-entries against
\(a_{[1,1]}\), namely
\((\chi(1)+\chi(1)^{-1})/5\), which belong to \(J\).

The center has trivial braided autoequivalence group up to
isomorphism, as established in the proof of \cite[Theorem 7.2]{GSY}
using the Brauer--Picard group. Therefore a permutation moving a
simple cannot be replaced by the identity permutation through a
different braided equivalence. Proposition~\ref{prop:fields} gives
the claimed link field. The normal closure of \(\mathbb Q(d,t)\)
has dihedral group of order eight \cite[Sec.~7.1]{GSY}, so \(t\)
lies in no cyclotomic field.
\end{proof}

\section{An \texorpdfstring{\(S_3\)}{S3} field from order fifteen}
\label{sec:fifteen}

For a cyclic group of odd order \(N\), the untwisted
Haagerup--Izumi fusion rules have invertibles \(\alpha_g\) and
noninvertibles \(\alpha_g\rho\), with
\[
 \alpha_g\alpha_h=\alpha_{g+h},\qquad
 \alpha_g\rho=\rho\alpha_{-g},\qquad
 \rho^2=\one\oplus\bigoplus_g\alpha_g\rho .
\]
On the positive branch the dimension of \(\rho\) is the positive
root of \(d^2=Nd+1\). An HI matrix \(A\) of \(Q\)-system type has
boundary \(A_{g,0}=\delta_{g,0}-(d-1)^{-1}\).
We use three classification results.
\begin{enumerate}
\item By \cite[Theorems 2.3 and 2.5]{GSY}, for the cube-root
parameter one it suffices to check the symmetry and cubic identity
in \eqref{eq:HI} below to obtain the spherical fusion category
\(\C(A)\).
\item On the positive branch a Hermitian matrix gives a unitary
category. Tensor equivalence is precisely simultaneous relabeling
by units modulo \(N\), by \cite[Theorem 2]{EG}. The construction
commutes with Galois conjugation up to tensor equivalence, since
the defining endomorphism formulas are algebraic and the choice
of the auxiliary square root does not affect the tensor class.
Indeed the automorphism of the Leavitt algebra negating \(s,s'\)
and fixing all \(t_g,t'_g\) in \cite[(4.3)--(4.6)]{EG} commutes
with the \(\alpha_g\) and conjugates \(\rho\) to the endomorphism
using the other square root. It transports all intertwiners.
\item For unitary untwisted cyclic inputs of \(Q\)-system type,
Morita equivalence implies tensor equivalence by
\cite[Proposition 4.5]{GSY}. For \(N=15\) there are exactly
three such classes \cite[Sec.~5.5 and Appendix F.4]{GSY}.
They have common center modular data, as \(15^2+4=229\) is prime.
\end{enumerate}

Thus the task is to identify the arithmetic of the three orbits,
without assuming that a field defining an individual matrix is
minimal for the Morita class.

\subsection{The invariant of the relabeling orbit}

Let \(x,b\) be distinct roots of \(X^3-4X-1\) and take
\(K=\mathbb Q(x,b)\). The third root is \(-x-b\). The polynomial
has no rational root and has discriminant \(229\), so \(K\) is
a totally real Galois extension with group \(S_3\). An ordered
basis over \(\mathbb Q\) is
\[
 \mathcal B=(1,x,x^2,b,xb,x^2b),\qquad
 x^3=4x+1,\quad b^2=4-x^2-xb .
\]
For an integer row \(r\) of length six write \([r]\) for its
linear combination of \(\mathcal B\). Set
\[
 d=[6,-4,0,4,0,-3],\qquad u=[1,5,4,2,4,1].
\]
Then \(2d-15=(x-b)(b-(-x-b))((-x-b)-x)\).
Choose the order giving \(d=(15+\sqrt{229})/2\). There are three
such ordered pairs, cyclically permuted by
\(\operatorname{Gal}(K/\mathbb Q(d))\). Direct reduction in the
displayed basis gives
\begin{equation}\label{eq:cubic}
 u^3+(d-25)u^2+(3d-18)u+68-6d=0 .
\end{equation}
In fact \(u\notin\mathbb Q(d)\), since its \(x^2\)-coefficient is
four while both \(1\) and \(d\) have zero \(x^2\)-coefficient.
Thus \(K=\mathbb Q(d,u)\), and the three positive-branch values
of \(u\) are distinct.

\begin{lemma}\label{lem:matrix}
For each of the three ordered pairs above there is a Hermitian
HI matrix of \(Q\)-system type on \(\mathbb Z/15\) such that
\begin{equation}\label{eq:u}
 (d-1)(A_{5,10}+A_{10,5})=u .
\end{equation}
Its orbit under unit relabelings is preserved by every automorphism
fixing \(K\).
\end{lemma}

\begin{proof}
We give an exact matrix certificate. The first two relations in
the basis \(\mathcal B\) reduce arithmetic in \(K\) to integers
and rational denominators. Adjoin three generators in order by
\begin{equation}\label{eq:tower}
 \begin{aligned}
 v^2&=w+hv,& w&=[22,57,18,8,23,13],&
     h&=[3,1,-3,1,-2,0],\\
 y^2&=vy-d,& z^2&=uz-d .
 \end{aligned}
\end{equation}
Let \(R\) be the resulting \(K\)-algebra. The relations are monic,
so \(R\) is free of rank eight over \(K\) in the ordered basis
\[
 (1,v,y,vy,z,vz,yz,vyz).
\]
We do not need any assertion that \(R\) is a field.
Use the involution \(a\mapsto a^*\) fixing \(K,v\) and sending
\(y,z\) to \(v-y,u-z\), respectively.

All eight choices over each of the three ordered pairs realize
this involution by complex conjugation. Here are rational bounds.
Write \(s_1<s_2<s_3\) for the cubic roots. They lie in the intervals
of radius \(10^{-6}\) about \(-1.860806,-0.254102,2.114908\),
respectively, by the signs at the endpoints. Inserting these
intervals in the formulas for \(d,u,w,h\) gives the following bounds
on the positive branch.
\[
\begin{array}{c|c|c|c}
(x,b) & u &\text{smaller }v &\text{larger }v\\\hline
(s_1,s_2)&(6,7)&(-7,-6)&(-4,-3)\\
(s_2,s_3)&(2,3)&(-2,-1)&(7,77/10)\\
(s_3,s_1)&(1,2)&(-5,-4)&(2,3)
\end{array}
\]
For the last two columns evaluate \(V^2-hV-w\) at the endpoints
of the stated intervals. The signs are \(+,-\) for the smaller
root and \(-,+\) for the larger. Consequently \(u^2,v^2<4d\),
so the two roots of either final quadratic are nonreal conjugates.

Put \(B=(d-1)A\). We specify its row \(r_j=B_{1,j}\) for
\(2\le j\le8\) in Appendix~\ref{app:rows}. Extend by
\(r_0=r_1=-1,\ r_j=r_{16-j}\) for \(9\le j\le14\).
Let \(Q_0=Q_1=1,\ Q_j=\prod_{m=2}^j r_m\).
Use the cyclic normal form \cite[Proposition C.3]{GSY}
\begin{equation}\label{eq:reconB}
 B_{g,j}=\frac{Q_j}{Q_gQ_{j-g}},\qquad
 B_{j,g}=\frac{d}{B_{g,j}}\qquad(0<g<j<15)
\end{equation}
with \(B_{0,0}=d-2\) and every remaining axis and diagonal entry
equal to \(-1\).

We record the finite identities verifying the certificate.
They can be checked entirely in the 48 rational coordinates,
using the short reduction procedure below.
\begin{enumerate}
\item \(r_j r_j^*=d\) for \(2\le j\le14\), so all divisions in
\eqref{eq:reconB} use units. We have
\(B_{g,j}^*=B_{j,g}\),
\(B_{3,6}=y,\ B_{6,3}=v-y,\ B_{5,10}=z,\ B_{10,5}=u-z\).
The last two entries give \eqref{eq:u}.
\item For \(\ell=2,11\) write \(T_{g,j}=B_{\ell g,\ell j}\)
with cyclic subscripts. Define \(v'=T_{3,6}+T_{6,3}\),
\(y'=T_{3,6}\), \(z'=T_{5,10}\).
The substitutions satisfy the table
\[
\begin{array}{c|ccc}
 \ell & v' & y' & z'\\\hline
 2 & h-v & B_{6,12} & u-z\\
 11 & v & y & u-z
\end{array}
\]
with \(y'(v'-y')=d\). Substitution of \(v',y',z'\) in each
\(B_{g,j}\) gives \(T_{g,j}\). Also \(B_{12,9}=v-y\).
\item With indices in \(\mathbb Z/15\), \(A=(d-14)B/15\)
satisfies
\begin{equation}\label{eq:HI}
 \begin{aligned}
 A_{g,j}&=A_{-j,g-j}=A_{j-g,-g},\\
 \sum_m A_{m,g+h}A_{g,m+k}A_{h,m+l}
  &=A_{g+l,k}A_{h+k,l}-(d-15)\delta_{g,0}\delta_{h,0}
 \end{aligned}
\end{equation}
for all indicated indices. Here \(d-15=1/d\) and
\((d-14)/15=1/(d-1)\).
\end{enumerate}

For reproducibility, reduce the powers of \(z,y,v,b,x\) in this
order by the monic relations. For the row inverse use
\(r_j^*(d-15)\). In the first check multiply the seven rows by
their conjugates, then form the 225 entries by \eqref{eq:reconB}.
In the second check evaluate the eight basis monomials at each
new triple and take the same \(K\)-linear combinations.
In the third check put \(L=3413250\) and \(C=L A\).
All coordinates of \(C\) are integral. For each of the \(15^4\)
quadruples form the vector
\[
 \sum_{m=0}^{14} C_{m,g+h} C_{g,m+k} C_{h,m+l}
 - L C_{g+l,k} C_{h+k,l}
 + L^3(d-15)\delta_{g,0}\delta_{h,0}.
\]
All 48 entries are zero in every case. The companion file
\texttt{order15.py} implements these reductions and comparisons
using integer arithmetic. It reads the exact rows reproduced
in the appendix. The numerical approximations in \cite{GSY}
are unnecessary for verification.

The first and third checks give the required Hermitian HI matrix.
For the orbit claim, the substitution corresponding to \(2\) interchanges
the two roots for \(v\), and its square fixes \(v\) and interchanges
\(y\) with \(v-y\), since the square sends \(B_{3,6}\) to \(B_{12,9}\).
The substitution for \(11\) changes \(z\) alone. Consequently all
eight choices are related by unit relabelings. An automorphism fixing
\(K\) makes one of these choices, proving the lemma.
\end{proof}

\subsection{The field of all closed-manifold values}

Multiplication by a unit modulo fifteen preserves the unordered
pair \(\{5,10\}\). Thus \eqref{eq:u} distinguishes the three
relabeling orbits obtained from Lemma~\ref{lem:matrix}. The
classification results at the start of the section identify these
with the three classes in Theorem~\ref{thm:S3}.

Fix any one of the three categories \(\A\). An automorphism
\(\sigma\) fixing \(K\) fixes its tensor class by
Lemma~\ref{lem:matrix}, hence fixes all its closed-manifold
invariants. Conversely, suppose \(\sigma\) fixes all those values.
The value on \(S^3\) is \(1/(15(1+d^2))\), so \(\sigma\) fixes
\(d\). It therefore sends \(A\) to one of the Hermitian matrices
on the positive branch. By Proposition~\ref{prop:fields}, the
conjugate is Morita equivalent to \(\A\). Morita rigidity for these
categories makes it tensor equivalent, so \(\sigma\) fixes \(u\).
This fixes \(K=\mathbb Q(d,u)\). We have proved \(k_{\rm TV}(\A)=K\).
Since \(K\) has nonabelian Galois group, no cyclotomic field contains
all the values.

The remaining assertions concern a single value. We will trace one
color through the surgery formula. This gives a certificate for the
lower bound on the field that can be checked without invoking the
converse direction in Theorem~\ref{thm:TV}.

\section{Figure-eight surgery and a primitive value}\label{sec:figure}

Write \(\C=\Z(\A)\), \(N=15\), \(r_0=\sqrt{229}\) and
\(D=N(1+d^2)=Ndr_0\). Thus \(D\) is the positive total dimension
of \(\C\). In this section \(S=\widetilde S/D\) and
\(T=\operatorname{diag}(\theta_i)\). Denote the unit by \(0=0_+\)
and the simple \(0_-\) of \cite[Sec.~5.1]{GSY} by \(\beta\).
Its underlying object and dimension are
\[
 B_\beta=\one\oplus\bigoplus_{a\in\mathbb Z/N} X_a,\qquad
 X_a=\alpha_a\rho,\qquad d_\beta=d^2.
\]

\subsection{A Dehn filling that selects one color}

\begin{proposition}\label{prop:filter}
For every knot \(J\subset S^3\), with zero framing on the right,
\[
 D\,\TV_{\A}\bigl(S^3_{-2/3435}(J)\bigr)=F_{\C}(J;\beta).
\]
\end{proposition}
\begin{proof}
We give the modular data used in the calculation
\cite[Sec.~5.1, Theorem 5.1 and Corollary 5.6]{GSY}.
The labels besides \(0,\beta\) are pairs \(a_{[g,\chi]}\) as
in the order-five case, now for \(\mathbb Z/15\), and
\(b_{[h]}\) for \(h\in(\mathbb Z/229)^\times/\{\pm1\}\)
(the \(d_{[h]}\) of \cite{GSY}). Put \(\zeta=\exp(2\pi i/229)\)
and fix a quadratic nonresidue \(\tau\bmod 229\) as in that labeling.
Then \(\theta_0=\theta_\beta=1\),
\(\theta_{a_{[g,\chi]}}=\chi(g)\) and
\(\theta_{b_{[h]}}=\zeta^{\tau h^2}\). In particular \(T^{3435}=1\).
The \(0,\beta\) block of \(S\) is
\[
 \frac1{Nr_0}\begin{pmatrix}d^{-1}&d\\d&d^{-1}\end{pmatrix}.
\]
The entries of the first two rows are \(1/N,1/N\) in each
\(a\)-column and \(1/r_0,-1/r_0\) in each \(b\)-column.
The two remaining diagonal blocks have entries
\[
 \frac{\chi(k)\psi(g)+(\chi(k)\psi(g))^{-1}}{N}
 \quad\text{and}\quad
 -\frac{\zeta^{2\tau hl}+\zeta^{-2\tau hl}}{r_0}
\]
on pairs indexed respectively by \([g,\chi],[k,\psi]\) and
\([h],[l]\). The \(a,b\) block vanishes.

Let \(\sigma\) square the \(3435\)-th roots of unity.
It negates \(r_0\) by the quadratic Gauss sum, since
\(229\equiv5\bmod 8\), and sends \(d\) to \(-1/d\).
Let \(\pi\) interchange \(0,\beta\), double the indices
\((g,\chi)\mapsto(2g,\chi^2)\) and send \([h]\) to \([2h]\).
Set \(\eps_i=-1\) on the \(b\)-block and \(1\) elsewhere.
The displayed entries give
\[
 \sigma(S_{ij})=\eps_i S_{\pi(i),j}=\eps_j S_{i,\pi(j)},
 \qquad \theta_{\pi(i)}=\theta_i^4 .
\]
The real symmetric modular matrix satisfies \(S^2=1\) and the
central charge is one. Apply \(\sigma\) to the \((i,\beta)\)-entry
of \(STS=T^{-1}ST^{-1}\). Using the row transformation on the first
factor and the column transformation on the second gives
\[
 \eps_i(ST^2S)_{\pi(i),0}
    =\theta_i^{-2}\eps_i S_{\pi(i),\beta}.
\]
As \(4\cdot1718\equiv2\bmod3435\), we obtain
\begin{equation}\label{eq:select}
 ST^{1718}ST^2S e_0=e_\beta .
\end{equation}

Take \(J\) with framing zero, its meridian framed \(1718\), and a
small meridian of that meridian framed \(2\). The continued fraction
\(0-1/(1718-1/2)=-2/3435\) gives the claimed slope.
A meridian of color \(j\) around \(i\) acts by \(S_{ij}/S_{0i}\).
Thus, with \(i\) fixed on \(J\), its Kirby coefficient together with
the two meridian sums is
\[
 \sum_{j,k}d_i d_j d_k \theta_j^{1718}\theta_k^2
       \frac{S_{ij}S_{jk}}{S_{0i}S_{0j}}
  =D^3(ST^{1718}ST^2S)_{i0}.
\]
Now use \eqref{eq:select}, \eqref{eq:tvrt} and the factor \(D^{-4}\)
in \eqref{eq:surgery}.
\end{proof}

\subsection{The crossing and change-of-basis matrices}

We compute the right side of Proposition~\ref{prop:filter} for
\(J=4_1\). The following small matrices avoid any need for a full
set of structure constants of the center. Use letters \(a,b,c,p\)
for constituents of \(B_\beta\), writing an index \(a\in\mathbb Z/N\)
for \(X_a\) and \(\ast\) for the unit. A channel means a simple
summand of the ordered tensor product in question. All the pair
products here are multiplicity free.

For \(a,b\ne\ast\), the splitting isometries into \(X_aX_b\) for
the channels \(\alpha_{a-b}, X_i\) are respectively \(s,t_{i+a-b}\)
in the endomorphism model of \cite[(4.3)--(4.6)]{EG}. Indeed
\(X_aX_b=\alpha_{a-b}\rho^2\) and \(\alpha_g(t_h)=t_{h+2g}\).
For a unit input use the identity. For a total simple \(Y\) let
\(L_r,R_q\) be the resulting isometries into the triple \(abc\)
using first \(ab\) with channel \(r\) or first \(bc\) with channel
\(q\). Suppressing the strict reassociation, put
\[
 U^{abc}_Y(r,q)=L_r^*R_q .
\]
In particular \(U\) converts right coordinates to left coordinates.
A bar below denotes ordinary complex conjugation on the positive
branch. Put \(b_0=d^{-1/2}\).

When \(a,b,c\ne\ast\) and \(Y=X_j\), the block on noninvertible
pair channels is
\begin{equation}\label{eq:U}
 U^{abc}_{X_j}(X_i,X_k)=A_{i+k-a-c,\,j+b-a-c}.
\end{equation}
If \(j=a-b+c\), add one invertible row and column, filling the new
corner by \(1/d\) and all other new entries by \(b_0\).
To verify this, the two splittings for \eqref{eq:U} are
\[
 t_{i+a-b}t_{j+i-c},
 \qquad X_a(t_{k+b-c})t_{j+a-k}.
\]
The formula in \cite[(4.4)]{EG} is
\[
 \rho(t_g)=b_0 s t_{-g}^*+t_{-g}ss^*
      +\sum_{h,l}A_{h+g,l+g}t_h t_{h+l+g}t_l^* .
\]
Matching indices after \(\alpha_a\) forces
\(h=i-a-b,\ l=j-a-k\) in the sum. The first term gives the
new row. The new column uses
\(\rho(s)=d^{-1}s+b_0\sum_h t_h t_h\) from \cite[(4.3)]{EG}.
For \(Y=\alpha_j\) the only possible channels are
\(X_{j+c},X_{a-j}\), and the two splittings both equal
\(t_{a-b+c+j}s\), so the entry is one.
If any input is the unit, the unique entry on admissible paths is
one by the unit constraints. Inadmissible paths always contribute zero.

Let \(E_b(a,p;r)\) be the scalar in channel \(r\) of the block
\(ab\to bp\) of \(c_{\beta,\beta}\) after forgetting to \(\A\).
For \(b=\ast\) the map is the identity. For \(a,b,p\ne\ast\) set
\[
 m=(a+p)/2\in\mathbb Z/N,\qquad
 H(i,k)=\sum_{\ell\in\mathbb Z/N} A_{i+\ell,k+\ell}A_{i-\ell,k-\ell}.
\]
Then
\begin{equation}\label{eq:E}
 E_b(a,p;X_i)=H(b-m,i-m).
\end{equation}
There is a common invertible channel exactly when \(b=m\), and
its coefficient is one. For \(b\ne\ast\) and at least one of
\(a,p\) equal to \(\ast\), only \(X_b\) contributes, with coefficient
\[
 E_b(a,p;X_b)=
 \begin{cases}
 -d^{-2},&a=p=\ast,\\
 c_0=\sqrt{(1+d^2)/d^3},&\text{exactly one of }a,p\text{ equals }\ast.
 \end{cases}
\]

Here are details on extracting the scalars from the tube algebra.
In \cite[(6.4), (6.7) and the basis on p.~24]{EG}, the block in
the matrix unit with outer indices \(a,p\) and middle object \(b\)
is the half-braiding block multiplied by
\(d^2 d_b/(D\sqrt{d_a d_p})\), where \(d_a,d_b,d_p\) are
constituent dimensions. With all three noninvertible, the tube
basis element \(G_{a,p}^{b,i}\) has intertwiner
\(t_{i-p+b}t_{i+a-b}^*\). Substitution into (6.7) gives
\eqref{eq:E}. The \(ss^*\) term there has middle index \(m\),
as is also required by \(\alpha_{a-b}=\alpha_{b-p}\). In the
diagonal notation of (6.8), this gives \(\delta_{k,0}\) in place
of the printed \(\delta_{k,g}\) for this term.
The two mixed tube basis elements have intertwiners
\(t_{2b-p}\) and \(t_a^*\). Their coefficient
\(d/(N\sqrt{Nd+2})\) in (6.7), divided by the indicated multiplier,
is \(c_0\). Finally the unit-unit block comes from
\(-d/D\) in that matrix unit. These formulas use the positive
unitary realization, so inverse crossings are obtained by adjoints.

\subsection{The trace of the figure-eight braid}

Take the closure of the square of the operation which first performs
\(\sigma_1\) and then \(\sigma_2^{-1}\). This is the standard three-braid
for \(4_1\) and has writhe zero. For a fixed total \(Y\), abbreviate
\(U_Y^{abc}\) to \(U^{abc}\). Define \(t_Y\) by summing
\begin{equation}\label{eq:figure}
\begin{aligned}
 & E_b(a,p;r)\ \overline{E_p(a,c;q)}\
      E_a(b,c;l)\ \overline{E_c(b,p;w)}\\
 &\qquad{}\cdot
 \overline{U^{bpc}(r,q)}\,U^{bap}(l,q)\,
 \overline{U^{acp}(l,w)}\,U^{abc}(r,w)
\end{aligned}
\end{equation}
over the four constituents \(a,b,c,p\) and all compatible channels
\(r,q,l,w\). Then
\begin{equation}\label{eq:total}
 F_{\C}(4_1;\beta)=\sum_{j\in\mathbb Z/N}t_{\alpha_j}+Nd\,t_{X_0}.
\end{equation}
Indeed the constituents in a diagonal entry follow the sequence
\[
 (a,b,c)\to(b,p,c)\to(b,a,p)\to(a,c,p)\to(a,b,c).
\]
The first strand after the third move has to be \(a\), and the
last strand after the fourth has to be \(c\), forcing the two
intermediate choices in this display. The first and third moves
are in the left basis, with channels \(r,l\), and the second and
fourth are in the right basis, with channels \(q,w\).
This gives \eqref{eq:figure}. The forgetful functor preserves
pivotal traces, so each multiplicity trace receives the weight
\(d_Y\). Shifting all noninvertible indices, including the total
index \(j\), by the same amount preserves the splittings' overlap
coefficients and the crossing scalars. Invertible indices remain
unchanged. Thus \(t_{X_j}=t_{X_0}\) for all \(j\), giving
\eqref{eq:total}.

\subsection{Six exact reductions}

\begin{proposition}\label{prop:figure}
Each of \(F_{\C}(4_1;\beta)\), \(F_{\C}(4_1;\beta)/D\) and
\(F_{\C}(4_1;\beta)/d^2\) generates \(K\) over \(\mathbb Q\).
\end{proposition}
\begin{proof}
All three numbers are in \(K\) by Proposition~\ref{prop:filter}
and Section~\ref{sec:fifteen}. We distinguish their six conjugates
over the prime field of order \(55021\). We first explain why the
reductions compute conjugates even though the summation uses
auxiliary square roots and complex conjugation.

In the algebra \(R\) of \eqref{eq:tower}, adjoin two further
generators \(s_0,c_0\) with \(s_0^2=d\), \(c_0^2=(1+d^2)/d^3\),
and use \(b_0=1/s_0\). Extend the involution fixing \(s_0,c_0\).
In \eqref{eq:figure} compute a barred block by replacing \(A\)
by \(A^{\mathsf t}\) in its formula. This implements the involution
by the Hermitian identities in Lemma~\ref{lem:matrix}. The resulting
algebra is free of rank \(32\) over \(K\). Over \(\CC\) at the
chosen positive embedding it splits into \(32\) points by the
strict root inequalities in that lemma.

On all these points \eqref{eq:total} gives the same value. The eight
choices in \(R\) just relabel the matrix by units, which relabels
all the summation indices. Negating \(c_0\) changes basis on the
unit constituent of \(B_\beta\) by a minus sign. Negating \(b_0\)
is implemented in the overlap matrices by negating all pair
splittings from an invertible into two noninvertibles. In a triple
of noninvertibles with noninvertible total this negates exactly
the entries with one invertible pair channel. With invertible
total the two signs cancel, as they do for a triple containing a
unit. The crossing scalars are unchanged since an invertible
pair channel between two noninvertibles occurs on both sides of
the crossing or on neither. Both basis changes preserve the trace.
Thus the result in this free algebra is the scalar in \(K\)
computed at the positive roots, by injectivity after extension
of scalars.

For the reduction one may work over
\(\mathbb Z[1/(3413250\cdot229)]\) throughout. The defining
relations are monic, \(1/d=d-15\), \(1/(d-1)=(d-14)/15\), and
\(D=15d(2d-15)\) with \((2d-15)^2=229\).
The row inverses were given in Lemma~\ref{lem:matrix}. All the
free bases therefore still apply, and vanishing of the nonscalar
coordinates in characteristic zero holds already over this
localized ring. Trial division through \(234\) verifies the
primality of \(55021\). The cubic has three distinct roots
\(15043,18723,21255\) modulo this prime. Fix one map reducing
\(x,b\) to the first two roots. Composing it with the six
permutations of the roots gives precisely the six ordered pairs
in the following table. The remaining choices in each row give
one extension of the corresponding reduction.
\[
\begingroup
\setlength{\arraycolsep}{5pt}
\begin{array}{rrrrrrrr}
 d & x & b & v & y & z & s_0 & c_0\\ \hline
54120&15043&18723&46974&5537&16495&12884&16920\\
54120&18723&21255&44801&34721&13086&12884&16920\\
54120&21255&15043&22419&45402&42448&12884&16920\\
916&18723&15043&4457&12518&9272&3634&16764\\
916&21255&18723&13698&8993&1103&3634&16764\\
916&15043&21255&23197&40642&36072&3634&16764
\end{array}
\endgroup
\]
The following are the reduced traces in the same order, with
\(f=F_{\C}(4_1;\beta)\).
\[
\begin{array}{rrrrr}
 \sum_j t_{\alpha_j} & t_{X_0} & f & f/D & f/d^2\\ \hline
12075&44853&45158&22547&44261\\
27980&735&53256&43475&11396\\
7314&29158&52367&5208&10309\\
31483&37642&35163&43217&23595\\
16878&29528&6744&45021&31381\\
43931&6915&34764&5431&23623
\end{array}
\]

Here is a reproduction procedure for the finite sums, implemented
in \texttt{figure8.py}. Evaluate the seven rows of the appendix
in the first table, form \(A\) by \eqref{eq:reconB} and compute
\(H\) and its transpose. For each of the \(16^4\) ordered
constituent tuples and an invertible total \(\alpha_j\), there
is at most one term. Use \(r=X_{j+c}\) if \(c\ne\ast\), and
the invertible channel otherwise. Likewise \(q=X_{b-j}\),
\(l=X_{j+p}\), \(w=X_{a-j}\) when the respective indices
\(b,p,a\) are nonunit, and the corresponding invertible channel
otherwise. Discard inadmissible triples. For total \(X_0\), keep
one extra slot after the fifteen noninvertible channels for the
unique possible invertible channel in each pair, setting unused
entries to zero. For each tuple form
\[
 \begin{aligned}
 M_{rl}&=\sum_q \overline{U^{bpc}(r,q)}\,
             \overline{E_p(a,c;q)}\,U^{bap}(l,q),\\
 N_{lr}'&=\sum_w\overline{U^{acp}(l,w)}\,
             \overline{E_c(b,p;w)}\,U^{abc}(r,w).
 \end{aligned}
\]
Accumulate \(\sum_{r,l}M_{rl}N_{lr}'E_b(a,p;r)E_a(b,c;l)\).
This is \eqref{eq:figure} with two sums taken first.
Each of the last three columns consists of six distinct residues,
so the corresponding conjugates are distinct in characteristic zero.
\end{proof}

The slope in Proposition~\ref{prop:filter} gives first integral
homology \(\mathbb Z/2\). The manifold for \(4_1\) is hyperbolic
since the finite exceptional slopes of the figure-eight knot are
the integers from \(-4\) through \(4\) \cite[Proposition 2.2]{KM}.
This proves the explicit assertion of Theorem~\ref{thm:S3}.

\subsection{The exact value of the figure-eight surgery}\label{app:exact}

The reduction at \(55021\) suffices to establish the degree.
Here we give the number itself. Use the ordered pair \(x,b\) of
Section~\ref{sec:fifteen} corresponding to the input category.

\begin{proposition}\label{prop:figureclosed}
In the ordered roots of Section~\ref{sec:fifteen} we have
\[
 F_{\C}(4_1;\beta)
 =13351+41220x+18840x^2+6240b+22320xb+10185x^2b .
\]
Equivalently, in the normalization assigning one to the three-sphere,
\begin{equation}\label{eq:exact}
 D\,\TV_{\A}\bigl(S^3_{-2/3435}(4_1)\bigr)
 =1+15\left(453+12x-88x^2-\frac{13+156x+80x^2}{d}\right).
\end{equation}
The three values are obtained by taking the three real roots \(x\)
of \(X^3-4X-1\), with \(d=(15+\sqrt{229})/2\).
\end{proposition}

\begin{proof}
Write \(f=F_{\C}(4_1;\beta)\) and let \(f_0\) denote the right
side of \eqref{eq:exact}. Using \(1/d=d-15\) and reducing gives
\[
 f_0=[13351,41220,18840,6240,22320,10185]
\]
in the basis \(\mathcal B\). We certify the identity by bounding
the norm of a cleared difference, then producing divisors of this
norm by the same finite sum as in Section~\ref{sec:figure}.

First, all entries of \(B=(d-1)A\) are algebraic integers and
have absolute value less than \(256\) under every complex
specialization. The boundary and diagonal entries have these
properties directly. For the other entries the following small
finite check uses the regular representation of \(R\) over
\(\mathbb Q\). For each such entry \(t\), write
\(s_j=\tr(m_{t^j})\), where \(m_w\) is multiplication by \(w\)
on the \(48\)-dimensional space. If \(e_i\) are the \(48\)
ordered basis monomials, the trace is the sum over \(i\) of
the \(i\)-th coordinate of \(t^je_i\). Compute \(a_0=1\) and
\[
 a_i=-\frac1i\sum_{j=1}^i a_{i-j}s_j,\qquad 1\le i\le48 .
\]
For each entry, these reductions give
\[
 a_i\in\mathbb Z,\qquad |a_{48}|=1,\qquad
 \sum_{i=1}^{48}|a_i|256^{48-i}<256^{48}.
\]
By Newton's identities these are the coefficients of the
characteristic polynomial of \(m_t\) in descending order.
The polynomial annihilates \(t\), and its leading term dominates
all others for modulus at least \(256\). This proves the bounds.

Since \(d\) is a unit, the auxiliary \(b_0,c_0\) are integral.
Each term of \eqref{eq:figure} has at most twelve factors from
\(A\) or its transpose, two per crossing and one per overlap.
Hence
\[
 \Delta=(d-1)^{12}(f-f_0)
\]
is an algebraic integer in \(K\). At the three positive-branch
embeddings \(f\) is the pivotal trace of a unitary on
\(\beta^{\otimes3}\). Its modulus is at most \(d^6<2^{24}\),
by the trace estimate on each multiplicity space with positive
weights. Since \(|x|,|b|<3\) at every embedding, the coordinates
above give \(|f_0|<2^{20}\). Thus \(|f-f_0|<2^{25}\) on this branch.

On the other three embeddings \(|d-1|>1\), so every entry of \(A\)
and of its transpose has modulus less than \(256\). Both \(|d|\)
and \(|1/d|\) are less than \(16\). It follows from the formulas
of Section~\ref{sec:figure} that overlap entries have modulus at
most \(2^8\) and crossing entries at most \(2^{20}\), since
\(15\cdot256^2<2^{20}\). The same bounds apply to the algebraically
barred blocks. There are at most \(16^8\) terms per total simple,
with \(30\) choices of total and each weight of modulus at most
\(16\). We obtain
\[
 |f|\le 30\cdot16\cdot16^8\cdot(2^{20})^4(2^8)^4<2^{153}.
\]
Using \(|N_{\mathbb Q(d)/\mathbb Q}(d-1)|=15\) now gives
\begin{equation}\label{eq:norm}
 |N_{K/\mathbb Q}(\Delta)|<15^{36}2^{3(25+154)}.
\end{equation}

Use the following four primes. The second column gives one cubic
root modulo each prime.
\[
 \begin{array}{rr}
 p & x_1\\\hline
 724913941 & 621064431\\
 724620661 & 32626423\\
 724481701 & 274822098\\
 724341901 & 360131266
 \end{array}
\]
In each row the quadratic \(X^2+x_1X+x_1^2-4\) gives the two
other roots. For each of the six ordered pairs, take the smaller
nonnegative roots in succession for \(v,y,z,s_0,c_0\).
All the indicated equations split. Evaluating \eqref{eq:total}
as in Proposition~\ref{prop:figure} gives \(f-f_0=0\bmod p\)
in every one of these \(24\) cases. The companion \texttt{value.py}
checks the characteristic polynomials, the primality and root
conditions and the \(24\) sums. For the finite-field matrix products,
each dot product uses at most \(16\) products of reduced residues,
and \(16(p-1)^2<2^{63}\) throughout.

Over the localized coefficient ring of
Proposition~\ref{prop:figure} all six coordinates of \(\Delta\)
are therefore divisible by \(p\). Indeed the reduction is of the
form \(g(x)+bh(x)\), with both polynomials of degree at most two.
At each of three distinct \(x\) it vanishes for two distinct \(b\),
so both polynomials vanish identically modulo \(p\). Taking the
determinant of multiplication by \(\Delta\) on the six-dimensional
space shows that its norm is divisible by \(p^6\) in this localized
ring. The norm is an integer and none of the primes is inverted,
so the divisibility holds in \(\mathbb Z\). The sixth power of
the product of the four primes exceeds the right side of
\eqref{eq:norm}. Thus the norm vanishes and \(f=f_0\).
Proposition~\ref{prop:filter} finishes the proof.
\end{proof}

\section{Boundaries of contractible four-manifolds}
\label{sec:integral}

For a closed connected oriented \(M\) put
\(z(M)=D\,\TV_{\A}(M)\), so \(z(S^3)=1\).
The numerator \(2\) used to isolate \(\beta\) in
Proposition~\ref{prop:filter} also creates the homology of order
two. We now use numerator one on a slice knot and recover information
on the same color from two powers of its invariant. Passing to the
slice knot squares a degree-three quantity. Its degree over the
cyclotomic field stays three.

\begin{proposition}\label{prop:two}
Write \(-J\) for the reverse mirror of a knot \(J\), and put
\(J_1=4_1\mathbin{\#}(-4_1)\), \(J_2=J_1\mathbin{\#}J_1\).
The \(458\) normalized values
\[
 z_{m,n}=z\bigl(S^3_{-1/(15n)}(J_m)\bigr),
 \qquad m=1,2,\quad 1\le n\le229,
\]
generate \(K\) over \(\mathbb Q\). Every one of these manifolds
bounds a smooth contractible four-manifold.
\end{proposition}
\begin{proof}
Both knots are smoothly concordant to the unknot. Indeed for
any knot, delete a short trivial arc to obtain a properly embedded
arc in a three-ball. Its product with the interval gives a disk
in a rounded four-ball, with boundary the knot summed with its
reverse mirror. Puncturing the disk and the ball at an interior
point gives the required concordance, and we may take connected
sums of the disks. Apply Lemma~\ref{lem:cob} with \(M=S^3\) and
cap the incoming end by the four-ball.

Use the notation of Proposition~\ref{prop:filter}. Define
\[
 B=\frac{F_{\C}(J_1;\beta)}{d^2},\qquad
 u_h=\frac{F_{\C}(J_1;b_{[h]})}{15d},\qquad
 L=\mathbb Q(\zeta).
\]
Put \(B_0=F_{\C}(4_1;\beta)/d^2\).
Then \(\mathbb Q(B_0)=K\) by Proposition~\ref{prop:figure}, and
\(K\cap L=\mathbb Q(d)\). The intersection contains \(\sqrt{229}\)
by the quadratic Gauss sum, and it is abelian over \(\mathbb Q\),
so it is contained in the fixed field of the three-cycles of
\(\operatorname{Gal}(K/\mathbb Q)\). Thus \([L(B_0):L]=3\).

In a unitary category the reverse mirror evaluates by the adjoint
of the knot diagram, and \(\beta\) is self-dual. Since \(B_0\)
lies in the real field \(K\), the normalized connected sum gives
\(B=B_0\overline{B_0}=B_0^2\). One can also see this directly
from the zero-writhe braid in Section~\ref{sec:figure} by inverting
the braid for the reflected diagram. Because
\([L(B_0):L(B)]\le2\) divides three, we have \([L(B):L]=3\).

The surgery chain with framings \(0,15n\) gives
\[
 z_{m,n}=\sum_i F_{\C}(J_m;i)(ST^{15n}S)_{i0}.
\]
Here \(F_{\C}(J_m;i)=d_i(F_{\C}(J_1;i)/d_i)^m\), since opening the
knot along one simple strand gives a scalar endomorphism and
connected sum composes these endomorphisms. In particular the
normalization uses \(d_{b_{[h]}}=15d\).
Only the \(b\)-block gives nonconstant frequencies in \(n\).
The \(114\) frequencies \(\zeta^{15\tau k^2}\) are distinct on
the nonzero sign classes \([k]\bmod229\).
Let \(\mathbf e\) be the all-ones vector on these classes and set
\[
 P_{kh}=\zeta^{2\tau kh}+\zeta^{-2\tau kh}.
\]
Summing the characters over the nonzero residues gives
\(P\mathbf e=-\mathbf e\) and
\(P^2=229I-2\mathbf e\mathbf e^{\mathsf t}\).
Thus \(P\) is invertible over \(L\), since the latter matrix
has eigenvalues \(229\) and \(1\).
By the entries of \(S\), the vector of Fourier coefficients at the
indicated frequencies, multiplied by \(229\), is
\begin{equation}\label{eq:fourier}
 C_m=(1-d^2 B^m)\mathbf e-15d\,P(u_h^m)_h .
\end{equation}

Suppose both \(C_1,C_2\) had entries in \(L\). Applying \(P^{-1}\)
in \eqref{eq:fourier} shows, for any fixed \(h\), that both
\(a=u_h-cB\) and \(a'=u_h^2-cB^2\) belong to \(L\), where
\(c=d/15\). Consequently
\[
 (c^2-c)B^2+2acB+a^2-a'=0 .
\]
Since \(c\ne0,1\), this contradicts the degree of \(B\).

Let \(E\subset K\) be the field generated by the \(z_{m,n}\).
If a three-cycle fixes \(E\) pointwise, then
\(E\subset\mathbb Q(d)\subset L\), giving precisely the excluded
condition by Fourier inversion. If a transposition fixes \(E\)
pointwise, extend it to an automorphism of the algebraic numbers.
Its action on \(\zeta\) has nonsquare exponent because it negates
\(\sqrt{229}\). Thus it carries the nonconstant frequencies to a
disjoint set. Uniqueness of the expansion in the \(229\) characters
of \(\mathbb Z/229\) gives \(C_1=C_2=0\), also excluded.
There is no nontrivial element fixing \(E\) pointwise, so \(E=K\).
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:S3}]
By the split union surgery formula,
\(z(M\mathbin{\#}M')=z(M)z(M')\).
We select a product of the values of Proposition~\ref{prop:two}
that generates \(K\) both before and after division by \(D\).

Choose such a value \(\alpha\notin\mathbb Q(d)\).
A three-cycle cannot send \(\alpha\) to \(\pm\alpha\), by its order
and the fixed field of the three-cycles. At most one transposition
\(\rho\) sends \(\alpha\) to \(\pm\alpha\), since the product of
two different transpositions is a three-cycle. If there is such a
\(\rho\), choose a nonzero value \(\gamma\) in the collection moved
by \(\rho\). Put \(e=3435\) and \(I=\{-1,0,\ldots,2e-1\}\).
Replace \(\gamma\) by a positive power, if needed, so that
\[
 \rho(\gamma)/\gamma\notin
      \{(\rho(D)/D)^{-k}:k\in I\}.
\]
Indeed \(D=15(1+d^2)\) is positive at every real embedding,
so \(\rho(D)/D\) is positive. The original ratio for
\(\gamma\) is real and different from one. If negative we keep it,
and if positive its powers are pairwise distinct. If there is no
such transposition take \(\gamma=1\), still with the same \(e,I\).

For \(w_j=\alpha^{2j}\gamma\) the exceptional transposition, if it
exists, fixes none of the \(D^\ell w_j\) for
\(-1\le\ell\le 2e-1\). For each other
nonidentity \(\sigma\) the ratios
\[
 \frac{\sigma(w_j)}{w_j}=
 \left(\frac{\sigma(\alpha)}{\alpha}\right)^{2j}
 \frac{\sigma(\gamma)}{\gamma},\qquad j=1,2,\ldots,
\]
are pairwise distinct since \(K\) is totally real and
\(\sigma(\alpha)/\alpha\ne\pm1\).
Omitting the finitely many \(j\) giving one of the ratios
\((\sigma(D)/D)^{-\ell}\), \(\ell\in I\), makes every
\(D^\ell w_j\), \(\ell\in I\), a generator of \(K\).

The product is realized by a connected sum of boundaries of
smooth contractible four-manifolds. The boundary connected sum of
the fillings is contractible, since it joins contractible spaces
by a tree of one-handles. Lemma~\ref{lem:hyper} and the observation
following Lemma~\ref{lem:cob} preserve such a filling and all three
invariants while giving a hyperbolic boundary of volume greater
than \(V_0\). For any fixed manifold the values of
the three inputs in either normalization are conjugate under the
order-three subgroup by the cyclic choices of \((x,b)\) in
Section~\ref{sec:fifteen}. Thus the same manifold works for all
three, and the three values are distinct. The same observation
applies to the explicit surgery in Section~\ref{sec:figure}.

Finally apply Lemmas~\ref{lem:bundle} and \ref{lem:volume} to
the integral homology sphere realizing \(z=w_j\). Use \(e=3435\)
as in Proposition~\ref{prop:filter} and choose \(b=2s\) as in
Proposition~\ref{prop:bundle} to obtain each sufficiently large
genus. The two bundle values are \(D^{b-2}w_j\) and
\(D^{b-1}w_j\), both generators by construction. The first
homology is \(\mathbb Z\oplus(\mathbb Z/e)^{b-2}\), hence
\(\mathbb Z\) for genera divisible by \(e\).
\end{proof}

\section{Torus knots and two restrictions of the Kirby color}\label{sec:knots}

For any ribbon fusion category \(\B\), write \(\Delta_{\B}=\Dim(\B)\)
and let \(K_{\B}\) be the link evaluation with its own Kirby color.
Put
\[
 \kappa_{\B}(L)=\Delta_{\B}^{-m}K_{\B}(L)
\]
for a link with \(m\) components. For modular \(\C\) we have
\(\Delta_{\C}=D^2\) in the notation of \eqref{eq:surgery}.
A simple label always means an isomorphism class. Unless
positivity is specified, \(d_i\) denotes the given ribbon dimension.

\subsection{Galois conjugates on a meridian}

We use the diagonal elements of the genus-one congruence quotient.
Plavnik, Schopieray, Yu and Zhang
\cite[Theorem 4.1.6]{PSYZ} study the relation between
Galois-stable subcategories and integral centralizers. Here we need a knot operation
that acts on each individual label.

\begin{lemma}\label{lem:torus}
Fix finitely many complex modular categories. There is a common
positive integer \(N\) divisible by their twist orders, with all
their simple dimensions in \(\mathbb Q(\zeta_N)\), and a family of
zero-framed knots \(J_\sigma\) indexed by the automorphisms
\(\sigma\) of this field, such that in every category
\begin{equation}\label{eq:torus}
 F_{\C}(J_\sigma;i)=\sigma(d_i)
   =F_{\C}(-J_\sigma;i).
\end{equation}
Here \(-J\) denotes the reverse mirror of \(J\).
\end{lemma}
\begin{proof}
Take a common multiple \(N\) of the levels of linear
normalizations of the modular representations.
Dong, Lin and Ng \cite[Theorem II, (4.2)--(4.4) and Remark 4.5]{DLN}
give the divisibility and field assertions and identify the
matrix of \(\operatorname{diag}(a,a^{-1})\) modulo the level with
\(G_\sigma\), where \(\sigma(\zeta_N)=\zeta_N^a\). In their convention
\[
 (G_\sigma)_{jk}=\epsilon_\sigma(j)\delta_{\widehat\sigma(j),k},
 \qquad
 \sigma\!\left(\frac{S_{ij}}{S_{0j}}\right)
   =\frac{S_{i,\widehat\sigma(j)}}{S_{0,\widehat\sigma(j)}} .
\]
The ratio is independent of the normalization of \(S\).

Use the meridian and longitude of the standard solid torus as
the coordinate curves, so that the upper unipotent generator
preserves the meridian. In the basis of colored cores, inserting
a meridional curve of color \(i\) in the boundary collar acts by
the diagonal matrix \(A_i\) with entries \(S_{ij}/S_{0j}\).
Indeed each core is simple and the Hopf link gives the scalar
after closure. Transport of the collar by \(g\in\mathrm{SL}_2(\mathbb Z)\)
replaces \(A_i\) by \(\rho(g)A_i\rho(g)^{-1}\).
This follows by composing the two mapping cylinders with the
curve insertion. Any projective scalar cancels in conjugation.

Choose \(g\) with first column \((a,N)^{\mathsf t}\), where \(a\)
is a representative prime to \(N\). Modulo \(N\) it is the product
of \(\operatorname{diag}(a,a^{-1})\) and an upper unipotent matrix.
The latter acts diagonally. The transported operator is therefore
diagonal with vacuum eigenvalue
\(S_{i,\widehat\sigma(0)}/S_{0,\widehat\sigma(0)}=\sigma(d_i)\).
Gluing in the complementary solid torus gives exactly this scalar
relative to the empty diagram. The curve is the torus knot of
slope \((a,N)\), with torus framing \(aN\) up to sign, hence
with the same evaluation as at framing zero. Replacing \(a\)
by \(-a\) gives the mirror up to orientation. The automorphism
is then followed by complex conjugation, which fixes the real
dimension and all its conjugates. Reversing orientation replaces
\(i\) by \(i^*\), of the same dimension.
\end{proof}

Define \(q_{\sigma i}=\sigma(d_i)/d_i\). On a strand of simple
color \(i\), tying in \(J_\sigma\) multiplies the evaluation by
\(q_{\sigma i}\), since closure of the corresponding endomorphism
multiplies its scalar by \(d_i\). Tying in
\(J_\sigma\#(-J_\sigma)\) multiplies it by \(q_{\sigma i}^2\).
All the latter numbers and all their field conjugates are
strictly positive real numbers.

For \(s=1,2\), choose a rational polynomial \(P_s\) in the variables
indexed by \(\sigma\) which on the joint spectral points
\((q_{\sigma i}^s)_\sigma\) equals the indicator of the all-ones
point, simultaneously for the finite list. In each coordinate
multiply the minimal polynomials over \(\mathbb Q\) of the
values other than one, dividing each polynomial by its value at
one. The product over coordinates works. Since the dimensions
are algebraic integers, these tests select respectively
\begin{equation}\label{eq:arith}
 d_i\in\mathbb Z,\qquad d_i^2\in\mathbb Z .
\end{equation}
This argument does not require positive dimensions.

\subsection{The four-dimensional filling}

On each of the \(m\) components of an integral surgery diagram
\(L\), place a small zero-framed meridian. Choose disjoint balls
for these operations, each meeting \(L\) in one standard arc.
Tie arbitrary knots into the meridians away from those arcs,
retaining framing zero. Denote the surgery manifold by \(Y\).

\begin{lemma}\label{lem:fill}
The manifold \(Y\) is an integral homology sphere. If all the
inserted knots are smoothly slice, \(Y\) bounds a smooth compact
contractible four-manifold.
\end{lemma}
\begin{proof}
If \(A\) is the linking matrix of \(L\), the enlarged matrix is
\[
 \begin{pmatrix} A&I_m\\ I_m&0\end{pmatrix}.
\]
It is unimodular and has signature zero. The knotted meridians
alone form a split union. In the slice case take disjoint slice
disks in the four-ball, one for each meridian. The complement
\(X\) of open normal neighborhoods of the disks has boundary
the zero surgery on the meridians since a slice disk gives the
zero framing. By excision, or by restoring the normal disk
bundles, the only nonzero reduced integral homology of \(X\)
is \(H_1(X)=\mathbb Z^m\), generated by the meridians of the
disks. Van Kampen applied to the same restoration shows that
these loops normally generate \(\pi_1(X)\).

Now attach two-handles along \(L\) with the original framings.
Each attaching circle represents, up to conjugation, one
of the disk meridians. Indeed outside the disjoint balls the
closing path can be moved to the boundary of its own ball,
since the complement of the balls in \(S^3\) is simply connected.
Inside, the arc with this closure is a small meridian of the
knotted circle, since the knot was tied away from the clasp.
This argument concerns the homotopy class of one attaching
circle at a time before any two-handle is added. It proves the
normal generation assertion needed for the filling. The relative
boundary map on the new handles is the identity onto \(H_1(X)\)
after orientations are chosen. The resulting filling is simply
connected and acyclic, hence contractible.
\end{proof}

For the operation with \(s=2\) each monomial uses connected sums
of knots with their reverse mirrors. These are ribbon, by the
usual disk obtained by taking a knotted arc times an interval
in \(B^3\times[0,1]\). Its boundary consists of the arc and
its mirror with opposite orientations joined at the ends.
Smooth sliceness suffices for Lemma~\ref{lem:fill}. We use
the product description of the disk to control the
diffeomorphism type of the double.

\begin{lemma}\label{lem:standard}
When the meridians are tied with connected sums of knots
and their reverse mirrors as above, the filling \(X_1\) of
Lemma~\ref{lem:fill} can be chosen with
\(X_1\times[0,1]\cong B^5\) after smoothing corners.
The hyperbolic replacement in Lemma~\ref{lem:hyper}
can preserve this property. In particular the resulting
three-manifold embeds smoothly in the standard \(S^4\)
with contractible complementary closures.
\end{lemma}
\begin{proof}
Write the knot tied into the \(j\)-th meridian as
\(Q_j\#(-Q_j)\), reordering the summands. Take disjoint
proper arcs \(\alpha_j\) in a three-ball, knotted separately
as \(Q_j\), and take the disks
\(\alpha_j\times[0,1]\) in \(B^3\times[0,1]\).
If \(U\) is the exterior of the arcs, the disk exterior is
\(U\times[0,1]\). On taking one more interval product, we
attach five-dimensional two-handles to \(U\times D^2\).
Their attaching circles are freely homotopic to the meridians
of the arcs by the proof of Lemma~\ref{lem:fill}.

These homotopies may be taken in
\(\partial(U\times D^2)\). Indeed this boundary is the union
of \(U\times S^1\) and \(\partial U\times D^2\) along
\(\partial U\times S^1\). Since \(\partial U\) is connected,
van Kampen shows that inclusion into \(U\times D^2\)
induces an isomorphism on fundamental groups. In dimension
four, a homotopy of a link of circles can be perturbed
relative to its ends to an isotopy by general position:
a coincidence at equal time has three parameters and
codimension four. See also the argument in
\cite[Lemma 3.4]{GNS}. We thus put the attaching circles
at the standard meridians in \(\partial U\times\{0\}\).

There are two homotopy classes of oriented normal framings
on each of these circles. The meridians form a basis of
\(H_1(U;\mathbb Z)\), so a smooth map \(h:U\to S^1\) can
have arbitrary prescribed degrees there. The diffeomorphism
\((x,z)\mapsto(x,h(x)z)\) fixes the circles and alters their
framings by those degrees modulo two, since
\(\pi_1(\mathrm{SO}(2))\to\pi_1(\mathrm{SO}(3))\) is
reduction modulo two. Take the framings that restore the
removed arc neighborhoods times \(D^2\). Each such piece
is \(D^2\times[0,1]\times D^2\), attached along
\(S^1\times[0,1]\times D^2\). The result is
\(B^3\times D^2\), as required.

For the second assertion let \(M=\partial X_1\).
Cap the bottom unlink of the concordance used in
Lemma~\ref{lem:hyper} by standard disks in a lower collar.
The top link \(J\) then bounds disjoint smooth disks in a
collar added to \(X_1\). Delete their open normal neighborhoods
and attach two-handles on small meridians of \(J\) with
framing \(-n\), where \(n\) is a sufficiently large
\emph{even} common multiple of the required twist orders.
The boundary is zero surgery on \(J\) with the added
meridians, hence \(1/n\) surgery on \(J\) as in
Lemma~\ref{lem:hyper}. Here the disk framings are the
preferred ones, since \(X_1\) is contractible. With zero
framings on the small meridians one would simply restore
the disk neighborhoods and recover \(X_1\). This is the
local disk-exterior construction in \cite[\S6]{Gompf}.
Compare Larson's even-denominator embedding for slice links in
\(S^3\) \cite[Theorem 5.6]{Larson}. After taking the product
with an interval the two sets of
framings agree up to homotopy, by the same map between
fundamental groups of rotation groups. Thus the new filling
times an interval is again a five-ball. Its boundary is the
double of the filling, giving the asserted embedding.
\end{proof}

\subsection{The centralizer evaluation}

\begin{proposition}\label{prop:recover}
For any finite list of positive modular categories and every
integrally framed link \(L\), the numbers
\(\kappa_{\mathcal I'}(L)\) are the same rational linear
combination of the numbers \(z_{\C}(Y)\) on integral homology
spheres, simultaneously in the list. For
\(\kappa_{\mathcal W'}(L)\) one may take the \(Y\) to bound
smooth compact contractible four-manifolds. In both statements
one may require hyperbolicity and volume greater than \(V_0\).
For arbitrary modular categories with the unit the only simple
satisfying the corresponding test in \eqref{eq:arith}, the same
conclusion holds with \(\kappa_{\C}(L)\).
\end{proposition}
\begin{proof}
For positive dimensions, \(|\sigma(d_i)|\le d_i\) by the
spectral radius bound on the fusion matrix. If the squares
of \(d_i,d_j\) are integral, then
\[
 d_i d_j=|\sigma(d_i d_j)|
   \le\sum_k N_{ij}^k |\sigma(d_k)|
   \le\sum_k N_{ij}^k d_k=d_i d_j .
\]
Thus every constituent has integral squared dimension. When
both dimensions are integral the constituent dimensions are
fixed by every \(\sigma\), by equality with positive sign.
The same conclusion holds for \(j=i^*\) if just \(d_i^2\)
is integral. This proves fusion closure, and also shows
that \(\mathcal W=\Vect\) when \(\mathcal I=\Vect\).
Maximality for weak integrality follows from
\cite[Proposition 2.18]{DGNO}.

Expand one copy of \(P_s\) on each meridian, independently.
Use the knot insertions for its monomials. After summation
the meridian has color \(\Omega_{\mathcal H}\), for
\(\mathcal H=\mathcal I\) or \(\mathcal W\). Its scalar on
a strand \(i\) is
\[
 \sum_{j\in\Irr(\mathcal H)}d_j\,\widetilde S_{ij}/d_i
   =\Delta_{\mathcal H}\,\mathbf 1_{\{i\in\mathcal H'\}}.
\]
Indeed the character \(j\mapsto\widetilde S_{ij}/d_i\) sends the
regular element of \(\mathcal H\) to zero unless it restricts to
the dimension character, by the eigenvector equation for that
element. Equality \(\widetilde S_{ij}=d_i d_j\) is equivalent
to trivial double braiding. Balancing computes the trace as a
positive weighted sum of phases with total weight \(d_i d_j\)
by \cite[Proposition 6.7(ii)]{DGNO},
so equality forces every phase to be one.

By \eqref{eq:surgery} and Lemma~\ref{lem:fill}, the resulting
linear combination of normalized manifold values is
\[
 \Delta_{\C}^{-m}\Delta_{\mathcal H}^{m}K_{\mathcal H'}(L)
   =\kappa_{\mathcal H'}(L),
\]
using \cite[Theorem 3.14]{DGNO}. In the last assertion of the
proposition the only meridian color left is the unit. The
result follows directly without the positivity argument.
Lemma~\ref{lem:hyper} gives the simultaneous hyperbolic
replacement and preserves the filling conditions.
\end{proof}

\section{Reconstruction with a transparent fermion}\label{sec:recover}

Let \(\B\) be a braided fusion category with positive ribbon
dimensions. Denote its symmetric center by \(\mathcal S\).
By super-Tannakian duality, the twist-one part
\(\mathcal T\) of \(\mathcal S\) is Tannakian and has index
one or two in \(\mathcal S\). Indeed in the description by
representations of a finite group with a central involution,
the positive twist acts by the involution
\cite[\S\S2.12 and 4.2]{DGNO}. We use this construction below
with \(\B=\mathcal H'\). In that case
\(\mathcal S=\mathcal H\cap\mathcal H'\) by double
centralization \cite[Corollary 3.11]{DGNO}.

\begin{lemma}\label{lem:reduce}
For \(\mathcal T=\operatorname{Rep}(G)\) as above,
\(\mathcal R=\B_{\mathcal T}\) has symmetric center
\(\Vect\) or \(\mathrm{sVec}\), of dimension
\(\eps=\Delta_{\mathcal S}/|G|\). Moreover,
\begin{equation}\label{eq:condense}
 \kappa_{\B}(L)=\kappa_{\mathcal R}(L)
\end{equation}
for every framed link. If \(\B=\mathcal W'\), the weakly integral
subcategory of \(\mathcal R\) is precisely its symmetric center.
\end{lemma}
\begin{proof}
The free-module functor \(F:\B\to\mathcal R\) is dominant and
braided. The twist descends, since the regular function algebra
is transparent and has trivial twist. The dimensions in the
quotient are positive, and
\(\Delta_{\B}=|G|\Delta_{\mathcal R}\).
Under the equivalence \(\B\simeq\mathcal R^G\), the center
\(\mathcal S\) corresponds to the equivariantization of the
symmetric center of \(\mathcal R\)
\cite[Propositions 4.26 and 4.30(iii)]{DGNO}.
This proves the dimension assertion. A center of dimension two
here is \(\mathrm{sVec}\), since its nontrivial simple has
twist \(-1\) by descent from the nontrivial sign of the
involution. Equivalently, a Tannakian center in the quotient
would give a Tannakian \(\mathcal S\).

For each simple \(X\) of \(\mathcal R\) with stabilizer \(G_X\),
the simples of \(\B\) over its orbit are indexed by irreducible
projective representations \(V\) of \(G_X\) with one fixed
factor set. Their images consist of \(\dim V\) copies of each
distinct translate of \(X\), so their dimensions are
\([G:G_X]\dim(V)d_X\), by the description in
\cite[proof of Proposition 4.26]{DGNO}. Summing \((\dim V)^2\)
gives \(|G_X|\). Thus \(F(\Omega_{\B})=|G|\Omega_{\mathcal R}\),
proving \eqref{eq:condense}. The same computation applies to any
central Tannakian subcategory.

If \(d_X^2\) is integral, a simple above it also has integral
squared dimension. In \(\B=\mathcal W'\) such a simple belongs
to \(\mathcal W\cap\mathcal W'=\mathcal S\). Its entire image
is therefore transparent. The converse follows from the
description of the center.
\end{proof}

\begin{proposition}\label{prop:super}
For a positive ribbon fusion category \(\mathcal R\) with
symmetric center \(\Vect\) or \(\mathrm{sVec}\), the numbers
\(\kappa_{\mathcal R}(L)\) for all framed links determine
\(\mathcal R\) up to ribbon equivalence.
\end{proposition}
\begin{proof}
Put \(\Delta=\Delta_{\mathcal R}\). Let \(M(Y)\) be a
zero-framed Kirby meridian around a bundle carrying \(Y\).
On a simple channel it acts by \(\Delta\) for a transparent
simple and by zero otherwise, by the character argument of
Proposition~\ref{prop:recover}. The Hopf-link ratios are
characters also in the degenerate case, by nesting two
meridians around the same simple strand. If there is a
nontrivial transparent simple \(f\), it has \(\theta_f=-1\).
Consequently in both cases the unit projector is
\begin{equation}\label{eq:ferproj}
 P_{\one}(Y)=\frac{\id_Y+\theta_Y}{2\Delta}\,M(Y).
\end{equation}
For \(H_{a,b}\) the Hopf link of framings \(a,b\), this gives
\[
 \frac{\kappa_{\mathcal R}(H_{0,0})+
       \kappa_{\mathcal R}(H_{1,0})}{2}
     =\frac{1}{\Delta}.
\]
In fact the sum in the numerator before normalization inserts
\(2\Delta P_{\one}\) on the first component. Hence both \(\Delta\)
and all the unnormalized \(K_{\mathcal R}(L)\) are known.

In the band operation of Lemma~\ref{lem:moments}, replace the
normalized meridian by \eqref{eq:ferproj}. A twist of the whole
bundle is drawn by a full rotation of its ribbons, including the
individual framing turns. Both terms are ordinary link operations
with the same prescribed labels on the band. The cap and cup
calculation is unchanged, so all joint moments in
\eqref{eq:moments} are known. We may include as coordinates any
finite linear combinations of normalized link values with
additional Kirby components. To see this, give each additional
component its own new name in that moment, independent of every
other occurrence. Its weight \(d_j^2\) cancels the normalization
\(1/d_j\) and supplies its Kirby coefficient \(d_j\). Use fresh
names in each factor of every product.

In particular, on two names take the trace of \eqref{eq:ferproj}
on \(i\otimes j^*\), dividing by \(d_i d_j\). This is realized
by closing two parallel ribbons, reversing the orientation of
the second. The coordinate obtained is
\[
 t(i,j)=\frac{\delta_{ij}}{d_i d_j}.
\]
The largest size of an invertible array of these entries is
the number of simples, and its diagonal gives the positive
dimensions. Interpolation of the finite positive measures in
Proposition~\ref{prop:matching}, now with \(t\) in place of
the normalized Hopf array, matches all the labels and all their
colored link values simultaneously.

The trace of \eqref{eq:ferproj} on \(i\), on \(i\otimes j\),
and on \(i\otimes j\otimes k^*\) gives the unit test, duality,
and \(N_{ij}^{k}\), respectively. The last trace distinguishes
\(k\) from \(f\otimes k\) even when both occur. The twists come
from the framed unknots. In Lemma~\ref{lem:contractions} use
\eqref{eq:ferproj} whenever a unit projector is needed to pair
two vertices. Thus all the same invariant polynomials agree.
Lemma~\ref{lem:closed} holds for braided fusion categories,
so the orbit argument of Section~\ref{sec:orbit} gives the
required ribbon equivalence.
\end{proof}

Parts (1) and (2) of Theorem~\ref{thm:integral} follow by
combining Proposition~\ref{prop:recover},
Lemma~\ref{lem:reduce} and Proposition~\ref{prop:super}.

\section{The exact criterion under solvability}\label{sec:solv}

An even link here means an integrally framed link with all
framings even. Let \(A\) be its linking matrix and put
\(\sigma=\sgn A\). Every oriented integral homology sphere admits
an even surgery presentation by Kaplan's theorem
\cite{Kaplan}, also recalled in \cite[\S2]{AGL}. In such a
presentation \(A\) is unimodular, its size \(m\) is even, and
\(\sigma\) is a multiple of eight. The surgery trace is spin.
If the sphere bounds a smooth contractible four-manifold, gluing
this filling with reversed orientation gives a smooth closed
spin four-manifold, since the boundary spin structure is unique.
Thus \(16\mid\sigma\) by Rokhlin's theorem.

\subsection{Removing a solvable Tannakian subcategory}

\begin{lemma}\label{lem:average}
Let \(L\) be an even link with unimodular linking matrix. If
\(g\) is an invertible simple of a positive modular category
\(\C\) and \(\theta_g=1\) or \(-1\), then
\[
 K_{\C}(L)=K_{\langle g\rangle'}(L).
\]
For a Tannakian subcategory \(\mathcal U=\operatorname{Rep}(G)\)
with \(G\) solvable, set \(\mathcal M=(\mathcal U')_{\mathcal U}\).
Then \(\mathcal M\) is modular and
\begin{equation}\label{eq:gaug}
 \xi_{\C}=\xi_{\mathcal M},\qquad
 \frac{K_{\C}(L)}{\Delta_{\C}^{m/2}}
  =\frac{K_{\mathcal M}(L)}{\Delta_{\mathcal M}^{m/2}} .
\end{equation}
\end{lemma}
\begin{proof}
Let \(b_i\) be the double braiding of \(g\) with \(i\), a
scalar since \(gi\) is simple. Replacing the \(k\)-th color
\(i_k\) by \(gi_k\) preserves its dimension. In the ribbon
evaluation this amounts to adding a parallel \(g\) with
the same framing. Moving it off all the other strands by
crossing changes gives the factor
\[
 \theta_g^{A_{kk}}\prod_{j=1}^m b_{i_j}^{A_{kj}} .
\]
Indeed a crossing change contributes the double braiding
or its inverse. The self-linking with \(i_k\) is \(A_{kk}\);
the remaining \(g\)-knot contributes \(\theta_g^{A_{kk}}\),
since a zero-framed knot colored by an invertible has value
one. This last fact also follows by changing self-crossings:
the change of writhe by two is compensated by
\(b_g=\theta_g^2\). This scalar is one for the present \(g\).
Consequently every \(b_{i_j}\) stays unchanged in the orbit
of the replacements by powers of \(g\). Summing over the orbit
gives zero unless \(\prod_j b_{i_j}^{A_{kj}}=1\) for all \(k\).
This follows by reindexing even when the action has stabilizers.
Since \(A^{-1}\) is integral, all the \(b_{i_j}\) must be one.

For cyclic \(G\) of prime order take \(g\) generating
\(\operatorname{Rep}(G)\). The first assertion and
\eqref{eq:condense} give
\(K_{\C}=|G|^m K_{\mathcal M}\). Also
\(\Delta_{\C}=|G|^2\Delta_{\mathcal M}\). Modularity and
central charge invariance follow from
\cite[Proposition 4.56 and Corollary 6.18]{DGNO}.
For general solvable \(G\), take a normal subgroup \(H\)
with \(G/H\) cyclic of prime order. First remove
\(\operatorname{Rep}(G/H)\). The image of \(\mathcal U\)
is \(\operatorname{Rep}(H)\), and centralizing this image
then removing it gives \(\mathcal M\). Indeed in the
centralizer of \(\operatorname{Rep}(G/H)\) the correspondence
of subcategories respects centralizers, and successive
de-equivariantizations compose
\cite[Proposition 4.30(iii) and Lemma 4.32]{DGNO}.
This proves \eqref{eq:gaug} by induction.
\end{proof}

\subsection{The contribution of the weakly integral subcategory}

\begin{proposition}\label{prop:solv}
Suppose \(\mathcal W\) is solvable, let
\(\mathcal R=\mathcal R_{\mathcal W}(\C)\), and let \(\eps\)
be the dimension of the symmetric center of \(\mathcal R\).
For every even surgery diagram \(L\) of an integral homology
sphere \(Y\),
\begin{equation}\label{eq:mainR}
 z_{\C}(Y)=\xi_{\C}^{-\sigma}
    \frac{K_{\mathcal R}(L)}{(\eps\Delta_{\mathcal R})^{m/2}} .
\end{equation}
\end{proposition}
\begin{proof}
Take \(\B=\mathcal W'\) and \(\mathcal T\) as in
Section~\ref{sub:integral}. Extend \(\mathcal T\) to a
maximal Tannakian subcategory
\(\mathcal U=\operatorname{Rep}(G)\) of \(\mathcal W\).
The group \(G\) is solvable by \cite[Proposition 4.5]{ENO2}.
Apply Lemma~\ref{lem:average} and work in the modular
category \(\mathcal M=(\mathcal U')_{\mathcal U}\).
There we have two subcategories
\[
 (\B\vee\mathcal U)_{\mathcal U}\simeq\mathcal R,\qquad
 \Pp=(\mathcal W\cap\mathcal U')_{\mathcal U}.
\]
For the equivalence use \(\B\cap\mathcal U=\mathcal T\)
and \cite[Corollary 4.36]{DGNO}. The two subcategories
centralize each other. Moreover the dimension formulas of
\cite[Theorem 3.14 and Proposition 4.26]{DGNO} give
\[
 \Delta_{\mathcal R}=\frac{\Delta_{\C}}
             {\Delta_{\mathcal W}\Delta_{\mathcal T}},
 \qquad
 \Delta_{\Pp}=\frac{\Delta_{\mathcal W}\Delta_{\mathcal T}}{|G|^2},
 \qquad
 \Delta_{\mathcal R}\Delta_{\Pp}=\Delta_{\mathcal M}.
\]
For the middle equality take the centralizer of \(\mathcal U\)
inside \(\mathcal W\) and use
\(\mathcal W\cap\mathcal W'\cap\mathcal U=\mathcal T\).
Thus the two subcategories are mutual centralizers,
with common symmetric center of dimension \(\eps\).

For \(\eps=1\) they split \(\mathcal M\) as a Deligne product.
For \(\eps=2\) denote the common fermion by \(f\).
Then \(\mathcal R\vee\Pp=\langle f\rangle'\) by double
centralization, and
\(K_{\mathcal M}(L)=K_{\mathcal R\vee\Pp}(L)\)
by Lemma~\ref{lem:average}. In both cases the tensor product
functor \(\mathcal R\boxtimes\Pp\to\mathcal R\vee\Pp\) is
braided, dominant and preserves the positive ribbon structures.
It carries the Kirby color to \(\eps\) times the target
Kirby color. To verify the scalar, the image of the regular
element is a positive common dimension eigenvector for the
images of all objects. The image of the sum of all simples
has full support by dominance, so its multiplication matrix
is strictly positive by rigidity. Perron uniqueness makes
the two regular elements proportional. Evaluating dimensions
gives the ratio \(\Delta_{\mathcal M}/\Delta_{\mathcal R\vee\Pp}
=\eps\). Consequently
\begin{equation}\label{eq:splitK}
 K_{\mathcal M}(L)=\eps^{-m}K_{\mathcal R}(L)K_{\Pp}(L).
\end{equation}

By construction \(\Pp\) is the core of \(\mathcal W\) in the
sense of \cite[\S5]{DGNO}. Solvability implies weak group
theoreticity, so Natale's theorem \cite[Theorem 1.1]{Natale}
makes \(\Pp\) a product of a pointed category and possibly
one Ising category. We claim
\[
 K_{\Pp}(L)=(\eps\Delta_{\Pp})^{m/2}.
\]
An Ising factor contributes \(2^m\). Indeed the centralizer
of its fermion is \(\mathrm{sVec}\), so Lemma~\ref{lem:average}
reduces the evaluation to a sum of \(2^m\) ones on an even
link. If the pointed factor has center \(\mathrm{sVec}\),
it splits off that factor. In the finite abelian group of
labels, the radical is generated by \(f\) and \(q(f)=-1\)
for the twist form \(q\). If \(f=2x\), then
\(q(f)=q(x)^4=b(f,x)=1\) for the polar form \(b\), a
contradiction. Thus there is a character to
\(\mathbb Z/2\) detecting \(f\), and its kernel is a
nondegenerate orthogonal complement.

For a nondegenerate pointed factor on a metric group
\((P,q)\), the evaluation is
\[
 \sum_{\mathbf x\in P^m}
   \prod_j q(x_j)^{A_{jj}}\prod_{j<k} b(x_j,x_k)^{A_{jk}} .
\]
This follows by the same crossing change calculation as in
Lemma~\ref{lem:average}. A unimodular integral change of
variables preserves the sum and transforms the matrix by
congruence. Adjoin a \(+1\) and a \(-1\) line to \(A\).
The resulting odd indefinite unimodular form is diagonalizable
over \(\mathbb Z\) by the classification of integral unimodular
forms \cite[Chapter V]{Serre}. The two added lines multiply
the sum by \(|P|\). The normalized positive Gauss sum is an
eighth root of unity. Indeed reduction by an isotropic
subgroup leaves the normalized Gauss sum unchanged
\cite[Proposition 6.1]{DGNO}. For anisotropic primary groups
use the lists in \cite[Propositions A.6 and A.13]{DGNO}.
The odd primary sums are products of ordinary quadratic
Gauss sums after normalization. At two the factors are
\((1\pm i)/\sqrt 2\) and
\((1-1+\zeta+\zeta)/2=\zeta\) with \(\zeta^8=1\)
\cite[Lemma A.11]{DGNO}. Since \(8\mid\sigma\),
the original sum is \(|P|^{m/2}\). Together with the
\(\mathrm{sVec}\) and Ising computations this proves the
claim. Substitution into \eqref{eq:splitK}, \eqref{eq:gaug}
and \eqref{eq:surgery} gives \eqref{eq:mainR}.
\end{proof}

\subsection{The eighth power of the central charge}

Suppose the categories in Theorem~\ref{thm:integral}(3) have
equivalent \(\mathcal R_{\mathcal W}\). First,
\[
 \xi_{\C}^{16}=\xi_{\E}^{16}.
\]
Indeed the standard \(K3\) surface admits a handle decomposition
with one zero-handle, twenty-two two-handles and one four-handle,
as described in the proof of \cite[Claim 4.18]{AGL}.
The two-handles alone give an even surgery on \(S^3\) with
boundary \(S^3\) and signature \(-16\). In \eqref{eq:mainR}
the left side is one. The last factor on the right is common
to the two categories and nonzero. Thus the sixteenth powers
agree. By Rokhlin's theorem this suffices for agreement on
all smooth contractible boundaries. Equality of the eighth
powers suffices for agreement on all integral homology spheres.

To prove necessity of the latter condition, start with the
eight-component plumbing link of the positive \(E_8\) form.
Its matrix is even unimodular of signature eight. We need a
presentation of that same signature for which
\(K_{\mathcal R}(L)\ne0\). Realize \(\mathcal R\) inside
\(\mathcal M\) as above. Apply the polynomial \(P_2\) directly to each of
the eight components, with no new meridians. In each monomial
tie in the prescribed numbers of the ribbon knots
\(J_\sigma\#(-J_\sigma)\) formed from Lemma~\ref{lem:torus}.
The calculation on simple colors takes place in \(\mathcal M\)
and holds for its ribbon subcategory \(\mathcal R\).
The surviving simples are exactly those of the symmetric
center by Lemma~\ref{lem:reduce}. Their total contribution
is \(\eps^8\) since all framings are even. Thus at least one
term of this linear combination is nonzero and the matrix
has not changed. Comparing \eqref{eq:mainR} on that manifold
forces equality of the eighth powers. Lemma~\ref{lem:hyper}
allows the prescribed hyperbolic restriction throughout.
This proves Theorem~\ref{thm:integral}(3).

\subsection{An equivalent description by changes of category}

There is an intrinsic description of the two equivalence relations
in Theorem~\ref{thm:integral}(3). On positive modular categories
consider the following reversible operations, up to ribbon
equivalence.
\begin{enumerate}
\item Take the Deligne product with a pointed modular category.
\item Replace \(\C\) by \((\mathcal U')_{\mathcal U}\) for a
Tannakian subcategory \(\mathcal U\) of prime dimension.
\item Take the Deligne product with an Ising modular category.
\end{enumerate}
The inverse in (2) allows any gauging realizing the given
category as the indicated quotient.

\begin{corollary}\label{cor:moves}
For two positive modular categories whose maximal weakly
integral subcategories are solvable, equality of normalized
values on integral homology spheres is equivalent to connection
by finitely many operations (1) and (2) and their inverses.
For smooth contractible boundaries the corresponding list is
(1)--(3) and their inverses.
\end{corollary}
\begin{proof}
Operations (1) and (2) preserve normalized values on integral
homology spheres by the pointed computation in
Proposition~\ref{prop:solv} and Lemma~\ref{lem:average}.
The Ising calculation there gives the additional factor
\(\xi_{\mathrm{Ising}}^{-\sigma}\), where the charge is a primitive
sixteenth root by \cite[Remark B.22(ii)]{DGNO}.
This factor is one on smooth contractible boundaries.

Conversely, use the common category \(\mathcal R\) determined
by Theorem~\ref{thm:integral}. In the proof of
Proposition~\ref{prop:solv}, passing from each category to
\(\mathcal M\) is accomplished by (2). When \(\eps=1\),
\(\mathcal M=\mathcal R\boxtimes\Pp\) with \(\Pp\) a product
of pointed modular and Ising factors. When \(\eps=2\), the
proof there gives \(\Pp=\mathrm{sVec}\boxtimes\mathcal Q\)
with \(\mathcal Q\) a product of the same types of modular
factors. Split off \(\mathcal Q\). Its centralizer in
\(\mathcal M\) contains \(\mathcal R\) and has dimension
\(2\Delta_{\mathcal R}\), hence is a minimal modular
extension of \(\mathcal R\).

Identify the two copies of \(\mathcal R\) by the ribbon
equivalence already obtained. By the extension theorem of
Lan, Kong and Wen
\cite[Lemma 4.11 and Theorems 4.25 and 5.4]{LKW},
the two such extensions differ by the action of a minimal
modular extension of \(\mathrm{sVec}\). For the algebraic
form of the theorem see \cite[Remark 3.1]{JF} and
\cite[Theorem 3.3(b)]{Sch}. Braided equivalences preserve
the unique positive ribbon structures. Explicitly, take the product
with a pointed modular or an Ising category of dimension
four and pass to local modules over
\(\one\oplus(f\boxtimes f')\), where \(f,f'\) are the two
distinguished fermions. This is (2) for their diagonal
boson. We have now related the original pair using all
three operations.

Write \(\sim\) for equivalence using just (1) and (2).
This relation is preserved by tensoring both sides with
the same modular category. The product of any two Ising
categories is equivalent under \(\sim\) to \(\Vect\).
This is the core calculation of
\cite[Lemmas B.23 and B.24]{DGNO}. Indeed, pass to the
quotient for their diagonal boson.
Its centralizer before taking the quotient has four
invertibles and one object of dimension two. The quotient
has dimension four and is integral, by the orbit dimension
formula in the proof of Lemma~\ref{lem:reduce}. Indeed,
the dimension of each simple in the quotient is rational and
an algebraic integer. Since the unit accounts for one of the
four dimensions, all simples have dimension one. It follows that all Ising factors give the same
class of order at most two under \(\sim\). If the original
pair agrees on integral homology spheres, their eighth
powers of the central charge agree. Each of (1) and (2)
preserves this power, while (3) changes its sign.
Consequently the Ising factors cancel in pairs under
\(\sim\), as required.
\end{proof}

\section{One manifold and fields of values}\label{sec:primitive}

Write \(\mathscr B\) for the oriented three-manifolds admitting
a smooth compact filling whose product with an interval is
a standard five-ball, as in Lemma~\ref{lem:standard}.
We will only need hyperbolic members of \(\mathscr B\) of
volume greater than \(V_0\).

\subsection{Simultaneous separation}

\begin{lemma}\label{lem:one}
Fix finitely many modular categories, with no positivity
assumption. Choose one common level and family of knots
\(J_\sigma\) for this whole list by Lemma~\ref{lem:torus}.
Mark any collection of pairs. Suppose for each
marked pair a surgery as in Lemma~\ref{lem:fill}, with each
meridian tied with connected sums of
\(J_\sigma\#(-J_\sigma)\), gives different normalized
values. There is one hyperbolic \(Y\in\mathscr B\), of
volume greater than \(V_0\), distinguishing all the marked
pairs simultaneously.
\end{lemma}
\begin{proof}
Use a split union of the chosen diagrams, with a separate
nonnegative integer variable \(n_j\) for the multiplicity
of each knot pair on each meridian. If all variables for
one diagram are set to zero its normalized invariant is
one, since the ordinary Kirby meridians force the unit on
every original component by \eqref{eq:kirby}. The normalized
invariant of the split union is the product for the individual
diagrams, by \eqref{eq:surgery}. Each marked difference is
therefore a nonzero function of these variables: isolate
its own diagram and set the others to zero.

For every category, each fixed choice of the surgery colors
contributes a constant times \(\prod_j b_j^{n_j}\), where
all \(b_j>0\) by \eqref{eq:torus}. Combine equal vectors
of bases in each difference and put \(n_j=n^j\), indexing
from one. The real exponent polynomials
\(\sum_j(\log b_j)n^j\) now differ by nonconstant polynomials.
One is eventually strictly largest, with unbounded gap from
all the others. Its coefficient is nonzero, so the difference
is nonzero for every sufficiently large \(n\). Choose one
such \(n\) for the finite list and apply
Lemmas~\ref{lem:hyper} and \ref{lem:standard}.
\end{proof}

Apply Proposition~\ref{prop:recover} to the whole finite
list with this common level and these same knots. The proof
of Theorem~\ref{thm:integral}(2) provides the hypotheses of
Lemma~\ref{lem:one} for every pair with inequivalent
\(\mathcal R_{\mathcal W}\). This proves the simultaneous
assertion. Lemma~\ref{lem:standard} also proves that
Theorem~\ref{thm:integral}(2), including its converse in
part (3), holds with the smaller testing class \(\mathscr B\).

\begin{corollary}\label{cor:signed}
Let \(\C,\E\) be arbitrary complex modular categories. In
each of them suppose that only the unit has integer categorical
dimension among the simple objects. Then equality of normalized
values on integral homology spheres is equivalent to ribbon
equivalence. If in each category only the unit has integer
\emph{squared} categorical dimension, it suffices to test on
\(\mathscr B\), and one such manifold separates any finite list
of pairwise inequivalent categories satisfying this stronger
condition. All these tests allow restriction to hyperbolic
manifolds of volume greater than \(V_0\).
\end{corollary}
\begin{proof}
In either case Proposition~\ref{prop:recover} gives the same
\(\kappa\) in both categories, using the corresponding
polynomial for the whole list. A zero-framed Hopf link gives
\(1/\Delta_{\C}\), hence \(D\) by the positive square-root
convention. We now have the unnormalized \(K\), and the
positive unit-framed unknot gives \(D\xi\). Thus all closed
values agree by \eqref{eq:surgery}. The parity of
Theorem~\ref{thm:RT} must be trivial, since
Lemma~\ref{lem:invertible} represents it by an invertible of
dimension \(1\) or \(-1\). This proves the equivalence.
For squared dimensions the distinguishing surgeries have
exactly the form required in Lemma~\ref{lem:one}.
\end{proof}

\subsection{A primitive value without positivity}

For arbitrary modular \(\C\) let \(F_0(\C)\) be the field
generated over \(\mathbb Q\) by all \(K_{\C}(L)\). It is
also generated by all the \(\kappa_{\C}(L)\), since a
zero-framed unknot gives \(\Delta_{\C}\) in the first
normalization and the zero-framed Hopf link gives
\(1/\Delta_{\C}\) in the second.
Moreover \(F_0(\C)\) is generated by the normalized values
on rational homology spheres. Indeed for a nonsingular
linking matrix \(A\), the integer \(m-\sgn A\) is even,
and \(D\xi=K_{\C}(U_{+1})\) for the positive unit-framed
unknot. Thus \eqref{eq:surgery} gives one inclusion.
For the other, adjoining a zero-framed auxiliary unknot
of linking number \(e\) at each component as in
Lemma~\ref{lem:K} produces a rational homology sphere with
\(z_{\C}(M)=K_{\C}(L)\).

\begin{proposition}\label{prop:primitive}
If the unit is the only simple of \(\C\) with
\(d_i^2\in\mathbb Z\), the field \(F_0(\C)\) is generated
by a single \(z_{\C}(Y)\) with \(Y\) hyperbolic in
\(\mathscr B\) of volume greater than \(V_0\).
\end{proposition}
\begin{proof}
The algebraicity argument of Proposition~\ref{prop:fields}
applies to these ribbon evaluations. Take a finite Galois
extension containing the structural constants of a split
model, its pivotal and braiding data and the simple dimensions.
Every embedding of \(F_0(\C)\) extends to the common field.
Use a common level and common knots for the full list of
conjugate categories.
Each conjugate category still satisfies the hypothesis,
since the property that an algebraic number is a rational
integer is Galois invariant. Distinct embeddings differ on
some \(\kappa_{\C}(L)\), so Proposition~\ref{prop:recover}
provides a distinguishing surgery with the indicated ribbon
knots. The signature there is zero and the number of surgery
components is even. Consequently the normalized value at
that surgery is carried by every embedding to the corresponding
conjugate value, with no choice of a square root involved.
Lemma~\ref{lem:one} separates all the embeddings on one
manifold. Hyperbolic replacement preserves each value, hence
also these equalities. A value with that many distinct
conjugates generates the field.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:single}]
For \(\C=\Z(\A)\) we have \(\xi=1\) and \(D=\Dim(\A)\)
by \cite[Example 6.9]{DGNO}.
Thus \(D=K_{\C}(U_{+1})\) is already in \(F_0(\C)\), and
\eqref{eq:surgery} identifies this field with the field
of all \(\TV_{\A}(M)\), using the value at \(S^3\) in the
reverse inclusion. To obtain one generator with the
\emph{unnormalized} invariant, apply the proof of
Lemma~\ref{lem:one} to the differences between embeddings
of \(\TV_{\A}\). When the images of \(D\) differ, setting
all variables to zero already distinguishes the embeddings.
When they agree, some \(\kappa_{\C}(L)\) distinguishes
them and the corresponding surgery supplies the term as
before. Multiplication by the constants \(1/D\) changes
none of the positive bases. This proves the field assertion.

For a finite list of different Morita classes, choose the
level and knots simultaneously for all centers. Equality of
all \(\kappa_{\C}\) for two centers would give equality of
\(\Delta_{\C}\) and all \(K_{\C}\), hence of all closed
values by \eqref{eq:surgery}, contradicting
Theorem~\ref{thm:TV}. Thus the same argument separates
the list, with both normalizations if desired.

Finally consider the Haagerup--Izumi rules over an abelian
group \(A\) of odd order \(n\), written additively. With
invertibles \(\alpha_g\) and a noninvertible \(\rho\) one has
\[
 \rho\alpha_g=\alpha_{-g}\rho,\qquad
 \rho^2=\one+\sum_{g\in A}\alpha_g\rho .
\]
In any spherical realization the invertible dimensions are
one by odd order, and \(d=d_\rho\) satisfies \(d^2=1+nd\).
Both roots are irrational. An object with dimension \(a+bd\),
for nonnegative integers \(a,b\), has square of dimension
\(a^2+b^2+(2ab+nb^2)d\), irrational if \(b>0\).
It remains to check that no nonunit central simple forgets
to a sum of invertibles.

Write such an underlying object as \(\bigoplus_g V_g\alpha_g\).
The half-braiding past \(\rho\) sends the multiplicity space
at \(g\) to the one at \(-g\), by the first fusion rule.
Moving past \(\rho^2\) by two successive crossings returns it
to \(g\). Naturality for an inclusion \(\rho\hookrightarrow\rho^2\)
therefore forces \(g=-g\) whenever \(V_g\ne0\). Only zero is
possible. For the object \(V_0\one\), the matrix \(U\) of
the half-braiding past \(\rho\) satisfies \(U^2=U\) by the
same inclusion, so \(U=1\). Since \(\rho\) tensor-generates
the category, this is a direct sum of units in the center.
The argument uses no restriction on the pointed associator.
\end{proof}

\subsection{Fields when the weakly integral part is solvable}

\begin{corollary}\label{cor:fields}
In the setting of Proposition~\ref{prop:solv}, put
\(F=\mathbb Q(\kappa_{\mathcal R}(L):L\text{ a framed link})\).
The fields of normalized values on smooth contractible boundaries
and on integral homology spheres are respectively
\[
 F,\qquad F(\xi_{\C}^8).
\]
Each is generated by one value in its indicated class, which
may be chosen hyperbolic of volume greater than \(V_0\).
For the first field the manifold may also be chosen in
\(\mathscr B\).
\end{corollary}
\begin{proof}
Proposition~\ref{prop:recover} and \eqref{eq:condense} give
the lower bound \(F\) already on \(\mathscr B\).
Proposition~\ref{prop:super} gives \(\Delta_{\mathcal R}\in F\)
by its two Hopf links. The \(K3\) diagram used after
Proposition~\ref{prop:solv} gives \(\xi_{\C}^{16}\in F\).
Thus \eqref{eq:mainR}, with \(m\) even, gives both upper
bounds. The nonvanishing \(E_8\) presentation used there
gives the remaining generator \(\xi_{\C}^8\) from an
integral homology sphere.

Take a common finite normal field of definition including
the charges and total dimensions. For two embeddings
different on \(F\), the rational combinations of
Proposition~\ref{prop:recover} supply a distinguishing
surgery. All its conjugate bases remain positive, and
the proof of Lemma~\ref{lem:one} gives one generator for
\(F\). For the second field include the fixed nonzero
\(E_8\) example as a split summand. Embeddings different
on its value are distinguished with the other variables
zero. If their values there agree, a difference on
\(F(\xi_{\C}^8)\) requires a difference on \(F\).
Multiplication by the common nonzero value preserves
the distinction for that pair. The same exponential
polynomial argument now applies. Hyperbolic replacement
of a single resulting manifold preserves its numerical
value and hence all embeddings of that value.
\end{proof}

\subsection{Arbitrarily many necessary values}

\begin{proposition}\label{prop:manyfields}
For every \(r\ge1\) there is a unitary pointed fusion
category whose field of closed-manifold values has degree
\(2^r\) and needs precisely \(r\) such values as generators.
\end{proposition}
\begin{proof}
Choose distinct primes \(p_1,\ldots,p_r\) congruent to one
modulo four. At each \(p\), let \(u\) generate
\(H^1(B\mathbb Z/p;\mathbb F_p)\), let \(\beta\) be the
Bockstein for \(\mathbb Z/p^2\), and take the associator
class obtained from \(u\smile\beta u\) by sending
\(1\in\mathbb F_p\) to \(\zeta_p\).
Use the Deligne product of the resulting pointed categories.
For each factor the pointed state sum is
\[
 \frac1p\sum_{a\in H^1(M;\mathbb F_p)}
    \zeta_p^{\langle a\smile\beta a,[M]\rangle}.
\]
Indeed the edge constraints say that a labeling is a
one-cocycle. The tetrahedral weights evaluate the pullback
of the associator on the fundamental class, and vertex
normalization leaves the coefficient \(1/p\) for each
cohomology class. Reversing the associator convention
negates the exponent and gives the same sum.

The exponent is a quadratic form. Diagonalizing it over
\(\mathbb F_p\), a radical direction gives a factor \(p\)
and a nonzero diagonal entry gives \(\pm\sqrt p\) by
the quadratic Gauss sum formula. Therefore every single
value for the product is rational times the square root
of a product of some of the primes. On \(L(p,1)\) the
cohomology in degree one is one-dimensional for that
prime, with nonzero Bockstein: a homomorphism
\(\mathbb Z/p\to\mathbb Z/p^2\) reduces to zero.
Poincar\'e duality then makes the quadratic coefficient
nonzero. The other primes give only rational factors.
Thus the listed lens spaces give all \(r\) square roots.
Their independent square classes give degree \(2^r\),
whereas adjoining one manifold value raises degree by
at most two.
\end{proof}

\section{Finite groups on integral homology spheres}\label{sec:finite}

\subsection{The perfect central quotient}

For a connected closed oriented three-manifold \(Y\),
\[
 z_{\Z(\Vect_G)}(Y)=h_G(Y).
\]
Indeed the pointed state sum counts flat labelings. Gauge the
labels of a spanning tree to the identity. Each homomorphism
leaves one free vertex gauge per vertex other than the root.
This gives \(h_G(Y)/|G|\) before normalization.

On an integral homology sphere the image of every homomorphism
is perfect, hence contained in \(P_G\). Furthermore every
homomorphism to \(G_0\) has a unique lift to \(P_G\). In fact
the obstruction to lifting the corresponding flat bundle through
the central extension lies in \(H^2(Y;Z(P_G))=0\), and the
difference between lifts lies in \(H^1(Y;Z(P_G))=0\). One can
see this directly by lifting edge labels, whose products around
the triangles give a central two-cocycle. Correct the lifts by
a one-cochain and gauge along a spanning tree. Thus
\begin{equation}\label{eq:groups}
 h_G(Y)=h_{G_0}(Y).
\end{equation}
An element of \(P_G\) central modulo \(Z(P_G)\) defines by
commutation a homomorphism from \(P_G\) to its center. This
homomorphism is trivial by perfection. Hence \(G_0\) is
centerless as asserted. Theorem~\ref{thm:TV} now gives
(3) implies (1) in Theorem~\ref{thm:groups}, since Morita
equivalence preserves global dimension. Clearly (1) implies (2).

To prove the converse, it remains to treat perfect centerless
groups. Our argument reconstructs the counts on all closed
oriented three-manifolds. We will use the following restricted
class of knots throughout.

\subsection{Knots in boundaries of contractible fillings}

Take pairs \((Y,K)\) where \(Y=\partial X\) belongs to
\(\mathscr B\) and the oriented knot \(K\) bounds a smooth
proper disk in the chosen \(X\) with \(X\times I\cong B^5\).
Here \(I=[0,1]\). Give \(K\) the zero framing. This class of
pairs is closed under connected sum of knots, by boundary
connected sum of the fillings and disks. It is also closed
under \((n,1)\) cabling for every positive integer \(n\).
Take \(n\) parallel disks and join consecutive ones by the
\(n-1\) oriented bands of the braid
\(\sigma_1\cdots\sigma_{n-1}\) in a boundary collar. The
result is a disk. The disk framing is the zero framing since
\(X\) is contractible.

\begin{lemma}\label{lem:disks}
Start with an even framed link \(L\) in \(S^3\). Put a
zero-framed small meridian on each component. For each
meridian take its connected sum with a knot in a pair
\((Y_j,K_j)\) as above, including the connected sum of the
ambient manifolds. Surgery on the entire diagram gives a member
of \(\mathscr B\).
\end{lemma}
\begin{proof}
Let \(X\) be the boundary connected sum of the chosen fillings
and let \(N\) be the exterior in \(X\) of the disjoint disks
for the knotted meridians. Its boundary gives the indicated
zero surgeries. Attach the two-handles along \(L\) to obtain
a filling \(X'\). We compare these handles with the ones
that restore the removed disk neighborhoods to \(N\).

Each attaching circle of \(L\) is freely homotopic to the
corresponding small disk meridian already in the exterior of
the knots in \(\partial X\). The closing paths used in
Lemma~\ref{lem:fill} are still in the original punctured
three-sphere. After taking products with \(I\), the attaching
links are isotopic in \(\partial(N\times I)\) by the general
position argument of Lemma~\ref{lem:standard}. Their normal
framings agree up to homotopy. Indeed use the restriction of
the spin structure on \(X\times I\). The restoring handles
admit this spin structure by construction. The handles along
\(L\) also admit it since their attaching data lie in the
original punctured three-sphere with its standard spin structure
and their framings are even. Of the two classes of normal
framings of a circle in a spin four-manifold, exactly one
allows the spin structure to extend over a five-dimensional
two-handle. A generator of \(\pi_1(\mathrm{SO}(3))\) changes
the induced spin structure on the circle. Thus
\(X'\times I\cong X\times I\cong B^5\).
\end{proof}

\subsection{The peripheral counts}

Fix a finite perfect centerless group \(G\). For a pair
\((Y,K)\) and commuting \(x,b\in G\), let \(f_K(x,b)\) be the
number of homomorphisms from the knot group in \(Y\) taking
a based meridian and preferred longitude to \(x,b\), divided
by \(h_G(Y)\). We suppress \(Y\) and \(G\) in this notation.
For fixed \(x\), these numbers are a class function of
\(b\in C_G(x)\). For an irreducible complex character \(\chi\)
of that centralizer put
\[
 q_{x,\chi}(K)=\frac{1}{\chi(1)}
      \sum_{b\in C_G(x)} f_K(x,b)\chi(b).
\]
These are the central character evaluations of the normalized
version of Eisermann's knot colouring polynomial
\cite[\S2]{Eis}. The coordinate \(q_{1,\mathrm{triv}}\) is
always one, since filling the meridian recovers \(Y\). Call
this the unit coordinate.

Under connected sum, the two meridians are identified and
the longitudes are multiplied. Thus the functions at fixed
\(x\) convolve and the \(q\)'s multiply, by Schur's lemma.
The unknot in \(S^3\) gives all \(q\)'s equal to one.
In particular we can interpolate on any finite collection
of these coordinates, allowing more than one group. On the
finite set of coordinates select, for each coordinate which
differs from the unit on some pair, one such pair \(K\).
Multiply the corresponding factors
\[
 \frac{q(K)-q_{x,\chi}(K)}{1-q_{x,\chi}(K)},
\]
where \(q(K)\) is viewed as a function on the set of
coordinates and \((x,\chi)\) is the coordinate selected for
that factor. The resulting polynomial, expanded using
connected sums, is a linear combination of actual pairs.
It takes the value one precisely on coordinates agreeing with
the unit on every pair, and zero elsewhere.

\subsection{Separating nontrivial meridian images}

\begin{lemma}\label{lem:perfect}
For \(G\) perfect and centerless, only the unit coordinate
is one on all the allowed pairs.
\end{lemma}
\begin{proof}
We first consider \(x=1\). A nontrivial finite perfect
group has an element \(u\) normally generating it. Indeed its
distinct maximal normal subgroups give a surjection onto the
product of the corresponding nonabelian simple quotients.
To see surjectivity, add the factors one at a time. If the
kernel of projection onto the preceding product has trivial
image in the new factor, the new quotient factors through
that product. A surjection from a product of nonabelian simple
groups onto a nonabelian simple group factors through a single
factor, since the images of the factors are commuting normal
subgroups. This repeats a kernel. Thus one can take \(u\)
nontrivial in every factor.

The peripheral realization theorem of Johnson and Livingston
in the one-component case of \cite[Theorem 1.5]{KL} gives a
knot \(J\) in \(S^3\) and a surjection onto \(G\) with meridian
\(u\) and preferred longitude \(u^{-1}\). The two elements
commute, their Pontryagin product factors through
\(H_2(\mathbb Z)=0\), and perfection kills the abelianization
and the target of the Johnson--Livingston obstruction.
For \(J\#(-J)\) send the second factor through its abelianization
with the same meridian. The total longitude still maps to
\(u^{-1}\), so the map descends to \(+1\) surgery.

Equivalently, give \(J\#(-J)\) framing zero and a small
meridian framing \(-1\). Lemma~\ref{lem:standard} gives
a filling with standard interval product. Take as \(K\) the
boundary of the cocore of the last handle. It maps to \(u\)
up to conjugacy and orientation, since the \(-1\) filling
identifies the meridian of the last circle with its longitude,
a meridian of \(J\#(-J)\). For nontrivial \(\chi\),
\(q_{1,\chi}(K)\) averages the normalized character of
the image of \(K\) over all homomorphisms from \(\pi_1(Y)\).
Each term has real part at most one and the displayed
surjection gives strict inequality, since \(u\) normally
generates \(G\).

Next let \(x\) lie outside the Fitting subgroup \(F(G)\),
the largest nilpotent normal subgroup. Starting at \(G\),
repeatedly take the normal closure of \(x\) in the preceding
group until the chain stabilizes at \(H\). If \(H\) is cyclic,
then \(x\in F(G)\), since the Fitting subgroup at each step is
characteristic and hence lies in that of the preceding group.
Thus \(H\) is noncyclic and normally generated by \(x\).
By \cite[Proposition 2.3]{KL} there exists a knot in \(S^3\)
whose group maps onto \(H\) with meridian \(x\).

Represent the knot by a closed braid \(\beta\), stabilizing
until the strand number \(\ell\) is a prime greater than
\(|G|\). Its permutation is an \(\ell\)-cycle. A group coloring
is a fixed tuple of the braid action on \(G^\ell\). There is
a nonconstant fixed tuple with first entry \(x\), since a
constant tuple gives cyclic image. We will arrange that
\emph{all} longitude images are trivial without losing this
tuple.

Record the transports along the strands as well as the
tuple of meridian images. At a crossing the underpassing
meridian is conjugated by the overpassing one or its inverse.
Record this conjugating element along the underpassing
strand, using the identity on the overpassing strand.
Under composition the transports multiply along the
permuted strands. Thus the braid acts by a permutation on
the finite set of tuples, with an element of
\(G^\ell\rtimes S_\ell\) over each tuple. In particular this
augmented action has finite order \(s\). At a fixed tuple
the ordered product of the transports around the cycle is
the image of a blackboard longitude, up to orientation and
conjugation. This is the Wirtinger longitude formula, obtained
by following a parallel copy through the undercrossings.

Write \(s=\ell^a t\) with \(\ell\nmid t\), and use the braid
\(\beta^{t|G|}\). It still closes to a knot, since its
permutation is an \(\ell\)-cycle. The given tuple stays fixed.
At every fixed tuple the transport with permutation has
\(\ell\)-power order. Its \(\ell\)-th power belongs to
\(G^\ell\), which has order prime to \(\ell\), so this power
is the identity. Each cycle product is therefore one. The
writhe is a multiple of \(|G|\), so the preferred longitude
also has image one. For a prescribed meridian \(x\), the
constant tuple and the nonconstant tuple now both contribute
one to \(q_{x,\chi}\), and all other terms are one. Taking
the connected sum with the reverse mirror gives a slice knot
and preserves the strict inequality. Indeed the mirror has
the same trivial-longitude property and at least the constant
coloring.

Finally suppose \(1\ne x\in F(G)\). Use induction on the
number of distinct prime divisors of the order of \(x\).
Choose \(p\) among them and let \(n\) be the full \(p\)-part
of \(|G|\). We use the \((n,1)\) cable of a variable companion.
Write \(b\) for the image of the companion longitude. With
\(x\) the cable meridian image, the cable space imposes
\begin{equation}\label{eq:cable}
 [x,(xb)^n]=1,\qquad m=(xb)^n b^{-n},
\end{equation}
where \(m\) is the companion meridian image. Each admissible
\(b\) fixes all the images in the cable space uniquely.
Indeed present this space as the mapping torus of a disk
with \(n\) punctures. For consecutive meridians \(a_i\)
with \(a_1=x\), put \(m=a_1\cdots a_n\). With the direction
of the braid chosen accordingly, its rotation acts by
\(a_i\mapsto a_{i+1}\) for \(i<n\) and
\(a_n\mapsto m^{-1}a_1m\). Thus \(a_i=b^{i-1}xb^{1-i}\),
giving exactly \eqref{eq:cable}. In particular \((xb)^n\)
commutes with \(b\), so \(m\) is a product of commuting
elements of orders prime to \(p\). It is a product of
conjugates of \(x\) as well. In the nilpotent normal subgroup
\(F(G)\) the Sylow factors are characteristic. Hence \(m\)
has prime support contained in that of \(x\) with \(p\)
removed.

Use the interpolating linear combination of companions
described above, for all coordinates of \(G\). By induction
all its coordinates at such \(m\ne1\) vanish. Character
inversion then gives zero peripheral function there. At
\(m=1\) only the trivial character remains by the first part
of the proof, giving the constant function \(1/|G|\) on \(G\).
Cabling is linear on these normalized peripheral functions,
since the ambient manifold stays fixed and the cable space
is glued along the peripheral torus. Each surviving \(b\)
contributes \(1/|G|\) times a normalized character of the
cable longitude, of absolute value at most one before the
factor \(1/|G|\). Since \(m=1\), \eqref{eq:cable} forces
\([x,b^n]=1\). Thus the absolute value of the resulting
coordinate is at most
\[
 \frac{|\{b\in G:[x,b^n]=1\}|}{|G|}<1 .
\]
The \(n\)-th powers generate \(G\), because the quotient
by the subgroup they generate has \(p\)-power exponent and
is a finite perfect \(p\)-group, hence trivial.
Also \(x\) is noncentral. This proves the strict inequality.
A coordinate agreeing with the unit on every pair would have
given one, since the coefficients of the linear combination
sum to one. This completes the induction.
\end{proof}

\subsection{Recovery of the unrestricted counts}

Suppose condition (2) of Theorem~\ref{thm:groups} holds. By
\eqref{eq:groups} replace the groups by their perfect
centerless quotients, again denoted by \(G,H\). By
Lemmas~\ref{lem:hyper} and \ref{lem:standard} the counts agree
on every \(Y\in\mathscr B\). Thus the denominators \(h_G(Y)\)
and \(h_H(Y)\) used to normalize each pair agree. Apply
interpolation simultaneously to the coordinates of both
groups. By Lemma~\ref{lem:perfect} and character inversion,
the resulting peripheral function for \(G\) is
\[
 f_*(x,b)=\frac{\mathbf 1_{\{x=1\}}}{|G|},
\]
and similarly for \(H\) with exactly the same coefficients.

Apply Lemma~\ref{lem:disks} to an arbitrary even surgery
presentation \(L\) with \(m\) components and result \(M\).
Use the linear combination independently on each meridian,
dividing each actual surgery count by the product of the
corresponding \(h_G(Y_j)\). The result is
\begin{equation}\label{eq:hrec}
 |G|^{-m}h_G(M).
\end{equation}
Indeed cutting at each connected sum identifies the two
meridians and multiplies the longitudes. The function \(f_*\)
forces the small circle's meridian image to be one. Filling
that meridian restores the exterior of the original link,
so the remaining surgery relations are exactly those for
\(M\). For each such representation the zero surgery on a
small circle prescribes the companion longitude image as the
inverse of the small circle's longitude image. Its weight is
\(1/|G|\) regardless of that image. This proves \eqref{eq:hrec}.

The two answers agree. Taking a zero-framed Hopf link, whose
surgery is \(S^3\), gives \(|G|=|H|\). Kaplan's theorem gives
an even presentation for every connected closed oriented
three-manifold, so all counts agree. Theorem~\ref{thm:TV}
gives (3). When compared with the trivial group this says
that the counts are identically one exactly when \(G_0=1\),
or equivalently when \(G\) is solvable.

Finally, for a finite list choose a separating member \(Y_j\)
of \(\mathscr B\) for every inequivalent pair and take the
connected sum of \(n^j\) copies of each, with indices starting
at one. The counts multiply under connected sum. For each
marked pair the logarithm of their ratio is a nonzero real
polynomial in \(n\). Avoid all its roots for all pairs, then
apply the simultaneous hyperbolic replacement preserving
\(\mathscr B\). This proves Theorem~\ref{thm:groups}.

\subsection{Counting homomorphisms and quotient kernels}

We first prove parts (2) and (3) of
Theorem~\ref{thm:complexity} on \(\mathscr B\), without
the hyperbolicity and volume requirements.
The linear combination in \eqref{eq:hrec} can have exponentially
many terms if expanded independently on all the meridians.
Instead, use the same knot on every meridian and interpolate
on the multiplicities of the resulting coordinates.

Fix a nontrivial finite perfect centerless group \(G\), and
let \(I_G\) index all pairs \((x,\chi)\) used in
Lemma~\ref{lem:perfect}, up to conjugation. Write \(0\) for
the unit coordinate. For a nonempty multiset of nonunit
coordinates \(i_1,\ldots,i_r\), the product
\begin{equation}\label{eq:productq}
 \prod_{j=1}^r q_{i_j}(K)
\end{equation}
is not identically one on the allowed pairs. In fact this is
a single coordinate for \(G^r\) with the tuple of meridian
images and the external tensor product of the characters.
The peripheral counts and normalizations factor. Since
\(G^r\) is again perfect and centerless, the assertion follows
from Lemma~\ref{lem:perfect}.

There is a \emph{fixed finite} collection of pairs \(K_1,\ldots,K_s\)
that detects all these products at once. First keep one
witness for every coordinate that ever vanishes. On the
remaining nonunit coordinates indexed by \(J\), evaluation
at a pair \(K\) defines a homomorphism
\[
 \mathbb Z^J\longrightarrow k^\times,\qquad
 \alpha\longmapsto \prod_{i\in J}q_i(K)^{\alpha_i},
\]
where \(k\) is a fixed cyclotomic field containing all the
character values. Modulo its finite group of roots of unity,
the kernels are saturated sublattices. Choose a finite
intersection of minimal rank. Every further intersection
is the same, since a proper saturated sublattice has smaller
rank. On this intersection all homomorphisms have values in
the finite group of roots of unity, giving only finitely many
distinct restrictions. Keep one witness for each restriction.
Together these choices give the desired collection by
\eqref{eq:productq}. This is an existence argument for each
fixed target group. The chosen diagrams are constants in
the reduction.

For a link \(L\) with \(m\) components use on every meridian
the connected sum of \(n_j\) copies of \(K_j\), for
\(1\le j\le s\), allowing zero copies. Divide the resulting
count by \(\prod_j h_G(Y_j)^{mn_j}\). Linearity in each
peripheral function, as in \eqref{eq:hrec}, and character
inversion express this answer as a sum of terms
\[
 c_\alpha \prod_{j=1}^s b_{\alpha j}^{n_j},\qquad
 b_{\alpha j}=\prod_{i\in I_G}q_i(K_j)^{\alpha_i},
 \qquad \sum_{i\in I_G}\alpha_i=m ,
\]
where all multiplicities are nonnegative, with \(0^0=1\).
Only the all-unit multiset has \(b_{\alpha j}=1\) for every
\(j\). Its coefficient is exactly \eqref{eq:hrec}.

There are at most \((m+1)^{|I_G|}\) multisets. For each
other multiset choose one coordinate \(j\) with
\(b_{\alpha j}\ne1\) and multiply the factors
\((T_j-b_{\alpha j})/(1-b_{\alpha j})\). Each monomial
\(\prod_j T_j^{n_j}\) of this product calls for the indicated
oracle answer. Both the degrees and the number of monomials
are polynomial in \(m\), since \(s\) is fixed. The \(b_{\alpha j}\)
have bit size \(O(m+1)\) in a fixed number field. Clearing the
denominators of the polynomially many linear factors before
multiplication bounds every intermediate coefficient by
polynomial bit size. Exact arithmetic therefore suffices in
polynomial time.

By Galindo \cite[Proposition 4.3 and the proof of Theorem 6.2]{Gal},
evaluation for a fixed anomaly-free nonpointed modular category
is \(\#\mathrm P\)-hard already on a polynomially constructed
family of zero-framed diagrams. Apply this to \(\Z(\Vect_G)\),
which is anomaly-free and contains \(\operatorname{Rep}(G)\),
with a simple of dimension greater than one. Its invariant
is \(h_G/|G|\). The preceding interpolation reduces evaluation
on those diagrams to counts on \(\mathscr B\).
All diagrams in this reduction have polynomial size. Each
pair can be encoded once and for all by surgery on an integral
framed link with a marked knot. A connected sum is made along
standard arcs in disjoint balls, and zero framings in the
resulting manifolds add. The adjustments between these and
diagram framings thus have polynomial size. Conversion to
triangulations takes polynomial time by the construction in
\cite[proof of Proposition 4.4]{Gal}. One can remove local
kinks and arrange a cancelling pair of crossings on any
isolated component before applying that construction.

For arbitrary nonsolvable \(G\), apply this result to \(G_0\)
and use \eqref{eq:groups} on the oracle inputs. For a
nontrivial perfect \(G\), there is also a reduction to counts
of quotient kernels. Fix a \(Y_*\in\mathscr B\) admitting
a surjection onto \(G\), by the construction with the
normally generating element in Lemma~\ref{lem:perfect}.
That construction used only perfection. Write
\(a_H=h_H(Y_*)\) for each subgroup \(H\le G\). Then
\(a_G>a_H\) for every proper \(H\), since the surjection is
missed. With \(Q_G(M)\) denoting the number of quotient
kernels and \(\mu\) the subgroup lattice M\"obius function,
\[
 |\operatorname{Aut}(G)|\,Q_G(M\mathbin{\#} kY_*)
  =\sum_{H\le G}\mu(H,G)h_H(M)a_H^k ,
\]
where \(kY_*\) denotes a connected sum of \(k\) copies.
Indeed inversion counts epimorphisms and each kernel has
\(|\operatorname{Aut}(G)|\) epimorphisms. Group equal bases
and use a Vandermonde system at consecutive \(k\) starting
at zero. The coefficient of \(a_G^k\) is \(h_G(M)\).
All added summands are fixed and \(\mathscr B\) is preserved.

Both counts belong to \(\#\mathrm P\) on triangulated
manifolds. Guess the images of the generators in a presentation
from the two-skeleton and test the relations. For quotient
kernels also test surjectivity and keep the lexicographically
first tuple under \(\operatorname{Aut}(G)\), a fixed group.
These verifiers apply without any topological promise on
the input manifold.

To see the obstruction to a parsimonious reduction, let \(S\)
be a nonabelian finite simple group. For every finitely
generated group \(\Gamma\),
\begin{equation}\label{eq:binomial}
 Q_{S^r}(\Gamma)=\binom{Q_S(\Gamma)}{r},
\end{equation}
using the same notation for the count on groups. Indeed
surjections onto \(S\) with distinct kernels give a
surjection onto their product by the simple quotient argument
in Lemma~\ref{lem:perfect}. Their intersection determines the
unordered set of kernels, since each simple quotient of the
product comes from one factor. For \(r=2\) the answer never
equals two. Even the constant counting function two therefore
admits no parsimonious reduction to this target.

\subsection{A polynomial hyperbolic replacement}

For the complexity statement we need control over the size
of the diagrams in the hyperbolic replacement. We give a
construction using the local ribbon systems of Myers
\cite[\S\S2--3]{Myers}.

\begin{lemma}\label{lem:effective}
Fix finitely many finite groups. From a triangulated
reducible oriented integral homology sphere \(Y\), one can
construct in polynomial time a triangulated closed hyperbolic
integral homology sphere \(Y'\) with a bijection of
homomorphisms to each of the groups, preserving image and
commuting with target automorphisms. If \(Y\in\mathscr B\),
then \(Y'\in\mathscr B\).
\end{lemma}
\begin{proof}
We first construct a knot \(J\) in \(Y\) with excellent
exterior and a ribbon disk, keeping track of its zero framing.
Here an excellent exterior has, in particular, the
irreducibility, boundary incompressibility, atoroidality
and absence of essential annuli needed for hyperbolization.

Use a genuine simplicial triangulation, subdividing if
necessary. Take the Heegaard splitting by neighborhoods of
the primal and dual graphs. Put a small hexagon in a disk of
the common surface. In each handlebody use three alternate
edges as disjoint boundary arcs, using the other three on
the other side. For each of its three arcs we want a ribbon
half-disk in the sense of \cite[\S3]{Myers}, with that edge
as its boundary arc on the surface and the rest of its
boundary a properly embedded arc in the handlebody. We
require the three proper arcs together to have excellent
exterior in the handlebody.

Here is a construction from bounded pieces. Expand vertices
of the graph spines into trivalent trees and cut across
every edge of the resulting trivalent graphs. The original
degrees are at least four. This cuts each handlebody into
balls with three disk faces per ball. The hexagon is chosen
off the boundaries of all cutting disks on both sides, so
on either side the initial three arcs lie in one root ball.

In each graph traverse an Euler circuit of the directed graph
with both orientations of each edge, starting at the root.
Assign a separate short arc in the corresponding cutting disk
to each traversal. On the boundaries of the balls prescribe
ribbon bands joining the first hexagon edge to the first
traversal arc and joining the incoming and outgoing arcs of
every successive visit. End with a ribbon half-disk at the
last incoming arc. Prescribe half-disks at the two unused
hexagon edges as well. This is exactly a finite list of
boundary arcs, some paired for bands and the others for
half-disks. In each ball there are six arcs on disk faces
and at most three more on the original surface. By the
excellent ribbon arcs property of a ball
\cite[Lemma 3.4]{Myers}, these data have a realization with
excellent tangle exterior. Use disjoint ribbon disks as in
that property. On sewing the pieces along the short arcs,
the bands follow a single path ending at the last half-disk.
Thus the resulting surfaces are three ribbon half-disks.
The seams can be kept disjoint from the ribbon singularities.

For the exterior, glue all the ball pieces in each handlebody
at once. Every interface is a disk with four holes, from the
endpoints of its two short arcs. In each tangle exterior the
complementary boundary pieces are formed from a possibly
further punctured pair of pants and annuli around tangle
strands. Neither the interfaces nor their complements have
disk components. As the boundary of each excellent piece is
incompressible, both parts are incompressible there. The
gluing lemma \cite[Lemma 2.1]{Myers}, which allows a disconnected
cutting surface, gives excellence on each side. Glue the
two exteriors along the Heegaard surface with six holes.
The remaining boundary pieces on either side are annuli.
The same lemma applies again. The six proper arcs form
one knot \(J\), bounding the ribbon disk obtained by joining
the six half-disks to the little hexagon. Pushing the ribbon
disk into a collar gives an embedded slice disk there.
Its normal push-off on the boundary is the zero framing.
Indeed a normal vector field on the oriented immersed disk
remains transverse when its sheets are separated by height
in the collar, and gives an extending normal section on
the embedded disk.

We spell out the size control. The graph neighborhoods and
their common surface are obtained by fixed subdivisions
within the tetrahedra. At a vertex of degree \(d\), the ball
has \(d\) incident disks. Join the disks on the boundary by
an embedded tree, using paths of a spanning tree of the
punctured vertex link and splitting high valences locally.
Small regular neighborhoods of subtrees give nested or
disjoint separating circles for the trivalent expansion.
This uses polynomially many segments, since each branch of
the tree needs at most \(O(d)\) parallel copies. The two
systems on the common surface can be overlaid by subdividing
at crossings, with at most a quadratic increase in the total
segment count. The trivalent ball pieces, with marked faces
and paired short arcs, use only finitely many local models.
Choose fixed triangulated realizations of these models
including the knot tubes and disk push-offs. To match the
boundary triangulations, keep small rectangles about the
marked arcs as products. Each remaining planar piece has
a bounded number of holes. Cut it into a disk along short
seams obtained from a spanning tree of the dual mesh.
Thickening the tree and using parallel copies along its
branches requires only a bounded number of passes per edge.
Match the seams of the two ends of a collar, triangulate
the sides compatibly, and cone the triangulated boundary
of the resulting disk prism to one interior vertex. Its
size is linear in the total size of the end meshes and
their seams. Gluing the seam rectangles back gives the
collar. Thus the exterior, meridian and framed longitude
have polynomially many simplices.

Take a fixed even integer \(N>8\) divisible by the orders
of the target groups and fill along \(\mu+N\lambda\), using
the indicated meridian and longitude. This also takes
polynomial size. In product coordinates of the framed tube,
the linear shear \((a,b)\mapsto(a,b+Na)\) on the boundary
torus sends the meridian to this slope. Overlaying the two
rectangular grids and subdividing face prisms as above
implements the filling in polynomial time. The exterior
is hyperbolic of finite volume. The meridian is exceptional
since \(Y\) is reducible. The new slope has distance \(N\)
from the meridian, hence gives a hyperbolic filling by
Lackenby and Meyerhoff \cite[Theorem 1.2]{LM}.
The filling is again an integral homology sphere. For each
target, the relations \(\mu\lambda^N=1\) and \(\mu=1\)
impose the same condition on homomorphisms of the exterior
group. This gives the required natural bijection. The
even-framing argument in Lemma~\ref{lem:standard} preserves
membership in \(\mathscr B\).
\end{proof}

To complete Theorem~\ref{thm:complexity}, recall that the
rank of the fundamental group of a closed hyperbolic
three-manifold is at most a universal constant times its
volume \cite[Theorem 1.5]{BGLS}, taking the Lie group
\(\mathrm{PSL}_2(\CC)\) and fixing Haar normalization.
Thus for a fixed finite group \(A\), all such manifolds
of volume at most \(V_0\) have uniformly bounded \(h_A\).

For part (1), choose a nonabelian finite simple \(A\)
containing \(G\) as a proper subgroup, for example a sufficiently
large alternating group. By \cite[Theorem 1.1]{KZ} there is
a fixed integral homology sphere \(Y_0\) with a quotient
\(A\) and no nontrivial homomorphism to \(G\). Indeed use
their reduction on an instance of count one. Add a fixed
number \(k\ge2\) of copies of \(Y_0\) by connected sum to
each input produced by their reduction for \(G\). This leaves
all homomorphisms to \(G\) unchanged, with their images
and automorphism action. The sum is reducible, and its
\(h_A\) is at least \(2^k\). Take \(k\) large enough for
the volume bound and use Lemma~\ref{lem:effective} with
both groups. This proves the parsimonious assertion.

For part (2) add sufficiently many copies of the fixed
\(Y_*\) surjecting onto \(G_0\) before applying
Lemma~\ref{lem:effective}. This time \(h_G\) itself gives
the volume bound. Divide the answer by the known fixed
factor \(h_G(Y_*)^k\). For part (3) start the Vandermonde
system at a sufficiently large \(k\ge2\), using \(Y_*\)
surjecting onto \(G\). Its bases are positive, so shifting
the starting index preserves invertibility. Apply the
lemma to every query. The bijections preserve the quotient
counts, and in both parts the constructed manifolds remain
in \(\mathscr B\). This finishes the proof.

\appendix
\section{Exact rows for the order-fifteen matrix}\label{app:rows}

For each \(j\) the matrix below gives the coordinates of \(m_jr_j\)
in \eqref{eq:reconB}, where \(m_j\) is the indicated positive integer.
Read its rows in the order \(1,v,y,vy,z,vz,yz,vyz\) and its columns
in the order \(1,x,x^2,b,xb,x^2b\). Explicitly, for matrix entries
\(c_{ij}'\) with these two ordered lists denoted by
\((e_i)\) and \((f_j)\), the element represented is
\(\sum_{i,j}c_{ij}' e_i f_j\).
The certificate consists of these seven arrays together with
\eqref{eq:tower} and the two defining reductions for \(x,b\).

\Needspace{12\baselineskip}
\noindent\(j=2,\quad m_2=45510\).
\begingroup\setlength{\arraycolsep}{5pt}\renewcommand{\arraystretch}{0.93}
\[
\begin{pmatrix}
155012 & 89335 & -82037 & 57061 & -1982 & -30859 \\
24121 & -15420 & 2379 & -28347 & -144211 & 76448 \\
-1023 & 41697 & -18782 & 2180 & -9389 & 2897 \\
-8874 & 7271 & -1391 & -4245 & 4928 & -789 \\
18011 & -13925 & -1796 & -3812 & -37811 & 21143 \\
21508 & 31935 & -20193 & 42519 & 122822 & -67621 \\
-6831 & 19272 & -6995 & 25763 & 96685 & -50866 \\
-21963 & -69679 & 37870 & -80376 & -271285 & 146157
\end{pmatrix}
\]
\endgroup

\Needspace{12\baselineskip}
\noindent\(j=3,\quad m_3=113775\).
\begingroup\setlength{\arraycolsep}{5pt}\renewcommand{\arraystretch}{0.93}
\[
\begin{pmatrix}
-52299 & -440246 & 169748 & 61908 & 62731 & -78774 \\
-7042 & 7732 & -141 & 61289 & 272898 & -150492 \\
-22204 & -57671 & 32328 & 54593 & 184761 & -107514 \\
-38307 & -132868 & 70899 & -127781 & -454337 & 242263 \\
-97170 & 9385 & 9785 & -63345 & 25570 & 1755 \\
-29260 & -41720 & 25455 & -69610 & -145815 & 83865 \\
5540 & -17915 & 8115 & -2545 & -68955 & 34245 \\
22170 & 67430 & -36705 & 87640 & 274135 & -148865
\end{pmatrix}
\]
\endgroup

\Needspace{12\baselineskip}
\noindent\(j=4,\quad m_4=1025\).
\begingroup\setlength{\arraycolsep}{5pt}\renewcommand{\arraystretch}{0.93}
\[
\begin{pmatrix}
-816 & 2536 & -1013 & -888 & -226 & 329 \\
-1778 & -437 & 571 & -1754 & -3108 & 1732 \\
1109 & 956 & -553 & 7 & -631 & 504 \\
572 & 673 & -449 & 731 & 1802 & -1018 \\
0 & 0 & 0 & 0 & 0 & 0 \\
0 & 0 & 0 & 0 & 0 & 0 \\
0 & 0 & 0 & 0 & 0 & 0 \\
0 & 0 & 0 & 0 & 0 & 0
\end{pmatrix}
\]
\endgroup

\Needspace{12\baselineskip}
\noindent\(j=5,\quad m_5=1110\).
\begingroup\setlength{\arraycolsep}{5pt}\renewcommand{\arraystretch}{0.93}
\[
\begin{pmatrix}
1490 & 1561 & -2195 & -563 & -2936 & 683 \\
30 & 1168 & -480 & 716 & 1922 & -1096 \\
0 & 0 & 0 & 0 & 0 & 0 \\
0 & 0 & 0 & 0 & 0 & 0 \\
-271 & -149 & 118 & -20 & 763 & -457 \\
-258 & -632 & 354 & -430 & -1966 & 1034 \\
0 & 0 & 0 & 0 & 0 & 0 \\
0 & 0 & 0 & 0 & 0 & 0
\end{pmatrix}
\]
\endgroup

\Needspace{12\baselineskip}
\noindent\(j=6,\quad m_6=227550\).
\begingroup\setlength{\arraycolsep}{5pt}\renewcommand{\arraystretch}{0.93}
\[
\begin{pmatrix}
-349481 & -494494 & 303767 & -53023 & 134279 & -81146 \\
106077 & 18173 & -33564 & 102166 & 147307 & -97343 \\
44139 & 59946 & -31233 & 9777 & 118299 & -58086 \\
-48888 & -65457 & 41061 & -108009 & -356958 & 192237 \\
223810 & 135725 & -149395 & 73625 & -16450 & -33035 \\
80655 & -38650 & -3435 & -32075 & -227525 & 106570 \\
-17580 & 28875 & -6765 & -8025 & 65700 & -26445 \\
-60615 & -36825 & 30780 & -31650 & -124275 & 64065
\end{pmatrix}
\]
\endgroup

\Needspace{12\baselineskip}
\noindent\(j=7,\quad m_7=113775\).
\begingroup\setlength{\arraycolsep}{5pt}\renewcommand{\arraystretch}{0.93}
\[
\begin{pmatrix}
-186347 & -399703 & 83009 & 24839 & 122693 & -109157 \\
19349 & -47724 & 35922 & -39063 & -114431 & 82144 \\
-82302 & -139818 & 77369 & -53291 & -159067 & 83278 \\
47559 & 124981 & -69673 & 150897 & 531139 & -286926 \\
71095 & 96590 & -63040 & 12980 & -73165 & 25975 \\
44210 & 44970 & -32295 & 18615 & 72730 & -39950 \\
28455 & 114990 & -59935 & 106255 & 340760 & -183635 \\
-65085 & -229505 & 123020 & -272385 & -927395 & 499245
\end{pmatrix}
\]
\endgroup

\Needspace{12\baselineskip}
\noindent\(j=8,\quad m_8=45510\).
\begingroup\setlength{\arraycolsep}{5pt}\renewcommand{\arraystretch}{0.93}
\[
\begin{pmatrix}
127188 & 48265 & -56359 & 23391 & -122972 & 33225 \\
91184 & 86680 & -61602 & 87248 & 192024 & -111180 \\
-16162 & 67948 & -31044 & 17192 & 133350 & -66096 \\
-33771 & -93196 & 51603 & -128879 & -410195 & 223312 \\
-18249 & -11483 & 11006 & 5808 & 57205 & -23553 \\
-14242 & -32384 & 18378 & -33406 & -100470 & 54606 \\
-4552 & -25490 & 13410 & -24952 & -81876 & 44106 \\
19524 & 50615 & -28335 & 58699 & 203782 & -109607
\end{pmatrix}
\]
\endgroup

\section*{Acknowledgment}
I asked for a problem with substantial previous work, a full solution
where possible and an independent search for gaps in the argument.
Astra, an AI assistant from OpenAI, chose the reconstruction problem,
developed the proofs and arithmetic certificate, checked the
calculations and drafted the paper. A separate review with Astra
tested the reconstruction argument, independently recomputed the
order-fifteen and figure-eight certificates, identified the exact
figure-eight value from lifted residues and suggested the two-moment
argument for integral homology spheres. The review also verified
the value with a separate computation modulo \(55021^6\).
In a further review Astra developed the results on unmarked theories,
projective actions, surface bundles, rational homology balls and
contractible fillings,
and checked the calculations again. A separate reading with Astra
also checked the topological hypotheses and the signature correction
for projective actions.

For this revision I asked for independent problems to be
pursued in parallel and for the scope of the work to be
adjusted in light of the results. Astra chose to study
integral homology spheres and developed the torus-knot
construction, the recovery and solvability arguments, and
the simultaneous separation and field results.
Astra also developed the finite group classification, the
cabling argument and the complexity results. A separate
review with Astra simplified the recovery of simple labels
and the treatment of smooth fillings, supplied the braid
power and direct product arguments, and helped develop and
check the polynomial hyperbolic replacement.
I thank Lai and Feng for making their unitary reconstruction
available and Gannon, Schopieray and Yadav for the order-fifteen
examples and the classification results used here.

\end{document}